\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{array,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,positioning,decorations.pathmorphing}
\usepackage{url}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\En}{\mathcal{E}}
\newcommand{\nloc}{n_{\mathrm{loc}}}
\newcommand{\famF}{\mathfrak{F}}
\newcommand{\muh}{\widehat{\mu}}
\newcommand{\Pfree}{P_{*}}
\DeclareUrlCommand\lean{\urlstyle{tt}}

\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\per}{per}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\tikzset{
  pt/.style={circle,draw,fill=black,inner sep=0pt,minimum size=3.5pt},
  wpt/.style={circle,draw,fill=white,inner sep=0pt,minimum size=4.5pt},
  freearc/.style={->,>=stealth},
  lmk/.style={->,>=stealth,very thick,blue!65!black},
  gone/.style={->,>=stealth,dashed,red!70!black},
  new/.style={->,>=stealth,very thick},
  box/.style={draw,rounded corners=2pt,align=center,inner sep=5pt,font=\footnotesize},
}

\pdftrailerid{}
\hypersetup{pdftitle={Prescribing the arc marginals of a random Hamilton cycle},pdfauthor={Emma Vine}}

\begin{document}

\title[Arc marginals of random Hamilton cycles]{Prescribing the arc marginals of a random Hamilton cycle}
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
A doubly stochastic matrix is an average of permutation matrices. We give conditions under which it is an
average of permutation matrices with a single cycle, that is, under which there is a random Hamilton cycle that
uses each arc $xy$ with probability exactly $W_{xy}$. The conditions are a polynomial bound on the degrees of
the support, a polynomial spectral gap, small operator norm on all polynomially small submatrices, and a
polynomial lower bound on the nonzero entries. The random cycle that we obtain has entropy at least
$\Ent(W)-N-o(N)$, where $N$ is the number of vertices, which is optimal to first order for regular digraphs.
Moreover, every cycle in its support is thin: its energy form is at most a constant times that of $W$. As
consequences we obtain exact fractional Hamilton decompositions, asymptotic counts of spectrally thin Hamilton
cycles in sparse regular expanders without dense spots, weighted versions for the hypercube, and Hamilton cycles
in products of many small digraphs. We also treat matrices whose rows and columns are grouped into an arbitrary
number of blocks. The same conclusions hold if no arc can enter a block and leave it at once. If such arcs are allowed
and each block has few vertices leading to another block, $W$ is such an average if and only if the weights of these
arcs are the marginals of a random set of arcs that a Hamilton cycle can be forced to use; this condition can fail. In the undirected regular case the
mere existence of a Hamilton cycle is known under weaker hypotheses over a wide range of degrees; the emphasis
here is on the random cycle, for arbitrary weighted digraphs. The main theorem, and these two results on blocks,
have been formalized in Lean~4.
\end{abstract}

\maketitle
\markboth{\MakeUppercase{Arc marginals of random Hamilton cycles}}{\MakeUppercase{Arc marginals of random Hamilton cycles}}

\setcounter{tocdepth}{1}
{\footnotesize\tableofcontents}

\section{Introduction}\label{sec:intro}

\subsection{The question}
Let $W$ be a doubly stochastic matrix indexed by a finite set $V$, with zero diagonal. We view it as a weighted
digraph. By the theorem of Birkhoff and von Neumann, $W$ is a convex combination of permutation matrices: there
is a random permutation $\sigma$ of $V$ with $\Prob(\sigma x=y)=W_{xy}$ for all $x,y$. The cycles of such a
permutation may be very short. We ask when $\sigma$ can be chosen so that it has a \emph{single} cycle, that is,
so that the arcs $(x,\sigma x)$ form an oriented Hamilton cycle of the support of $W$. In other words, we ask
when $W$ lies in the convex hull of the Hamilton cycles, the polytope of the asymmetric travelling salesman
problem.

Some condition beyond double stochasticity is needed. A Hamilton cycle leaves every nonempty proper set
$S\subset V$ at least once, so a necessary condition is
\begin{equation}\label{eq:subtour}
\sum_{x\in S,\ y\notin S}W_{xy}\ge 1\qquad(\emptyset\ne S\subsetneq V).
\end{equation}
It fails for instance if two vertices satisfy $W_{xy}+W_{yx}>1$: the set $S=\{x,y\}$ then sends total weight
$2-W_{xy}-W_{yx}<1$ to its complement. It also fails if $V$ splits into two halves that exchange little weight.
The first example concerns a small set and the second a large one. Our hypotheses rule out both, the first
by asking that $W$ have small norm on small sets and the second by asking for a spectral gap. Ruling out
these two obstructions does not obviously suffice. We give a sufficient condition for membership in this
polytope, for sparse expanding matrices, together with information on the random cycle that realises $W$.

\subsection{Admissible matrices}
The statement is asymptotic in a parameter $n$, which one may think of as the degree. Fix real numbers
$0<a<1$ and $B,D\ge1$, and a function $\nloc\colon\mathbb N\to\mathbb N$. Norms of matrices are Euclidean
operator norms, $W_{S,T}$ is the submatrix with rows $S$ and columns $T$, and $N=\abs V$.

\begin{definition}\label{def:admissible}
A nonnegative matrix $W$ on $V$ is \emph{admissible at scale $n$} if the following hold.
\begin{enumerate}[label=\textup{(H\arabic*)}]
\item\label{H1} $W$ is doubly stochastic, its diagonal vanishes, and $\log N\le n^{D}$.
\item\label{H2} $V=V_0\sqcup\dots\sqcup V_{r-1}$ with $1\le r\le n^{D}$, all classes have the same size, and
$W_{xy}>0$ with $x\in V_i$ implies $y\in V_{i+1}$, indices taken modulo $r$. We write $W_i$ for the block
$V_i\times V_{i+1}$.
\item\label{H3} $1-\sigma_2(W_i)\ge n^{-B}$ for every $i$, where $\sigma_2$ is the second largest singular value.
\item\label{H4} Every nonzero entry of $W$ is at least $n^{-D}$.
\item\label{H5} If $C\in\mathbb N$, $n\ge\nloc(C)$ and $\abs S,\abs T\le n^{C}$, then $\norm{W_{S,T}}\le n^{-a}$.
\end{enumerate}
\end{definition}

By \ref{H4} each row and each column has at most $n^{D}$ nonzero entries. By \ref{H5} with singletons, every
entry is at most $n^{-a}$, so the degrees are also at least $n^{a}$. Condition \ref{H5} says that $W$ looks like
a matrix with no dense spot, at all polynomial scales. It forces $V$ to be much larger than any power of $n$: if
$0<\abs{V_i}\le n^{C}$ and $n\ge\max(2,\nloc(C))$, then \ref{H5} gives $\norm{W_i}<1$, whereas a doubly stochastic
block has norm $1$. The classes of \ref{H2} are there to include bipartite graphs and other periodic supports; a
first reading may take $r=1$.

\begin{example}\label{ex:cube}
Let $W_{xy}=1/n$ if $x$ and $y$ are adjacent vertices of the hypercube $Q_n$, and $0$ otherwise. This matrix is
admissible at scale $n\ge2$, with $r=2$, $a=1/4$ and $B=D=1$, for a suitable $\nloc$ (Lemma~\ref{lem:cube}).
\end{example}

\subsection{The theorems}
A \emph{Hamilton cycle of $W$} is a cyclic permutation $H$ of $V$ with $W_{x,Hx}>0$ for all $x$; we identify it
with its set of arcs, and we write $H_i$ for the arcs of $H$ from $V_i$ to $V_{i+1}$. For a set of weights $Y$
on a block and two functions $f,g$, let
\[
\En_Y(f,g)=\sum_{x,y}Y_{xy}\,(f_x-g_y)^2 ;
\]
for a set of arcs we give each arc weight $1$. The functions $f$ (on tails) and $g$ (on heads) are independent,
even when $r=1$. Finally $\Ent(W)=-\sum_{x,y}W_{xy}\log W_{xy}$ and
$\Ent(\nu)=-\sum_H\nu(H)\log\nu(H)$.

\begin{theorem}[Realization]\label{thm:main}
For all $a,B,D$ there is a constant $C_0=C_0(a,B,D)$, and for every $\nloc$ there are a scale $n_0$ and a
sequence $\varepsilon_n\to0$, such that the following holds. If $n\ge n_0$ and $W$ is admissible at scale $n$,
then there is a probability distribution $\nu$ on the Hamilton cycles of $W$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\nu(xy\in H)=W_{xy}$ for all $x,y\in V$;
\item $\Ent(\nu)\ge\Ent(W)-N-\varepsilon_nN$;
\item every $H$ with $\nu(H)>0$ satisfies $\En_{H_i}(f,g)\le C_0\,\En_{W_i}(f,g)$ for all $i$, $f$, $g$.
\end{enumerate}
\end{theorem}

Already part (i) alone says that admissible matrices belong to the travelling salesman polytope. Part (ii) says
that the cycle is nearly as random as the marginals permit. When $W=A_G/d$ with $G$ a $d$-regular digraph and
$d\to\infty$, even a random permutation with these marginals, with no constraint on its cycles, has entropy at
most $\Ent(W)-N+o(N)$, by Br\`egman's bound on permanents~\cite{Bre73}: asking for a single cycle costs only $o(N)$. Part (iii) is a property of each cycle and not an average statement. By (i), the
average of $\En_{H_i}$ is $\En_{W_i}$; (iii) says that no cycle of the support exceeds this average by more than
the factor $C_0$, for any test functions. With $f=g$ indicating a set, it says that $H$ crosses every cut at
most $C_0$ times more often than $W$ does.

\begin{remark}\label{rem:pairs}
The same law satisfies $\nu(e,e'\in H)\le n^{D}W_eW_{e'}$ for two distinct arcs $e,e'$: the left side is at
most $\nu(e\in H)=W_e$, and it vanishes unless $W_{e'}\ge n^{-D}$.
\end{remark}

We do not settle here whether a local condition such as \ref{H5} is necessary.

Theorem~\ref{thm:main} is deduced by a convexity argument from a construction with approximate marginals,
Theorem~\ref{thm:approx} in Section~\ref{sec:exact}, which contains all the work.

\subsection{Consequences}
We record a few consequences; the proofs are in Sections~\ref{sec:consequences} and~\ref{sec:products}. Let $G$ be a
digraph in which every vertex has in-degree and out-degree $d$, and suppose that $W=A_G/d$ is admissible at scale
$n$. Then, for $n$ large,
\begin{itemize}
\item $G$ has an exact fractional Hamilton decomposition: a law on Hamilton cycles in which every arc has
probability $1/d$ (Corollary~\ref{cor:fractional});
\item the number of Hamilton cycles of $G$ is $\bigl((1+o(1))\,d/e\bigr)^{N}$, and this is already the number of
those which satisfy \textup{(iii)} (Corollary~\ref{cor:count}); in particular, if $G$ is the digraph of an
undirected graph, there are very many Hamilton cycles whose Laplacian is at most $2C_0/d$ times that of the graph.
\end{itemize}
For the hypercube we obtain that, for $n$ large, \emph{every} doubly stochastic weight on the arcs of $Q_n$ with entries between
$1/(2n)$ and $2/n$ is the vector of arc marginals of a random Hamilton cycle
(Corollary~\ref{cor:cubeweights}). No symmetry of the weight is
assumed. Finally, Theorem~\ref{thm:main} applies to Cartesian products of
many small strongly connected digraphs: we obtain a criterion for the existence of a Hamilton cycle in terms of the
periods and the cyclic classes of the factors, together with a random Hamilton cycle whose arc probabilities are prescribed
(Theorem~\ref{thm:product}).

\emph{Several blocks.} Section~\ref{sec:blocks} treats matrices whose rows and columns are grouped into blocks
which need not follow each other cyclically: the in-arcs of a vertex may lie in one block and its out-arcs in
another. Suppose that the blocks are connected to each other through such vertices, that each block satisfies, on its
own, the hypotheses on size, spectral gap and local norm, and that the nonzero entries are at least $n^{-D}$. If no
arc joins two such vertices, then the conclusions of Theorem~\ref{thm:main} hold, with no bound on the
number of blocks (Theorem~\ref{thm:blocks}); the proof is short and uses Theorem~\ref{thm:main} as it stands.
If such arcs are present, but each block has at most $n^{a'}$ such vertices with $a'<a$, then $W$ is \emph{realizable}, that is, it is
the matrix of arc marginals of a random Hamilton cycle of $W$, if and
only if the weights of these arcs are the marginals of a random set of arcs which a Hamilton cycle can be forced to
use (Theorem~\ref{thm:direct}); the bound on the entropy still holds. This condition is automatic if every cut between
blocks is crossed by at least three vertices in each direction (Corollary~\ref{cor:three}), and it can fail even when
every cut condition~\eqref{eq:subtour} holds (Proposition~\ref{prop:necklace}). This section was added in the second version of the paper; the statements of the
first version are unchanged.

\subsection{Relation to previous work}
To our knowledge, the statement of Theorem~\ref{thm:main}, a law on Hamilton cycles with exactly prescribed arc
marginals for weighted digraphs whose spectral gap is only assumed to be polynomially small, under a local
condition of the type of \ref{H5}, has not appeared before. The \emph{existence} of a Hamilton cycle under expansion hypotheses, on the other hand, is a much studied
question, and for undirected regular graphs much stronger results are known. 
In that case $W=A/d$ for a $d$-regular graph on $N$ vertices, and our hypotheses give a gap $\delta\ge n^{-B}$ and
$n^{a}\le d\le n^{D}$. Table~\ref{tab:existence} lists recent results. In the range of degrees that they cover,
they give a Hamilton cycle without any condition such as \ref{H5}, and our theorem adds nothing to the existence
statement. Below those degree thresholds, for instance when the gap is weak and $d$ is a small power of
$\log N$, the existence of a cycle under \ref{H3} and \ref{H5} does not follow from them. So the contribution of
this paper is not existence in the undirected regular case: it is the law, with its exact marginals and its
entropy, and the fact that the digraph and the weights are not assumed to be symmetric or uniform.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.52\textwidth}>{\raggedright\arraybackslash}p{0.18\textwidth}@{}}
\toprule
reference & hypotheses (undirected, regular) & conclusion\\
\midrule
Dragani\'c et al.~\cite{DMMPS26} & $C$-expanders with $C$ a large constant; this includes
$(N,d,\lambda)$-graphs with $d/\lambda$ large, at every degree & existence\\
M\"uyesser~\cite{Muy26} & $(N,d,\lambda)$-graphs with $\lambda\le(1-\delta)d$ and
$d\ge C\delta^{-6}\log^3N$ & existence\\
Brada\v{c}--Janzer~\cite{BJ26} & regular $\gamma$-expanders, bipartite or far from bipartite, of degree at least
a large power of $\gamma^{-1}\log N$ (which in the non-bipartite case also depends on the distance from being
bipartite) & existence\\
this paper & \ref{H1}--\ref{H5}: gap $n^{-B}$, degree in $[n^{a},n^{D}]$, small local norms; directed and weighted &
law with exact marginals and entropy\\
\bottomrule
\end{tabular}
\caption{Expansion hypotheses and Hamiltonicity.}\label{tab:existence}
\end{table}

For digraphs, Hamilton cycles in robust outexpanders of linear minimum semidegree were obtained by Lo and
Patel~\cite{LP18} with a weak, sublinear expansion parameter; we do not know of a result for deterministic regular
digraphs of polylogarithmic degree with a spectral gap.

\emph{Marginals.} For uniform weights some cases are known. Large regular robustly expanding digraphs of linear
degree decompose into Hamilton cycles (K\"uhn and Osthus~\cite{KO13,KO14}), and a cycle drawn from such a decomposition has exact
uniform marginals. For pseudorandom graphs with $d/\lambda$ large there are approximate
decompositions~\cite{DKLMPS}. Aigner-Horev, Hefetz and Person~\cite{AHP26} construct spread distributions on the
Hamilton cycles of bijumbled graphs, which bound the marginals from above up to a constant factor. For matchings,
hard-core distributions with prescribed marginals inside the matching polytope play a comparable role in the work
of Kahn~\cite{Kah00}; their independence properties are the subject of a paper of Kahn and
Kayll~\cite{KK97}.

\emph{Counting.} The number in Corollary~\ref{cor:count} has the same order as in the results of
Krivelevich~\cite{Kri12} for pseudorandom graphs under stronger spectral assumptions; for Dirac graphs, Cuckler
and Kahn~\cite{CK09a} express the number of Hamilton cycles through an entropy. The thinness property (iii) is
reminiscent of the thin trees used in approximation algorithms for the asymmetric travelling salesman
problem~\cite{AGMOS17,AOG15}, although we are not aware of a direct application.

\subsection{Conventions}
All statements are uniform: a term $o(1)$ tends to $0$ as $n\to\infty$ at a rate that depends only on the fixed
parameters and on $\nloc$, not on the matrix. Logarithms are natural. A quantity is \emph{negligible} if it is
$O(n^{-M})$ for every fixed $M$. The exponents of the hypotheses deteriorate a little at each reduction, from
$(a,B,D)$ to $(a/2,B+1,D+1)$; this happens a bounded number of times. The constants are chosen in a fixed order,
recalled where each is introduced; the number of levels $k$ is chosen after all the other combinatorial
parameters, and $n$ last.

\subsection{Organisation}
Section~\ref{sec:overview} explains the whole proof. Section~\ref{sec:exact} deduces Theorem~\ref{thm:main} from
Theorem~\ref{thm:approx}. Sections~\ref{sec:walks}--\ref{sec:moments} contain three general tools: walks on a
sparse block, a resampling lemma, and a matrix moment inequality. Sections~\ref{sec:matchings}
to~\ref{sec:network} contain the construction, and Section~\ref{sec:approximate} puts it together. Sections~\ref{sec:consequences} and~\ref{sec:products}
contain the consequences, and Section~\ref{sec:blocks} the case of several blocks. The paper is
self-contained apart from classical theorems that are quoted where they are used.

\section{Overview of the proof}\label{sec:overview}

We describe the whole argument, ignoring the values of the constants. A case to keep in mind is the uniform walk
of the hypercube $Q_n$: then $n$ is the dimension, there are $N=2^n$ vertices, the degrees are $n$, and there are
$r=2$ classes, the even and the odd vertices. Figure~\ref{fig:plan} shows how the pieces
depend on each other.

\subsection{Two reductions}
First, it is enough to hit the marginals approximately, provided that one can do so for every matrix close to
$W$: a separation argument then writes $W$ itself as an average (Section~\ref{sec:exact}). This is why we
construct, in Theorem~\ref{thm:approx}, a law with relative errors $o(1)$.

Second, the cyclic classes can be removed (Section~\ref{sec:classes}). Choose random perfect matchings from
$V_1$ to $V_2$, from $V_2$ to $V_3$, and so on up to $V_0$. A Hamilton cycle must now only decide, for each
vertex of $V_0$, to which chain it jumps, and this is a problem on $V_0$ with a single class. From now on $r=1$.

\subsection{Drawing a random permutation, then repairing it}
A random perfect matching of the support taken with probability proportional to the product of its weights,
that is a permutation $h$ with probability proportional to $\prod_xW_{x,h(x)}$, has two good features. Its density with respect to the product of the weights is at most
$e^{N}$, by the van der Waerden permanent inequality, which is exactly the loss allowed in
\eqref{eq:approxdens}. And its marginals are close to $W$. Heuristically it has about $\log N$ cycles, not one. The idea is to
change it in very few places so that it becomes a single cycle. ``Very few'' must be understood strongly: the
changed arcs should be invisible in the marginals, in the density and in the energy.

To change a matching $h$ one uses cycles: if $u_1,\dots,u_\ell$ are tails, give to each $u_i$ the current head
of $u_{i+1}$. We weight $h$ slightly differently from the uniform law, so that the moves along \emph{long}
cycles become reversible (Section~\ref{sec:matchings}). Reversibility gives the marginals, controls all the
energy forms of $h$ at once through a moment inequality (Section~\ref{sec:moments}), and lets us count how many
ways there are to reach a given state, which is what a resampling argument needs
(Section~\ref{sec:resampling}).

\subsection{Levels}
We then split the vertices at random into $k$ levels $V_0,\dots,V_{k-1}$, where $k$ is a large constant, and keep
only the arcs from a level to the next one (Figure~\ref{fig:levels}). Short cycles disappear, and modifications
made at different levels do not interfere. The delicate point is that each passage
$V_j\to V_{j+1}$ must keep a doubly stochastic weight with a spectral gap of order $n^{-B}$, which may be much
smaller than the random fluctuations of the degrees. It works because slowly mixing functions cannot
concentrate on small sets, so that their energy is a sum of many tiny independent contributions
(Section~\ref{sec:slicing}).

Keeping only the arcs from one level to the next divides every degree by $k$, so a matching drawn at fixed levels
is about $k^{N}$ times more concentrated than \eqref{eq:approxdens} allows. This is recovered from the choice of
the levels, which is random: a given Hamilton cycle goes up one level at each step only for a proportion of about
$k^{-N}$ of the level assignments. The two factors cancel (\S\ref{sec:approximate}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.1cm,y=0.55cm]
\foreach \j/\lab in {0/V_0,1/V_1,2/V_2,3/V_3,4/{V_{k-1}}}{
  \draw[rounded corners=4pt,gray] (\j-0.18,-0.4) rectangle (\j+0.18,4.4);
  \node[below] at (\j,-0.5) {$\lab$};
  \foreach \y in {0,1,2,3,4} \node[pt] (p\j\y) at (\j,\y) {};
}
\foreach \j/\k in {0/1,1/2,2/3}{
  \foreach \y/\z in {0/1,1/0,2/2,4/3} \draw[freearc,gray] (p\j\y)--(p\k\z);
}
\draw[lmk] (p03)--(p14); \draw[lmk] (p14)--(p23); \draw[lmk] (p23)--(p34);
\draw[freearc,gray] (p13)--(p24);
\node at (3.5,2) {$\cdots$};
\draw[freearc,gray,rounded corners=8pt] (p42)-- ++(0.45,0) -- ++(0,3.2) -- (-0.45,5.2) -- (-0.45,2) -- (p02);
\end{tikzpicture}
\caption{Arcs go from a level to the next, and from $V_{k-1}$ back to $V_0$. A few of them (thick) are imposed
in advance: the landmarks.}\label{fig:levels}
\end{figure}

\subsection{Landmarks}
Before drawing the matchings, we impose a very sparse set of arcs, the \emph{landmarks}, and draw the matchings
only on the places that remain free. We then repair the draw by local moves until \emph{every cycle of the
resulting permutation passes through a landmark} (Section~\ref{sec:landmarks}). The bad events are a short cycle
without landmark, or a long stretch without landmark, and the repair redirects such a stretch into short walks
that end at landmarks. After this step the only thing that matters is how the landmarks are connected to each
other: the rest of the random permutation merely fills the gaps.

To be able to redirect a stretch we need to reach landmarks from everywhere in a fixed number $t$ of steps. We
therefore keep two sparse sets of \emph{marks}: a set $A$ of vertices where a landmark path starts, and a set $Z$
of vertices where one ends. A repair takes a long stretch and replaces one of its arcs by a walk of $t$ steps to
$A$, and a later one by a walk of $t$ steps from $Z$; this is done in three disjoint windows of the stretch, which
is what makes the number of ways of reaching a state small enough (Section~\ref{sec:landmarks}). The walks of $t$
steps spread a point almost uniformly, so that they end in $A$ with a predictable probability, small but only
polynomially so.

\subsection{Exchangers}
The landmarks are chosen as a connected network of small gadgets, which we call exchangers. An exchanger is
built from an alternating cycle $L_0R_1L_1R_2\cdots$ between two consecutive levels, of length divisible by
four, together with return paths from $R_i$ to $L_{i+1}$ for $i\ne0,1$. Its two halves, the arcs $L_iR_i$ and
the arcs $L_iR_{i+1}$, are two ways to cross it (Figure~\ref{fig:exchanger}). In both, the permutation goes through the exchanger along
two paths, its \emph{traversals}, which enter at $L_1$ and $L_2$ and leave at $R_0$ and $R_1$; changing from one
half to the other exchanges the two exits. So if the two traversals lie on different cycles of the permutation,
switching merges these cycles. The length of the alternating cycle is divisible by four,
which is what makes the two exits exchange. Since the exchangers are connected to each other by further paths,
and every cycle meets the network, repeating this yields a single Hamilton cycle (Section~\ref{sec:network}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.15cm,y=1.15cm,font=\small]
\foreach \p in {0,1}{
\begin{scope}[xshift=\p*6.4cm]
\foreach \i in {0,1,2,3}{
 \node[pt,label=above:$L_{\i}$] (L\i) at (\i,1.6) {};
 \node[pt,label=below:$R_{\i}$] (R\i) at (\i,0) {};}
\foreach \i in {0,1,2,3}{
 \pgfmathtruncatemacro{\j}{mod(\i+\p,4)}
 \draw[lmk] (L\i)--(R\j);}
\draw[freearc,densely dashed] (R2)--(L3);
\draw[freearc,densely dashed] (R3)--(L0);
\end{scope}}
\end{tikzpicture}
\caption{An exchanger with $s=4$; the bridges are dashed. Left: the traversals are $L_1\to R_1$ and
$L_2\to R_2\to L_3\to R_3\to L_0\to R_0$. Right, after switching: $L_1\to R_2\to L_3\to R_0$ and
$L_2\to R_3\to L_0\to R_1$. The destinations of $L_1$ and $L_2$ are exchanged.}\label{fig:exchanger}
\end{figure}

The paths of the network are chosen simultaneously as random walks conditioned to
avoid each other (Section~\ref{sec:routing}).

\subsection{Why the output is what we want}
The final cycle differs from the random matching only on the landmarks and on the places touched by the repairs,
a proportion $o(n^{-M})$ for any fixed $M$. Hence each arc keeps, up to a factor $1+o(1)$, the probability it had
in the random matching; the density is at most $e^{N+o(N)}w(H)$; and the energy of $H$ is that of the matching
plus that of a set of arcs so sparse that slowly mixing functions do not see it
(Section~\ref{sec:approximate}).

Two technical points occur there. The number of vertices need not be divisible by $k$, so a few arcs are first
contracted to single points. And the levels are drawn inside small \emph{packets} of vertices that contain no arc,
which makes the arcs of different packets independent enough for the slicing. For the energy, the arcs of $H$ are
split into those of the initial matching, controlled by the moment inequality, and all the others (contracted
arcs, landmarks, repaired arcs), which form a partial matching on a very sparse set of places.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[node distance=5mm and 7mm]
\node[box] (ex) {\S\ref{sec:exact}\\ exact marginals};
\node[box,below=of ex] (ap) {\S\ref{sec:approximate}\\ Theorem~\ref{thm:approx}, one class};
\node[box,right=of ex] (cl) {\S\ref{sec:classes}\\ remove classes};
\node[box,below=of ap] (sys) {\S\ref{sec:network}\\ network, one cycle};
\node[box,left=of sys] (sl) {\S\ref{sec:slicing}\\ levels};
\node[box,below left=6mm and -6mm of sys] (lm) {\S\ref{sec:landmarks}\\ landmarks};
\node[box,below right=6mm and -6mm of sys] (ro) {\S\ref{sec:routing}\\ routing};
\node[box,below=of lm] (ma) {\S\ref{sec:matchings}\\ reversible matchings};
\node[box,left=of ma] (to) {\S\S\ref{sec:walks}--\ref{sec:moments}\\ tools};
\draw[->] (ap)--(ex); \draw[->] (cl)--(ex); \draw[->] (sys)--(ap); \draw[->] (sl)--(ap);
\draw[->] (lm)--(sys); \draw[->] (ro)--(sys); \draw[->] (ma)--(lm); \draw[->] (to)--(sl);
\draw[->] (to)--(ma); \draw[->] (ma) to[out=0,in=0,looseness=1.6] (ap);
\end{tikzpicture}
\caption{Logical structure. The reduction of \S\ref{sec:classes} also uses the matchings of
\S\ref{sec:matchings}.}\label{fig:plan}
\end{figure}

\subsection{Notation}\label{ssec:notation}
Table~\ref{tab:notation} lists the notation used across several sections. Letters not in the table are local.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.68\textwidth}@{}}
\toprule
$n$; $N$; $r$ & scale parameter; number of vertices; number of cyclic classes\\
$(a,B,D)$; $\nloc$ & exponents of (H1)--(H5); threshold of the local condition\\
$\En_Y$; gap; $U_\beta$ & energy; spectral gap; slow space (\S\ref{ssec:slow})\\
vertex; piece; place & vertex of $W$; vertex or contracted arc; an exit or an entrance\\
site & variable or exit on which the resampling lemma acts\\
$h$; $h^C$; $\muh$ & matching; matching after the move along $C$; product law\\
$K_h(C)$; $U(C)$; $L$ & weight of a move; rows on whose matching it depends; least length of a move\\
$\Gamma$; $p_\alpha$ & constant of the resampling lemma; bound on an action's probability\\
$k$; $V_j$; $\ell$ & number of levels; level; its size\\
$\mathsf R$; $D_*$; $\Pfree$ & landmarks; pieces that they touch; walk on free places\\
$A$, $Z$; $t$; $\chi$ & marks; length of the access walks; mark density\\
$L_i,R_i$ & vertices of an exchanger (not to be confused with the length $L$)\\
$s$ & size of supports of actions (\S\ref{sec:resampling}); half-length of an exchanger; a local index elsewhere\\
$M$ & an arbitrary precision exponent\\
\bottomrule
\end{tabular}
\caption{Notation.}\label{tab:notation}
\end{table}

\section{From approximate to exact marginals}\label{sec:exact}

We first state the construction with approximate marginals.

\begin{theorem}[Approximate construction]\label{thm:approx}
Under the quantifiers of Theorem~\ref{thm:main} there is a distribution $\pi$ on the Hamilton cycles of $W$ such that every cycle of
its support satisfies \textup{(iii)} of that theorem, and, uniformly,
\begin{align}
\abs{\pi(e\in H)-W_e}&\le\varepsilon_nW_e&&\text{for every arc }e,\label{eq:approxmarg}\\
\pi(H)&\le e^{N+\varepsilon_nN}\,w(H)&&\text{where }w(H)=\textstyle\prod_{e\in H}W_e.\label{eq:approxdens}
\end{align}
\end{theorem}

In this section we assume it and deduce Theorem~\ref{thm:main}. The only idea is that a point which can be
approached from every side lies in the convex hull.

\begin{lemma}\label{lem:convex}
Let $W$ be doubly stochastic and $0<\delta\le1/2$. Suppose that for every doubly stochastic $Y$ with the support
of $W$ and $\abs{Y-W}\le\delta W$ entrywise there is a law $\pi_Y$ on the Hamilton cycles of $W$ whose matrix of
arc marginals $p(Y)$ satisfies $\abs{p(Y)-Y}\le\varepsilon Y$, where $\varepsilon<\delta/(1+\delta)$. Then $W$
is the matrix of arc marginals of a limit of mixtures of the laws $\pi_Y$.
\end{lemma}

\begin{proof}
Let $\mathcal Z$ be the space of matrices supported on the support of $W$ with all row and column sums zero, with the norm
$\norm F_{\mathcal Z}=\max_e\abs{F_e}/W_e$. Take a nonzero linear form $\lambda$ on $\mathcal Z$, with dual norm $\norm\lambda_*$,
choose $F$ with $\norm F_{\mathcal Z}=1$ and $\lambda(F)=\norm\lambda_*$, and let $Y=W+\delta F$. Then $p(Y)-W$ belongs to
$\mathcal Z$, and since $Y\le(1+\delta)W$,
\[
\lambda\bigl(p(Y)-W\bigr)=\lambda\bigl(p(Y)-Y\bigr)+\delta\norm\lambda_*
\ge\bigl(\delta-\varepsilon(1+\delta)\bigr)\norm\lambda_*>0 .
\]
Hence no linear form separates $0$ from the closed convex hull of the points $p(Y)-W$, which therefore
contains~$0$. There are finitely many Hamilton cycles, so the corresponding mixtures of the laws $\pi_Y$ have a
convergent subsequence, and its limit has marginals $W$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $W$ be admissible at scale $n$ and $\delta\le1/2$. Every matrix $Y$ as in the lemma is admissible at scale $n$
with the parameters $(a/2,B+1,D+1)$ and a threshold function $\nloc'$ depending only on $a$ and $\nloc$, when $n$
is large: the energies of $Y$ and $W$ differ by a factor at most $1+\delta$, which controls the spectral gap; the
entries are at least $n^{-D}/2$; and $\norm{Y_{S,T}}\le(1+\delta)\norm{W_{S,T}}$ because the entries are
nonnegative. So Theorem~\ref{thm:approx} applies to all of them with the same errors $\varepsilon_n$. Put
$\delta_n=3\varepsilon_n+1/n$. For $n$ large, $\delta_n\le1/2$ and $\varepsilon_n<\delta_n/(1+\delta_n)$, and
Lemma~\ref{lem:convex} gives a law $\nu$ with marginals exactly $W$. This is (i).

Each $H$ in the support of some $\pi_Y$ satisfies
$\En_{H_i}\le C\,\En_{Y_i}\le C(1+\delta_n)\En_{W_i}$, where $C$ is the constant of Theorem~\ref{thm:approx} for
the exponents $(a/2,B+1,D+1)$. The support of $\nu$ consists of such cycles, so (iii) holds with $C_0=2C$.

Finally $\pi_Y(H)\le e^{N+o(N)}w_Y(H)$ by \eqref{eq:approxdens}, where $w_Y$ is computed with $Y$, and
$w_Y(H)\le(1+\delta_n)^Nw(H)=e^{o(N)}w(H)$. The bound $\pi_Y(H)\le e^{N+o(N)}w(H)$ passes to mixtures and
limits, hence to $\nu$. Taking the expectation of $-\log\nu(H)$ and using (i),
\[
\Ent(\nu)\ge-N-o(N)-\sum_H\nu(H)\sum_{e\in H}\log W_e=-N-o(N)-\sum_eW_e\log W_e ,
\]
which is (ii).
\end{proof}

The rest of the paper is devoted to Theorem~\ref{thm:approx}.

\section{Walks on a sparse block}\label{sec:walks}

Throughout the construction we work with doubly stochastic blocks with a polynomial spectral gap and no dense
spot. We collect here the four facts about them that are used: short products are small; an error in the degrees
can be corrected; deleting a sparse set of places does not close the gap; and slowly mixing functions do not
concentrate on small sets.

\subsection{Blocks, energy, gap}
A \emph{block} $W$ has a set of rows $I$ and a set of columns $I'$, with $\abs I=\abs{I'}$ for a doubly stochastic
block. We regard it as a weighted bipartite graph on the \emph{places} $I\sqcup I'$, so that the tail and the head
of an arc are different places even if they are the same vertex. For a symmetric weight $Y$ on the edges of a
graph with weighted degrees $r_v>0$, let $P_{vu}=Y_{vu}/r_v$, let $\ip fg_r=\sum_vr_vf_vg_v$, and let
\[
\En_Y(f)=\sum_{\{u,v\}}Y_{uv}(f_u-f_v)^2=\ip f{(I-P)f}_r .
\]
The \emph{gap} of $Y$ is the largest $\lambda$ with $\En_Y(f)\ge\lambda\min_c\sum_vr_v(f_v-c)^2$. For a doubly
stochastic block, $r\equiv1$, the walk $P$ on places is the symmetric matrix made of $W$ and $W^{\top}$, and the
gap is $1-\sigma_2(W)$.

Condition \ref{H5} will be used on many matrices derived from $W$, with slightly worse exponents. We give it a
name.

\begin{definition}
A family of nonnegative matrices $A$ (depending on $n$, square or rectangular) is \emph{dispersed with exponents
$(a,D)$} if each row and column has at most $n^{D}$ nonzero entries, and if for every fixed $C$, all large $n$
and all $\abs S,\abs T\le n^{C}$ one has $\norm{A_{S,T}}\le c_{\rm d}n^{-a}$, where $c_{\rm d}$ is a constant.
\end{definition}

Taking singletons shows that the entries of a dispersed matrix are at most $c_{\rm d}n^{-a}$. A dispersed doubly
stochastic block has more than $n^{C}$ rows for every $C$, if $n$ is large.

\subsection{Short products}
\begin{lemma}\label{lem:prod}
Consider dispersed matrices whose row sums \emph{and} column sums are at most $1$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For fixed $j$ and sets $S,T$ of polynomial size, $\norm{(A_1\cdots A_j)_{S,T}}=O_j(n^{-aj})$.
\item For every $M$ there is $J(M)$ such that every product of at least $J(M)$ factors has all its entries at
most $n^{-M}$.
\end{enumerate}
The same holds if factors are transposed, composed with bijections, or have some entries erased.
\end{lemma}

\begin{proof}
Starting from $S$, after each step only a set of polynomial size can be reached. Restrict each factor to these
sets and multiply the norms. For (2), apply (1) with singletons to the last $J$ factors; the product of the
factors preceding them has row sums at most $1$, so it does not increase the largest entry.
\end{proof}

\subsection{Correcting degrees}
On a bipartite graph let $\sigma_v=\pm1$ indicate the side of $v$.

\begin{lemma}\label{lem:poisson}
Let $Y$ be a connected bipartite weighted graph with at most $\exp(O(n^{D}))$ vertices, with $r$ and $1/r$
polynomially bounded and gap at least $n^{-B}$. Let $z$ be a function with $\sum_v\sigma_vz_v=0$, let
$f_v=\sigma_vz_v/r_v$, and let $j\ge0$ be an integer. There is a signed change $\Delta Y$ of the weights whose
degrees are $\sum_v\Delta Y_{uv}=z_u$, and such that on every edge $e$,
\begin{equation}\label{eq:diffusion}
\abs{\Delta Y_e}\le C\,Y_e\Bigl(\sum_{i<j}\norm{P^if}_\infty+n^{B+D}\norm{P^jf}_\infty\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
The function $f$ has mean zero for the weights $r$. The lazy walk $Q=(I+P)/2$ has its spectrum in
$[0,1-n^{-B}/2]$ on such functions. Comparing the uniform and the Euclidean norms costs a factor
$(\sum r/\min r)^{1/2}\le\exp(O(n^{D}))$, so that there is $s=C'n^{B+D}$ with
$\norm{Q^sh}_\infty\le\norm h_\infty/2$ for all centred $h$. As $Q$ contracts the uniform norm, the series
\[
g=\sum_{i<j}P^if+\tfrac12\sum_{\ell\ge0}Q^\ell P^jf
\]
converges, its uniform norm is at most a constant times the bracket in \eqref{eq:diffusion}, and $(I-P)g=f$
since $I-P=2(I-Q)$. Put $\Delta Y_{uv}=\sigma_uY_{uv}(g_u-g_v)$. This is symmetric in $u,v$, and the sum over $v$
equals $\sigma_ur_uf_u=z_u$.
\end{proof}

\subsection{Sparse deletions}
\begin{lemma}\label{lem:loss}
Let $Y$ have gap at least $n^{-B}$. Delete some vertices and edges, let $\eta_v$ be the fraction of its degree
lost by a remaining vertex $v$, and set $\eta=0$ on deleted vertices. If for a fixed $j$ one has
$\norm\eta_\infty=o(1)$ and $\norm{P^j\eta}_\infty=o(n^{-B})$, then the remaining weight has gap at least
$(1-o(1))$ times that of $Y$.
\end{lemma}

\begin{proof}
Let $f$ be a function on the remaining vertices with mean zero for the old degrees, extended by $0$. The energy
lost is at most $2\norm{\sqrt\eta f}_r^2$. Write $f=(I-P^j)f+P^jf$. A telescoping sum and
$(1-x)^2\le2(1-x)$ on $[-1,1]$ give $\norm{(I-P^j)f}_r^2\le2j^2\En_Y(f)$. Jensen's inequality and reversibility
give $\norm{\sqrt\eta\,P^jf}_r^2\le\norm{P^j\eta}_\infty\norm f_r^2$. As $\norm f_r^2\le n^{B}\En_Y(f)$, the loss
is $o(\En_Y(f))$. On the remaining graph the degrees are smaller, so the variance is at most $\norm f_r^2$.
\end{proof}

\begin{corollary}\label{cor:removal}
Let $W$ be a doubly stochastic block, dispersed with exponents $(a,D)$, with at most $\exp(O(n^{D}))$ places and
gap at least $n^{-B}$. Fix $0\le\alpha<a$, $C\ge D$ and $K$. There is $j_0=j_0(a,B,D,C,\alpha)$ with the
following property. Remove equally many rows and columns, and some edges, and let $Y$ be the set of remaining
places that lose an edge. Suppose that each of them loses at most $Kn^{\alpha}$ edges and that every ball of
radius $j_0$, in the graph of the original support, contains at most $Kn^{C}$ points of $Y$. Then the remaining
support carries a doubly stochastic weight
\[
W'=\bigl(1+O(n^{\alpha-a})\bigr)W
\]
with gap at least $(1-o(1))$ times that of $W$.
\end{corollary}

\begin{proof}
The fraction $\eta$ of degree lost is $O(n^{\alpha-a})$ and supported on $Y$. For $j\le j_0$ the row $v$ of
$P^j\eta$ only sees $Y\cap B(v,j)$, of size at most $Kn^{C}$, so Lemma~\ref{lem:prod} gives
$\norm{P^j\eta}_\infty=O_j(n^{C/2-aj})$. Choose $j_0$ so that this is at most $n^{-2B-2D-5}$. By
Lemma~\ref{lem:loss} the remaining graph has the required gap; in particular it is connected. To restore the
degrees we apply Lemma~\ref{lem:poisson} with $z=\eta$: as many rows as columns were removed, so
$\sum\sigma_vz_v=0$. The walk on the remaining graph is bounded by twice $P$, so its $j_0$-th power is as small
as above. The correction has relative size $O(n^{\alpha-a})$, and a relative change $o(1)$ of the weights changes
the gap by a factor $1+o(1)$.
\end{proof}

\subsection{Slow functions do not concentrate}\label{ssec:slow}
Let $P$ be the walk on the places of a dispersed doubly stochastic block with gap at least $n^{-B}$. For a fixed
$\beta>0$ let $U_\beta$ be the span of the eigenvectors of $P$ whose eigenvalue has modulus at least $\beta$
(including $-1$). These are the \emph{slow} functions. Every $g\in U_\beta$ can be written $g=P^jv$ with
$\norm v_2\le\beta^{-j}\norm g_2$; by Jensen's inequality and the symmetry of $P$, for every set $T$ of places,
\begin{equation}\label{eq:smallmass}
\sum_{x\in T}g_x^2\le\beta^{-2j}\,\norm{P^j\1_T}_\infty\,\norm g_2^2 .
\end{equation}
If $g$ has mean zero, then $\norm g_2^2\le n^{B}\En_P(g)$. By Lemma~\ref{lem:prod}, the factor
$\norm{P^j\1_T}_\infty$ is smaller than any prescribed power of $n$ for $j$ large, provided that $T$ has
polynomial size, or more generally that $T$ has at most $n^{C}$ points in every ball of radius $j$ (where $j$ is
chosen after $C$). In particular the forms $g\mapsto g_x^2$ and $g\mapsto(g_x-g_y)^2$, on the centred part of
$U_\beta$ normed by the energy, have negligible norm, uniformly in $x,y$. This is what makes matrix
concentration work in this paper: a slow function is never carried by a few places.

\section{Repairing a random object without losing its law}\label{sec:resampling}

We shall draw an object with a known law and then remove its defects by local replacements, in the spirit of the
algorithm of Moser and Tardos~\cite{MT10} for the local lemma~\cite{EL75}; control of the law of the output in
that framework goes back to Haeupler, Saha and Srinivasan~\cite{HSS11}; for commutative algorithms see also
Iliopoulos~\cite{Ili18} and Harris, Iliopoulos and Kolmogorov~\cite{HIK25}. We need to
know three things about the result: that the procedure stops; that the final law is not much more concentrated
than the initial one, for the entropy bound; and that few sites are touched, for the marginals and the energies.
All three follow from one sum over witness trees.

\subsection{Actions}
The case to have in mind is that of Section~\ref{sec:landmarks}: a configuration is a matching, a site is one of
its rows, and an action replaces $h$ by $h^{C}$ for a few long cycles $C$. Its support is the set of rows that
determine the action (the exits of the defect and the sets $U(C)$); it contains all the rows whose values change.
The index is the first exit of the defect.
Let $\Omega$ be a nonempty finite set of configurations on a set $V_*$ of \emph{sites}, and $\mu>0$ a measure on
$\Omega$. An \emph{action} $\alpha$ has an index $i(\alpha)\in V_*$, a support $S_\alpha\ni i(\alpha)$ of size at
most $s$, two local states on $S_\alpha$ (\emph{before} and \emph{after}), and a number $p_\alpha\ge0$. It
replaces the first local state by the second one, and it maps into $\Omega$ every configuration of $\Omega$ that
shows the state before. Some states are declared \emph{unsatisfactory}. A rule chooses, in each unsatisfactory
state, an index, and then draws an applicable action with that index, each action $\alpha$ with probability at
most $p_\alpha$ (there is always at least one, and these probabilities add up to $1$). Let
\[
\Gamma=\max_{v\in V_*,\,y\in\Omega}\
\sum_{\alpha:\,v\in S_\alpha,\ y\in\alpha(\Omega)}p_\alpha\,\frac{\mu(\alpha^{-1}y)}{\mu(y)} .
\]
The quantity $\Gamma$ measures, looking backwards from the state $y$, the total weight of the actions that could
have just produced $y$ at the site $v$.

\begin{lemma}\label{lem:witness}
Suppose that $8s\Gamma\le1/2$. Starting from the law $\mu/\mu(\Omega)$, the rule stops almost surely. Let $\mu'$
be the final law, and let $I_v$ indicate that $v$ lies in the support of some action that was used. With an
absolute constant $C$,
\begin{align}
\mu'(y)&\le\frac{\mu(y)}{\mu(\Omega)}\,e^{C\Gamma\abs{V_*}},\label{eq:statedensity}\\
\E\prod_v(1+\omega_vI_v)&\le\exp\Bigl(C\Gamma\sum_v\omega_v\Bigr)\qquad\bigl(0\le\omega_v\le1/(2s)\bigr).
\label{eq:touched}
\end{align}
\end{lemma}

\begin{proof}
Normalise $\mu$. \emph{Forests.} In a run of the procedure, select some of the actions performed. Read the run
backwards and retain an action if it is selected or if its support meets that of an action already retained. In the
second case make it a child of one of those that it meets, one of maximal depth (ties broken by a fixed rule);
its depth is one more than that of its parent. The other retained actions are roots. Two retained actions whose
supports meet have different depths, the older one being deeper. Consequently: (a) the retained actions of a
given index are the first ones drawn for that index, in an order that can be read from the forest; (b) the roots
have disjoint supports, hence distinct indices; (c) one may apply to the initial state the retained actions only,
by decreasing depth, because no omitted older action touched their supports.

By (a) and induction on the number of prescriptions left, for a given initial state the probability that a given
labelled forest occurs is at most $\prod p_\alpha$. \emph{Summing backwards.} Sum over the initial state $x$ and
the compatible labels. If $y$ is the state obtained by the retained actions, then
$\mu(x)\prod p_\alpha=\mu(y)\prod p_\alpha\,\mu(\alpha^{-1}z)/\mu(z)$, the ratios being taken in the
intermediate states $z$ met when the actions are undone, from the roots to the leaves. Once the shape of the
forest (a sequence of plane trees) is fixed, a root costs at most $\abs{V_*}\Gamma$ (choose a site, then an
action) and a child at most $s\Gamma$ (its site is chosen in the support of its parent). There are at most
$4^{m-1}$ plane trees with $m$ nodes.

\emph{Termination.} Selecting a single action gives a tree, and two different times give different trees by (a).
Hence the expected number of actions is at most
$\sum_{m\ge1}4^{m-1}\abs{V_*}\Gamma(s\Gamma)^{m-1}=\abs{V_*}\Gamma/(1-4s\Gamma)$.

\emph{Density.} Select all the actions of a run that ends in $y$. The forest and $y$ determine the initial state.
By (b), a forest with $q$ trees corresponds to $q!$ ordered sequences of trees, whence
$\mu'(y)\le\mu(y)\sum_q\frac1{q!}\bigl(\abs{V_*}\Gamma/(1-4s\Gamma)\bigr)^q$.

\emph{Touched sites.} Expand the product as $\sum_J\prod_{v\in J}\omega_v\,\1[\text{all sites of $J$ are
touched}]$. For each $v\in J$ select the last action that touches it and give it the label $v$. Every root then
carries at least one label. Bounding by the sum over all forests and all attributions of labels, a node of action
$\alpha$ costs an extra factor $\prod_{v\in S_\alpha}(1+\omega_v)\le e^{1/2}$, and, if it is a root,
$\prod_{v\in S_\alpha}(1+\omega_v)-1\le e^{1/2}\sum_{v\in S_\alpha}\omega_v$. So a root costs
$e^{1/2}\Gamma\sum_v\omega_v$ and a child $e^{1/2}s\Gamma$. The same division by $q!$ gives \eqref{eq:touched}.
\end{proof}

\begin{corollary}\label{cor:touched}
Let $c\ge0$ on $V_*$ have total mass at most $1$ and maximum $m$, and let $\delta\ge4C\Gamma$. Then
$\Prob(\sum_vc_vI_v\ge\delta)\le e^{-\delta/(8sm)}$. Moreover $\Prob(I_v=1)\le C\Gamma$ for every $v$.
\end{corollary}

\begin{proof}
Apply \eqref{eq:touched} with $\omega=c/(2sm)$, using $\log(1+\omega)\ge\omega/2$, then Markov's inequality. For
a single site let its weight tend to $0$.
\end{proof}

\subsection{Tests on independent variables}\label{ssec:tests}
In the simplest use, independent variables with finitely many values are subject to at most $\exp(n^{O(1)})$
\emph{tests}; each test reads polynomially many variables and each variable is read by polynomially many tests.
If each test fails with probability at most $\exp(-n^{\gamma})$ for a fixed $\gamma>0$, then all tests can be
satisfied by redrawing the variables of a failed test as long as there is one. This is the case of
Lemma~\ref{lem:witness} in which the sites are the variables and the tests, $p_\alpha$ is the probability of the
new values, and the sum defining $\Gamma$, for a given test, is the probability that this test fails. Hence
$\Gamma\le n^{O(1)}e^{-n^{\gamma}}$. In particular a given set of $n^{O(1)}$ variables is touched only with
negligible probability.

We also need to know that the redrawn variables are spread out, as seen by the walk.

\begin{lemma}\label{lem:spread}
Let $P$ be the walk on a dispersed block with at most $\exp(O(n^{D}))$ places, and run the procedure above on
variables each of which affects $n^{O(1)}$ places, each place being affected by $n^{O(1)}$ variables. Let $T$ be
the set of places affected by the variables that are touched. For every $M$ there is a fixed $j$ such that
$\norm{P^j\1_T}_\infty\le n^{-M}$ except with probability at most $\exp(-n^{M+1})$.
\end{lemma}

\begin{proof}
For a row $f$ of $P^j$, give to each variable the sum of $f$ over the places that it affects. These coefficients
have a polynomial total, with an exponent independent of $j$, and a maximum as small as we wish if $j$ is large
(Lemma~\ref{lem:prod}). Divide by the bound on the total, apply Corollary~\ref{cor:touched} with
$\max(M,D)+1$ in place of $M$, and take the union over the rows.
\end{proof}

\section{Controlling many quadratic forms at once}\label{sec:moments}

The energy of a random matching is a quadratic form on a space whose dimension is comparable to $N$, and we need
to bound it for all functions simultaneously. We do so with traces of high powers. One inequality serves both for
independent choices (Section~\ref{sec:slicing}) and for perfect matchings, whose edges are not independent
(Section~\ref{sec:matchings}): the only input is a reversible dynamics. The argument is a variant of the method of exchangeable pairs for
matrices of Mackey, Jordan, Chen, Farrell and Tropp~\cite{MJCFT14}: here the reversible kernel need not be
stochastic, and the variance proxy is bounded by the matrix itself. We write $X\preceq Y$ if $Y-X$ is
positive semidefinite.

\begin{lemma}\label{lem:moments}
Let $\mu>0$ be a probability on a finite set, $K\ge0$ a reversible kernel, that is
$\mu(h)K(h,h')=\mu(h')K(h',h)$ (no condition on the row sums), and $X(h)\succeq0$ symmetric matrices of order
$m$. Let $\mathcal D(h)=\sum_{h'}K(h,h')(X(h)-X(h'))$ and $\mathcal V(h)=\sum_{h'}K(h,h')(X(h)-X(h'))^2$. If
$\mathcal D\succeq cX-bI$ and $\mathcal V\preceq\delta(X+I)$ with $c>0$ and $b,\delta\ge0$, then for every integer $q\ge2$,
\[
\E_\mu\tr X^q\le m\,\bigl(\max\{1,(b+2q\delta)/c\}\bigr)^q .
\]
\end{lemma}

\begin{proof}
For $X,Y\succeq0$ one has $\tr(X-Y)(X^{q-1}-Y^{q-1})\le(q-1)\tr(X-Y)^2(X^{q-2}+Y^{q-2})$: expanded in
eigenbases of $X$ and $Y$, both traces carry the same weights, and one applies the mean value theorem to the
eigenvalues. By reversibility, with $X=X(h)$ and $X'=X(h')$,
\begin{align*}
c\,\E\tr X^q-b\,\E\tr X^{q-1}&\le\E\tr\mathcal D X^{q-1}
=\tfrac12\E\sum_{h'}K\,\tr(X-X')(X^{q-1}-X'^{q-1})\\
&\le(q-1)\,\E\tr\mathcal V X^{q-2}\le(q-1)\delta\,\E\tr(X^{q-1}+X^{q-2}).
\end{align*}
If $u=(\E\tr X^q/m)^{1/q}>1$, then by H\"older's inequality the normalised moments of orders $q-1$ and $q-2$
are at most $u^{q-1}$. Divide by $mu^{q-1}$.
\end{proof}

\begin{lemma}\label{lem:sampling}
Let $0\preceq X_i\preceq A_i$ be random forms on a space of dimension at most $\exp(n^{O(1)})$, where the $A_i$
are deterministic, $\norm{\sum_iA_i}\le n^{O(1)}$ and $\max_i\norm{A_i}$ is negligible. The $X_i$ are functions
of independent variables, $n^{O(1)}$ variables per form and $n^{O(1)}$ forms per variable. Then for every $M$,
$\norm{\sum_i(X_i-\E X_i)}\le n^{-M}$ except with probability at most $\exp(-n^{M})$.
\end{lemma}

\begin{proof}
Colour the forms with $n^{O(1)}$ colours so that forms of the same colour are independent; it suffices to treat
one colour, and after dividing by a polynomial we may assume $\sum A_i\preceq I$. Let $Z=\sum\E X_i$ and
$X=I-Z+\sum X_i\succeq0$, and let the kernel be the sum of the kernels that redraw a single $X_i$. Then
$\mathcal D=X-I$, and with $\eta=\max\norm{A_i}$ the inequality $(Y-Y')^2\preceq2(Y^2+Y'^2)$ gives
$\mathcal V\preceq2\eta\sum(X_i+\E X_i)\preceq2\eta(X+I)$. By Lemma~\ref{lem:moments},
$\Prob(\norm X\ge1+n^{-M})\le m\bigl((1+4q\eta)/(1+n^{-M})\bigr)^q$. Since $\eta$ is negligible, a suitable
polynomial value of $q$ makes this at most $\exp(-2n^{M})$. The other side is obtained with the forms
$A_i-X_i$.
\end{proof}

\section{Random matchings and their reversible moves}\label{sec:matchings}

We now construct the random permutations from which the Hamilton cycle will be made. We want a law on the perfect
matchings of a block with marginals close to $W$, together with a way of changing a matching that is reversible
for this law and that moves many places at once. Reversibility will give the marginals and will allow us to
control all the energies; the moves themselves will later be used to repair the draw.

\subsection{Sectors and moves}
A sector is a block that satisfies the hypotheses \ref{H1}--\ref{H5} by itself, after the deterioration of the
exponents caused by the various reductions. Precisely, a \emph{sector} is a doubly stochastic block $W$ of size $m$, dispersed with exponents $(a,D)$, with gap at least
$n^{-B}$ and $\log m\le n^{D}$. Recall that $m$ then exceeds every power of $n$. Rows and columns are different
places, so no diagonal is forbidden. A \emph{matching} is a bijection $h$ from rows to columns inside the support.

Given $h$, let $R_{uv}=W_{u,h(v)}$; this is a doubly stochastic matrix indexed by the rows. A simple oriented
cycle $C=(u_1,\dots,u_\ell)$ of the support of $R$ produces a new matching $h^C$, in which each row $u_i$
receives the column of $u_{i+1}$. The reversed cycle $\bar C$, taken in $h^C$, undoes the change. A cycle of
length one does nothing; we call it a loop. Put
\[
L=\lceil n^{B+D+4}\rceil ,
\]
which is longer than the mixing time of $R$. We shall move along cycles of length between $L$ and $2L$.

\begin{theorem}\label{thm:moves}
There are a measure $\mu>0$ on the matchings and weights $K_h(C)\ge0$, for the cycles of $R$ of length in
$[L,2L]$ and for the loops, such that the following holds.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\mu(h)K_h(C)=\mu(h^C)K_{h^C}(\bar C)$. The weight $K_h(C)$ depends on $h$ only through its values on a set
$U(C)$ of at most $n^{C_1}$ rows, determined by the rows of $C$ and the support of $W$. For each row $x$ there is a list of at most $n^{C_1}$ rows
which every cycle $C$ with $x\in U(C)$ meets. Here $C_1$ depends only on $a,B,D$.
\item With $\theta=e^{-1}-e^{-2}=\int_1^2e^{-x}\,dx$, uniformly in $h,u,v$,
\begin{equation}\label{eq:movemass}
\sum_{C\ni u}K_h(C)=\theta+o(1),\qquad\sum_{C\ni(u,v)}K_h(C)=(\theta+o(1))R_{uv},
\end{equation}
where $(u,v)$ means that $v$ follows $u$ on $C$ (for $u=v$ the only such cycle is the loop, of weight $\theta R_{uu}$
by definition, so that the second formula is then exact). We let $C_2$ be a constant bounding these coefficients.
\item For every set $S$ of rows of polynomial size there is a set $E=E_h(S)$ of rows with $\abs E=o(\abs S)$
(uniformly for $\abs S\le n^{C'}$) such that: $(R\1_{S\cup E})_u\le1/2$ for $u\notin E$; and for $u,r\notin E$,
the cycles that contain the step $u\to r$ and avoid $S\setminus\{u,r\}$ have total weight at least $cR_{ur}$,
where $c>0$ is an absolute constant.
\end{enumerate}
\end{theorem}

Point (3) is the property that makes the moves usable as repairs: one may require a row to be sent to a
prescribed column, without disturbing a given small set of other rows.

\subsection{The idea}
Running a random walk of $R$ from $u$ until it returns, and erasing its loops in the order in which they
appear~\cite{Law80}, produces a simple cycle through $u$. The total weight of all walks that produce a
given cycle $C$ is the product of the weights of $C$ multiplied by a ratio of determinants. This ratio is
symmetric enough to become reversible once $\mu$ is chosen as the product of the weights of the matching, slightly
corrected on short closed walks. Since walks of length of order $L$ rarely intersect themselves in a long way,
the resulting cycle has nearly the length of the walk, and it inherits from the walk the property of going where
one wants and avoiding what one wants.

\begin{proof}[Proof of Theorem~\ref{thm:moves}]
\emph{Walks.} The singular values of $R$ are those of $W$. Hence for $i\ge L/4$,
\begin{equation}\label{eq:mixing}
(R^i)_{uv}=(1+o(1))/m ,
\end{equation}
because the error is at most $(1-n^{-B})^i=o(1/m)$. By Lemma~\ref{lem:prod},
$\norm{(R^i)_{A,A'}}=O_i(n^{-ai})$ for fixed $i$, and the entries of $R^i$ are at most $n^{-p}$ once
$i\ge J(p)$. Consequently, for $\abs A\le n^{O(1)}$ and every constant $M_1$,
\begin{equation}\label{eq:return}
\sum_{i=1}^{M_1L}\norm{(R^i)_{A,A}}=o(1),\qquad\sum_{i=1}^{M_1L}(i+1)\max_{u,v}(R^i)_{uv}=o(1).
\end{equation}
In particular, with $\Sigma=\sum_{i=1}^{3L}\bigl(R^i+(R^{\top})^i\bigr)$, one has $\norm{\Sigma_{A,A}}=o(1)$.

\emph{Definitions.} Let $z=1-1/L$, so that $\sum_{t\ge0}z^t=L$ and $z^t$ is bounded below for $t\le2L$. Fix $J_0$
such that the entries of $R^i$, $i>J_0$, are at most $n^{-10(B+D+10)}$, and let
$\Theta(A)=\sum_{i=1}^{J_0}z^i\tr(A^i)/i$. Set
\[
\mu(h)=\Bigl(\prod_uW_{u,h(u)}\Bigr)e^{-\Theta(R)},\qquad
K_h(C)=\frac mL\Bigl(\prod_{(u,v)\in C}zR_{uv}\Bigr)e^{\Theta(R)-\Theta(R_{\bar C})},
\]
where $R_{\bar C}$ is the principal submatrix outside $C$. For a loop, $K_h((u))=\theta R_{uu}$.

\emph{Point (1).} In $\mu(h)K_h(C)$ the old and new links along $C$ appear symmetrically, and $R_{\bar C}$ is
unchanged by the move. The difference $\Theta(R)-\Theta(R_{\bar C})$ only counts closed walks of length at most
$J_0$ meeting $C$. Two rows that are consecutive in some $R$ have supports in $W$ that share a column; joining such
rows gives a graph independent of $h$, of degree at most $n^{2D}$. Take for $U(C)$ the ball of radius $J_0$ around
the rows of $C$.

\emph{Loop erasure.} Consider the closed walks of $R$ at $u$, of length $t\ge1$, with weight multiplied by
$z^t$. Set aside the last step and erase the loops of the rest (follow the step after the last visit to $u$, and
start again from the vertex reached). This gives a simple cycle $C=(u=c_0,\dots,c_{\ell-1})$. The walks producing
$C$ are obtained, in a unique way, by inserting at each $c_j$ an arbitrary closed walk of the graph deprived of
$c_0,\dots,c_{j-1}$. The total weight of the insertions at $v$ in the remaining matrix $A$ is
$[(I-zA)^{-1}]_{vv}=\det(I-zA_{\bar v})/\det(I-zA)$, by Cramer's rule. The product telescopes, so that the total
weight of the walks producing $C$ is
\[
\Bigl(\prod_{(v,w)\in C}zR_{vw}\Bigr)\frac{\det(I-zR_{\bar C})}{\det(I-zR)},\qquad
\log\frac{\det(I-zR_{\bar C})}{\det(I-zR)}=\sum_{i\ge1}\frac{z^i}{i}\bigl(\tr R^i-\tr R_{\bar C}^i\bigr).
\]
The difference of traces is at most $i\sum_{v\in C}(R^i)_{vv}$, so the terms with $i>J_0$ contribute at most
$2L^2n^{-10(B+D+10)}=o(1)$. Hence this weight equals, uniformly,
\begin{equation}\label{eq:walkmass}
(1+o(1))\,\frac Lm\,K_h(C).
\end{equation}
The same holds if the walk is not allowed to return to $u$ before its end, that is, if the insertion at $c_0$ is
removed: it weighs $1+O(J_0n^{-a}+Ln^{-10(B+D+10)})=1+o(1)$.

\emph{Point (3).} Let $\xi=1/100$. Starting from $E=\emptyset$, add to $E$, as long as possible, a row $v\notin E$
with $(\Sigma\1_{S\cup E})_v>\xi$. As long as $\abs E\le\abs S$,
\[
\xi\abs E\le\1_E^{\top}\Sigma\,\1_{S\cup E}\le\norm{\Sigma_{E,S\cup E}}\,\abs E^{1/2}\abs{S\cup E}^{1/2},
\]
so that $\abs E\le\xi^{-2}\norm{\Sigma_{S\cup E,S\cup E}}^2\abs{S\cup E}=o(\abs S)$: the size $\abs S$ is never
reached. When the process stops, $R\le\Sigma$ gives the bound on $R\1_{S\cup E}$.

Let $u,r\notin E$. If $u=r$ take the loop. Otherwise, with $R_{ur}>0$, consider the closed walks at $u$ of length
$t\in[4L/3,5L/3]$ starting with $u\to r$; what follows is a bridge from $r$ to $u$ with $b=t-1$ steps, of mass
$(R^b)_{ru}\sim1/m$. Under the law of the bridge, a visit to $v$ at time $j$ has probability
$R^j_{rv}R^{b-j}_{vu}/R^b_{ru}$; replacing the longer factor by $(1+o(1))/m$ and summing, the probability of an
interior visit to $S$ is at most $2\bigl((\Sigma\1_S)_r+(\Sigma\1_S)_u\bigr)\le4\xi$. That of an interior return
to $u$ is $o(1)$, by the same computation and \eqref{eq:return}.

It remains to check that loop erasure removes little. The erased intervals are disjoint and each joins two visits
of the same vertex. Two times at distance $j$ coincide with probability at most
$\max_v(R^j)_{vv}\,(R^{b-j})_{ru}/(R^b)_{ru}$. For $j\le b/2$ the sum of the corresponding lengths thus has
expectation at most $(1+o(1))\,b\sum_jj\max_v(R^j)_{vv}=o(L)$. For $j>b/2$, put $e=b-j$: the probability that
such a repetition exists is at most $(1+o(1))\sum_{e<b/2}(e+1)(R^e)_{ru}=o(1)$ (the term $e=0$ vanishes since
$r\ne u$). Therefore with probability at least $1-4\xi-o(1)$ the bridge avoids $S$ and $u$ and fewer than $L/4$
steps are erased: the resulting cycle contains $u\to r$, avoids $S\setminus\{u,r\}$ and has length in $[L,2L]$.
The mass of these walks is at least $c_0LR_{ur}/m$, and \eqref{eq:walkmass} gives the lower bound.

\emph{Point (2).} The case $u=r$ is exact, and the sum over the cycles through $u$ follows by summing over the
steps leaving $u$. Let $r\ne u$; we count the walks that start with $u\to r$ and return to $u$ only at the end.
They give $C\ni(u,r)$. The estimates on repetitions above, without a set to avoid, are valid for $L\le t\le M_1L$:
apart from a fraction $o(1)$ of the mass, fewer than $\varepsilon L$ steps are erased. The times
$t\in[(1+\varepsilon)L,2L]$ therefore give a lower bound for the mass sought. For an upper bound take all times in
$[L,(2+\varepsilon)L]$, then a fraction $o(1)$ up to $M_1L$, and beyond that a mass $O(e^{-M_1}LR_{ur}/m)$ by
\eqref{eq:mixing}. After multiplying by $m/L$, let $n\to\infty$, then $M_1\to\infty$, then $\varepsilon\to0$: the
coefficient of $R_{ur}$ tends to $\int_1^2e^{-x}\,dx=\theta$.
\end{proof}

\subsection{Several sectors at once}
Let a family of sectors, indexed by $\sigma$, be given, with the same $a,B,D$, sizes $m_\sigma$ and weights
$W^\sigma$, and let $\muh=\bigotimes_\sigma\mu_\sigma/\mu_\sigma(\text{total})$. We write $h(u)$ for the column of
the row $u$ and $W_{uj}$ for the weight in its sector. The next proposition collects everything that will be used
about a random matching.

\begin{proposition}\label{prop:matching}
Uniformly,
\begin{align}
\muh(h(u)=j)&=(1+o(1))\,W_{uj},\label{eq:mmarg}\\
\muh(h)&\le\exp\Bigl(\sum_\sigma m_\sigma(1+o(1))\Bigr)\prod_uW_{u,h(u)}.\label{eq:mdens}
\end{align}
Let $A_{uj}\succeq0$ be matrices of order at most $\exp(n^{O(1)})$, of negligible norms, with
$\sum_{u,j}W_{uj}A_{uj}\preceq I$. Then for every fixed $M_2$ and $n$ large,
\begin{equation}\label{eq:mconc}
\muh\Bigl(\Bigl\lVert\sum_uA_{u,h(u)}\Bigr\rVert>10\Bigr)\le\exp(-n^{M_2}).
\end{equation}
\end{proposition}

\begin{proof}
For \eqref{eq:mmarg}: by reversibility the involution $(h,C)\mapsto(h^C,\bar C)$ shows that the average weight of
the moves through $u$ after which $h^C(u)=j$ equals that of the moves through $u$ when $h(u)=j$. The former is the
weight of the step $u\to h^{-1}(j)$, that is $(\theta+o(1))W_{uj}$, and the latter is
$(\theta+o(1))\muh(h(u)=j)$.

For \eqref{eq:mdens}: $0\le\Theta(R)=O(m_\sigma n^{-a})$. By the van der Waerden
inequality, proved by Egorychev and Falikman~\cite{Ego81,Fal81},
$\per W^\sigma\ge m_\sigma!/m_\sigma^{m_\sigma}\ge e^{-m_\sigma}$, so the normalising constant is at least
$e^{-m_\sigma(1+o(1))}$.

For \eqref{eq:mconc}: let $X=\sum_uA_{u,h(u)}$, and take for kernel the sum over the sectors of the moves
$h\mapsto h^C$ with weights $K_h(C)$, which is reversible for $\muh$. In $\mathcal D$ the removed terms amount to
$(\theta+o(1))X$, and the added ones to at most $(\theta+o(1))\sum W_{uj}A_{uj}\preceq(\theta+o(1))I$, by
\eqref{eq:movemass} (a loop counts as a removal and an addition). Hence $\mathcal D\succeq(\theta/2)X-2\theta I$. A
move changes at most $2L$ rows of one sector; the Cauchy--Schwarz inequality on at most $4L$ terms and
$A^2\preceq\eta A$, with $\eta=\max\norm{A_{uj}}$, give $\mathcal V\preceq\delta(X+I)$ with $\delta=O(L\eta)$ negligible.
Lemma~\ref{lem:moments} with $c=\theta/2$, $b=2\theta$ and a polynomial order $q$, followed by Markov's
inequality, concludes.
\end{proof}

\section{Reduction to a single class}\label{sec:classes}

In this section we show that Theorem~\ref{thm:approx} for $r=1$ implies it for every $r$. The idea is to choose
at random all the passages between classes except one. What remains to be chosen is a Hamilton cycle on the single
class $V_0$, for a matrix that is essentially the remaining block with its columns renamed. Two things must be
checked: that the random passages are thin, and that the loops created by the renaming carry so little energy that
they can be removed.

\subsection{Sparse energies of a random matching}
Both checks are instances of one estimate, used with $c_{uj}=1$ for the passages and with $c_{uj}$ equal to the
weight of a loop for the loops. Let $\bar W$ be a dispersed doubly stochastic block with gap at least
$n^{-B}$ and write $\bar Q(f,g)=\En_{\bar W}(f,g)$. Let $W$ be a sector and $h$ a matching drawn from the law $\muh$ of
Section~\ref{sec:matchings}. Suppose that to each pair $(u,j)$ are attached a number $0\le c_{uj}\le\kappa$, a row
$\alpha_{uj}$ and a column $\beta_{uj}$ of $\bar W$, such that for every matching $h$ the rows
$\alpha_{u,h(u)}$ are distinct and so are the columns $\beta_{u,h(u)}$, where $u$ runs over the rows with
$c_{u,h(u)}>0$.

\begin{lemma}\label{lem:sparseenergy}
Suppose that $\kappa$ is at least a fixed negative power of $n$ and that for all $f,g$
\[
\sum_{u,j}W_{uj}c_{uj}(f_{\alpha_{uj}}-g_{\beta_{uj}})^2\le\kappa\,\bar Q(f,g).
\]
Then, except with negligible probability,
$\sum_uc_{u,h(u)}(f_{\alpha_{u,h(u)}}-g_{\beta_{u,h(u)}})^2\le20\,\kappa\,\bar Q(f,g)$ for all $f,g$.
\end{lemma}

\begin{proof}
View $(f,g)$ as one function $\phi$ on the places of $\bar W$ and let $U^\circ$ be the centred part of the slow space
$U_{1/2}$ of the walk of $\bar W$ (\S\ref{ssec:slow}). Adding a constant to $\phi$ changes nothing. On $U^\circ$, normed by $\bar Q$, the
matrices $A_{uj}$ of the forms $c_{uj}(\phi_{\alpha_{uj}}-\phi_{\beta_{uj}})^2/\kappa$ satisfy
$\sum W_{uj}A_{uj}\preceq I$ and, by \eqref{eq:smallmass}, have negligible norms. So \eqref{eq:mconc} bounds the
sum by $10\kappa \bar Q$ on $U^\circ$. For $\phi$ orthogonal to $U_{1/2}$ we have
$\bar Q(\phi)\ge\norm\phi^2/2$, and the sum is at most $2\kappa\norm\phi^2\le4\kappa \bar Q(\phi)$ because the pairs
$(\alpha,\beta)$ form a partial matching. A general centred $\phi$ is $\phi_1+\phi_2$ with $\phi_1\in U^\circ$,
$\phi_2\perp U_{1/2}$ and $\bar Q(\phi)=\bar Q(\phi_1)+\bar Q(\phi_2)$; the sum at $\phi$ is at most twice the sum of the
values at $\phi_1$ and $\phi_2$.
\end{proof}

\subsection{The reduction}
Let $W$ be admissible with $r\ge2$ classes of size $m=N/r$, and $W_i$ the block $V_i\times V_{i+1}$. Each $W_i$ is
a sector. For $1\le i\le r-1$ draw independently matchings $h_i\colon V_i\to V_{i+1}$ (with $V_r=V_0$) from the
laws $\muh$ of these sectors. Let $\varphi=h_{r-1}\circ\dots\circ h_1\colon V_1\to V_0$ and
\[
\widetilde W(x,\varphi y)=W_0(x,y)\qquad(x\in V_0,\ y\in V_1),
\]
a matrix on $V_0$. If $\widetilde H$ is a Hamilton cycle of $\widetilde W$, then replacing each arc
$x\to\varphi y$ by the path $x\to y\to h_1y\to\dots\to\varphi y$ gives a Hamilton cycle $H$ of $W$
(Figure~\ref{fig:classes}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.6cm,y=0.8cm]
\foreach \j/\lab in {0/V_0,1/V_1,2/V_2,3/V_0}{
  \node[above] at (\j,2.3) {$\lab$};
  \foreach \y in {0,1,2} \node[pt] (p\j\y) at (\j,\y) {};
}
\foreach \y/\z in {0/1,1/2,2/0} \draw[freearc,gray] (p1\y)--(p2\z);
\foreach \y/\z in {0/0,1/2,2/1} \draw[freearc,gray] (p2\y)--(p3\z);
\draw[lmk] (p02)--node[above]{\footnotesize$W_0$} (p12);
\draw[lmk,dashed] (p12)--(p20); \draw[lmk,dashed] (p20)--(p30);
\node[left] at (p02) {$x$}; \node[above right=-1pt] at (p12) {$y$}; \node[right] at (p30) {$\varphi y$};
\node at (1.5,-0.7) {\footnotesize the arrows from $V_1$ to $V_0$ are drawn at random ($h_1$ then $h_2$)};
\end{tikzpicture}
\caption{For $r=3$: once $h_1,h_2$ are fixed, choosing the arc $x\to y$ amounts to jumping from $x$ to
$\varphi y$ in $V_0$.}\label{fig:classes}
\end{figure}

\emph{The random passages are thin.} Lemma~\ref{lem:sparseenergy} with $\bar W=W=W_i$, $\alpha_{uj}=u$,
$\beta_{uj}=j$, $c=\kappa=1$ gives, except with negligible probability,
\begin{equation}\label{eq:thinblocks}
\En_{h_i}(f,g)\le20\,\En_{W_i}(f,g)\qquad(1\le i\le r-1).
\end{equation}

\emph{The loops carry little energy.} The loops of $\widetilde W$ come from the arcs $(x,\varphi^{-1}x)$ of $W_0$; let
\[
\En_{\rm loop}(f,g)=\sum_{x\in V_0}W_0(x,\varphi^{-1}x)\,(f_x-g_{\varphi^{-1}x})^2 .
\]
There may be one in every row (think of $r=2$ and $W_1=W_0^{\top}$), but they have small weights. Condition on
$h_1,\dots,h_{r-2}$, whose composition we call $\psi\colon V_1\to V_{r-1}$. Then, writing $u\in V_{r-1}$ for a row
of the last matching and $j=h_{r-1}(u)\in V_0$, the loop at $j$ is the arc $(j,\psi^{-1}u)$. We apply
Lemma~\ref{lem:sparseenergy} with $W=W_{r-1}$, $\bar W=W_0$, $\alpha_{uj}=j$, $\beta_{uj}=\psi^{-1}u$,
$c_{uj}=W_0(j,\psi^{-1}u)\le n^{-a}=\kappa$; the hypothesis holds since
$\sum_{u,j}W_{r-1}(u,j)c_{uj}(f_j-g_{\psi^{-1}u})^2\le\max W_{r-1}\cdot\En_{W_0}(f,g)$. Hence, except with
negligible probability,
\begin{equation}\label{eq:loops}
\En_{\rm loop}(f,g)\le20\,n^{-a}\,\En_{W_0}(f,g)\qquad\text{for all }f,g.
\end{equation}
Since $r\le n^{D}$, the event that \eqref{eq:thinblocks} and \eqref{eq:loops} hold has probability $1-o(1)$, in
fact $1$ minus a negligible quantity. We condition on it.

\emph{Restoring the degrees.} Let $W^\flat$ be $W_0$ without the loop arcs. By \eqref{eq:loops} its energy is at
least $(1-20n^{-a})\En_{W_0}$. We look for a correction $\Delta Y$ of the weights, with
$\abs{\Delta Y_e}\le\eta W^\flat_e$, that returns to each place $v$ the weight $\delta_v$ that it lost (a loop takes the
same weight from its row and from its column). Orienting a flow from the side of the rows to the side of the
columns, this is a flow problem with symmetric capacities $\eta W^\flat$ and prescribed divergence
$\sigma\delta$, where $\sigma=\pm1$ is the side, and $\sum_v\sigma_v\delta_v=0$. By the max-flow min-cut
theorem~\cite{FF56}, applied after joining a source to the places with positive divergence and a
sink to the others, a solution exists if for every set $S$ of places
$\abs{\sum_{v\in S}\sigma_v\delta_v}\le\eta\,W^\flat(\partial S)$. A loop with both ends in $S$ does not contribute to
the left side, so
\[
\Bigl\lvert\sum_{v\in S}\sigma_v\delta_v\Bigr\rvert\le\En_{\rm loop}(\1_S)\le20n^{-a}\,W_0(\partial S)
\le\frac{20n^{-a}}{1-20n^{-a}}\,W^\flat(\partial S).
\]
We therefore get a doubly stochastic block $W'=(1+O(n^{-a}))W^\flat$, and the matrix
$\widetilde W'(x,\varphi y)=W'(x,y)$ on $V_0$ has no loop. It is admissible at scale $n$ with one class and
parameters $(a/2,B+1,D+1,\nloc')$, where $\nloc'$ depends only on $a$ and $\nloc$: renaming columns changes
neither singular values nor local norms, and a relative change $o(1)$ of the entries changes them by a factor
$1+o(1)$.

\subsection{Conclusion}
Apply Theorem~\ref{thm:approx} for one class, whose errors do not depend on the matrix, to $\widetilde W'$, and expand. Let $H$ be the
resulting cycle, and $C_0'(\cdot)$ the thinness constant of the one-class theorem.

\emph{Thinness.} The blocks $i\ge1$ are controlled by \eqref{eq:thinblocks}. For the block $0$,
$\En_{H_0}(f,g)=\En_{\widetilde H}(f,g\circ\varphi^{-1})\le C_0'(1+o(1))\,\En_{W_0}(f,g)$.

\emph{Density.} A cycle $H$ determines the $h_i$ and $\widetilde H$. Apply \eqref{eq:mdens} to the $r-1$
matchings and \eqref{eq:approxdens} to $\widetilde H$ (the factors $(1+O(n^{-a}))^m$ coming from $W'$ are
$e^{o(m)}$). Since $rm=N$ and the errors are uniform, $\Prob(H)\le e^{N+o(N)}w(H)$.

\emph{Marginals.} For the blocks $i\ge1$ this is \eqref{eq:mmarg}; the conditioning adds a negligible error. An
arc $(x,y)$ of the block $0$ belongs to $H$ if and only if $x\to\varphi y$ belongs to $\widetilde H$. If
$\varphi y\ne x$, its conditional probability is $(1+o(1))W'(x,y)=(1+o(1))W_0(x,y)$. And $\Prob(\varphi y=x)=o(1)$:
given $h_1,\dots,h_{r-2}$ this is $\Prob(h_{r-1}(\psi y)=x)\le(1+o(1))n^{-a}$. Hence
$\Prob(xy\in H)=(1+o(1))W_0(x,y)$.

So Theorem~\ref{thm:approx} holds for every $r$, with the constant
$2\max\bigl(20,\,C_0'(a,B,D),\,C_0'(a/2,B+1,D+1)\bigr)$.\qed

\section{Cutting into levels without losing the gap}\label{sec:slicing}

We now choose at random, group by group, which places are active in each of $k$ copies of a block, and we want
every copy to carry a doubly stochastic weight whose gap is still of order $n^{-B}$. Controlling the degrees is
not enough: the gap may be much smaller than their fluctuations, and a crude comparison would lose it. The way
out is \S\ref{ssec:slow}: slow functions do not concentrate on small sets, so their energy is a sum of very many
tiny independent terms.

\subsection{Statement}
Let $W$ be a doubly stochastic block, dispersed with exponents $(a,D)$, with gap at least $n^{-B}/2$, whose
number of places is superpolynomial and at most $\exp(O(n^{D}))$. The places are divided into groups of size at
most $(\log n)^{C}$ \emph{containing no edge of $W$}. Each group carries an independent variable, with a finite
law, which decides which of its places are active in each of the $k$ copies, where $k$ is a constant. We assume
that in each copy every place is active with the same constant probability $p>0$, and that in every outcome the
number of active rows equals the number of active columns. Let $N_{\rm pl}$ be the total number of places of the
$k$ copies.

\begin{theorem}\label{thm:slicing}
There is a law of the variables, every outcome of which is such that, in every copy, the active support carries a
doubly stochastic weight
\[
W'_{xy}=(1+O(n^{-a/4}))\,W_{xy}/p\qquad(x,y\text{ active}),
\]
with gap at least $c_pn^{-B}$, where $c_p>0$ depends only on $p$. This law has density at most
$\exp(o(N_{\rm pl}))$ with respect to the product law, and on any fixed family of $n^{O(1)}$ variables it is at
negligible total variation distance from the product law.
\end{theorem}

The plan is as follows. A few local tests are imposed on the variables, and they are satisfied by the procedure of
\S\ref{ssec:tests}. A global property of the energies, which holds except with negligible probability, then gives
the gap. Finally the degrees are restored by a flow along edges whose weights do not depend on the variables that created the error. We argue one copy at a
time; $\xi_x$ is the indicator that the place $x$ is active, $S$ is the active set and $P$ the walk of $W$.

\subsection{Energies of slow functions}
First we require
\begin{equation}\label{eq:activedeg}
(P\xi)_x=p+O(n^{-a/4})\qquad\text{for every place }x .
\end{equation}
This is a sum of independent contributions of the groups, each at most $n^{-a}(\log n)^{C}$ up to a constant,
whose bounds add up to $1$; by Hoeffding's inequality~\cite{Hoe63} it fails with probability at most
$\exp(-n^{a/3})$.

Let $U=U_{p/4}$. For $g\in U$ let $Q(g)=\En_P(g)$,
\[
Q_S(g)=\sum_{\{x,y\}}P_{xy}\xi_x\xi_y(g_x-g_y)^2,\qquad \mathrm{cr}_x(g)=\sum_yP_{xy}(\xi_y-p)(g_x-g_y).
\]

\begin{lemma}\label{lem:activeenergy}
For the initial draw, and still after the repairs performed for the tests, except with negligible probability,
for every $g\in U$,
\begin{equation}\label{eq:activeenergy}
Q_S(g)=(p^2+o(1))\,Q(g),\qquad\sum_x\mathrm{cr}_x(g)^2=o(Q(g)).
\end{equation}
\end{lemma}

\begin{proof}
Both forms ignore constants; we norm the centred part of $U$ by $Q^{1/2}$. \emph{Initial draw.} We have
$\E Q_S=p^2Q$ because the two ends of an edge lie in different groups. For $\mathrm{cr}_x$, centred in each group,
Cauchy--Schwarz inside each group gives $\E \mathrm{cr}_x(g)^2\le n^{-a}(\log n)^{C}\sum_yP_{xy}(g_x-g_y)^2$, up to a
constant, hence $\sum_x\E \mathrm{cr}_x^2=o(Q)$. The terms of $Q_S$ are dominated by those of $Q$, and $\mathrm{cr}_x^2$ by
$\sum_yP_{xy}(g_x-g_y)^2$, whose sum over $x$ is $2Q$. These majorants have negligible norms by
\eqref{eq:smallmass}, so Lemma~\ref{lem:sampling} applies.

\emph{After the repairs.} Let $T$ be the set of places that are redrawn, together with their neighbours up to
distance two. Only terms touching $T$ are modified, and the sum of their majorants is at most
$C'\sum_{x\in T}g_x^2$ since the rows of $P$ sum to $1$. Lemma~\ref{lem:spread} and then \eqref{eq:smallmass}
make this $o(Q(g))$, uniformly.
\end{proof}

\subsection{The gap of the active graph}
Let $f$ be supported on $S$. The orthogonal projection in $\ell^2(S)$ on the restrictions of functions of $U$
writes $f=\xi g+w$, with $g\in U$, $w$ supported on $S$ and $w\perp U$ (because
$\ip w{\xi v}=\ip wv$). By \eqref{eq:activedeg}, and since $\norm P\le p/4$ on $U^{\perp}$,
\[
Q_S(w)=\sum_{x\in S}(P\xi)_xw_x^2-\ip w{Pw}\ge(p/2)\norm w_2^2 .
\]
The cross term in $Q_S(g+w)$ is $\ip w{p(I-P)g+\mathrm{cr}(g)}=\ip w{\mathrm{cr}(g)}$ because $(I-P)g\in U$; by
\eqref{eq:activeenergy} it is $o(1)\norm w_2Q(g)^{1/2}$. Hence $Q_S(f)\ge c_p\bigl(Q(g)+\norm w_2^2\bigr)$. The
variance of $f$ on $S$, for the induced degrees $(P\xi)_x\le2p$, is at most
$C_p(\norm{g-\bar g}_2^2+\norm w_2^2)\le C_p(n^{B}Q(g)+\norm w_2^2)$. So the active graph has gap at least
$c_pn^{-B}$.

\subsection{Restoring the degrees}
Start from the weight $Y_{xy}=P_{xy}\xi_x\xi_y/p$. It has a small defect of degree at each active place, but the
variables that create the defect also decide which edges are available to move it. We therefore use two colours:
each group receives an independent uniform colour $c\in\{0,1\}$ (included in its variable), and the part of the
defect that is due to colour $i$ is transported along edges that do not depend on those variables. Let $\sigma_x$ be the side of
$x$. For $i=0,1$ let
\[
z^i_x=\sigma_x\xi_x\sum_{y:c(y)=i}P_{xy}(1-\xi_y/p),\qquad b^i_x=\sum_{y:c(y)\ne i}P_{xy}\xi_y,\qquad
T_{xy}=\frac{P_{xy}\xi_y\1[c(y)\ne i]}{\max(b^i_x,p/4)}
\]
($T$ depends on $i$). On $S$ we have $z^0+z^1=\sigma\delta$, where $\delta_x=1-\sum_yY_{xy}$ is the defect. The matrix
$T$ is dominated by $(4/p)P$, and its row at $x$ sums to $1$ if $b^i_x\ge p/4$. We add the tests
$b^i_x\ge p/4$, $\abs{\sum_{c(y)=i}P_{xy}(1-\xi_y/p)}\le n^{-a/4}$ (same concentration as for
\eqref{eq:activedeg}), and $\abs{(z^iT^{j_1})_v}\le n^{-q_0}$, where $q_0=B+D+6$ and $j_1$ is to be chosen.

\emph{Probability that the last test fails.} For fixed $v$, the numbers $K_x=(T^{j_1})_{xv}$ have sum at most
$(4/p)^{j_1}$, and maximum at most $n^{-q_1}$ if $j_1$ is large (Lemma~\ref{lem:prod}). Condition on all the colours and
on the variables of the groups whose colour is not $i$. Then $T$ and $K$ are fixed, and $\sum_xz^i_xK_x$ is
\emph{centred}: in each term the group of $y$, of colour $i$, is not that of $x$ (there is no edge inside a
group), and $\E(1-\xi_y/p)=0$. Changing the variable of one group $A$ of colour $i$ changes the sum by at most
$C_p\bigl(\sum_{x\in A}K_x+\sum_xK_x\sum_{y\in A}P_{xy}\bigr)$. These bounds have total $O_{p,j_1}(1)$ and maximum
$O_p((\log n)^{C}n^{-q_1})$. The bounded differences inequality~\cite{McD89} gives a failure probability
at most $\exp(-n^{2})$ if $q_1>2q_0+4$. So we choose $q_0$, then $q_1$, then $j_1$, and the tests are local in the
sense of \S\ref{ssec:tests}.

\begin{proof}[End of the proof of Theorem~\ref{thm:slicing}]
Suppose the tests are satisfied. For $0\le j<j_1$ send from $x$ to $y$ the amount $(z^iT^j)_xT_{xy}$. Only active
edges are used and the total divergence is $z^i-z^iT^{j_1}$. As the columns of $T^j$ have bounded sums, the cost on an
edge is $O(n^{-a/4})P_{xy}$. Add the two colours and turn the net flow into a change of degrees by multiplying it
by $\sigma_x$: the remaining defect is $\delta'=\sigma\sum_iz^iT^{j_1}$, with $\norm{\delta'}_\infty\le2n^{-q_0}$. Since $T$
preserves mass and the two sides of $S$ have the same size, $\sum\sigma\delta'=\sum\sigma\delta=0$.
Lemma~\ref{lem:poisson} with $j=0$, applied to the active weight $Y$ (connected, of gap at least $c_pn^{-B}$),
corrects $\delta'$ at a relative cost $o(n^{-a/4})$. This gives $W'$ and its gap.

For the law, apply \S\ref{ssec:tests} to all the tests and then condition on \eqref{eq:activeenergy}, which fails
with negligible probability (Lemma~\ref{lem:activeenergy}). There are at most $N_{\rm pl}n^{O(1)}$ sites and
$\Gamma$ is subexponentially small, so \eqref{eq:statedensity} and Corollary~\ref{cor:touched} give the two
assertions about the law.
\end{proof}

\section{Forcing every cycle through a landmark}\label{sec:landmarks}

This section and the next two live in the following setting. The \emph{pieces} are divided into $k$ levels
$V_0,\dots,V_{k-1}$ of equal size, where $k$ is a constant; indices of levels are taken modulo $k$. Each piece
has one \emph{exit} and one \emph{entrance}, and an arc $u\to v$ joins the exit of $u$ to the entrance of a piece
$v$ of the next level. (In the application a piece is a vertex, or occasionally an arc contracted to one point.)

A set $\mathsf R$ of arcs is imposed in advance, at most one per exit and one per entrance: the \emph{landmarks}.
An exit or an entrance is \emph{free} if no landmark uses it. The free exits of $V_j$ and the free entrances of
$V_{j+1}$ are equally many; we assume that they carry a weight $W^j$ which is a sector in the sense of
Section~\ref{sec:matchings}, with the same exponents $a,B,D$ for all $j$. Choosing for each $j$ a matching of
this sector gives a permutation of the pieces, made of the landmarks and of the matchings, which we denote by
$h$. Let $\Pfree$ be the matrix of the walk that uses free places only: $\Pfree(u,v)=W^j_{uv}$ if the exit of
$u\in V_j$ and the entrance of $v$ are free, and $0$ otherwise. Let $\muh$ be the product law of
Proposition~\ref{prop:matching} on the $k$ sectors.

In short, this section receives the landmarks, the weights of the free places and two sets $A$, $Z$ which are
easy to reach (hypotheses \eqref{eq:accA}--\eqref{eq:accsup}); it returns a random matching whose density with respect to
$\muh$ is at most $e^{o(N)}$, in which a given row is rarely changed, and without any cycle avoiding the
landmarks.

We must be able to reach landmarks from everywhere; this is expressed by two
sets of pieces, $A$ whose exits are imposed and $Z$ whose entrances are imposed.

\begin{theorem}\label{thm:landmarks}
Let $A$ be a set of pieces with imposed exit and $Z$ a set of pieces with imposed entrance. Let $t=2\tau$ be
even and $\chi=n^{-d}$ with $at/8>d+2$, and suppose that for constants $c,C'>0$
\begin{align}
(\Pfree^t\1_A)_v&\ge c\chi&&\text{if the exit of $v$ is free},\label{eq:accA}\\
((\Pfree^{\top})^t\1_Z)_v&\ge c\chi&&\text{if the entrance of $v$ is free},\label{eq:accZ}\\
\norm{\Pfree^j\1_A}_\infty+\norm{(\Pfree^{\top})^j\1_Z}_\infty&\le C'\chi&&(t/2\le j\le t).\label{eq:accsup}
\end{align}
For every $M$ there are $k_*$ and $C^{\sharp}$, depending only on $a,B,D,d,t,M$, such that, if $k\ge k_*$ and $n$ is
large, there are actions in the sense of Lemma~\ref{lem:witness}, with supports of size $s\le n^{C^{\sharp}}$ and with
$s\Gamma\le n^{-M}$ (so that $\Gamma\le n^{-M}$), which, applied to the law $\muh$, produce matchings such that every cycle of the resulting permutation meets a landmark. The constants
$c,C'$ may depend on $k$.
\end{theorem}

\subsection{Two kinds of defects, and the principle of the repair}
The sites of Lemma~\ref{lem:witness} are the free exits. Let $\Lambda=\lceil n^{b}\rceil$, with $b$ chosen at the
end. We forbid: \textup{(i)} a cycle without landmark of length at most $\Lambda$; \textup{(ii)} a path of
$\Lambda$ arcs without landmark through $\Lambda+1$ distinct pieces. If neither occurs then every cycle meets a
landmark, since a longer cycle without landmark contains a path as in (ii).

In an unsatisfactory state a fixed rule chooses a defect, and its index (its first exit), \emph{before} the
random choices. An action changes the matching along moves taken in distinct sectors; its support is the set of
exits of the defect together with the sets $U(C)$ of Theorem~\ref{thm:moves}(1). It stays applicable to every
state that agrees on this support with the initial one. By reversibility, in the sum defining $\Gamma$ the
product of the weights $K$ times the ratio of the measures becomes the product of the weights of the
\emph{reverse} moves in the final state $y$. So to bound $\Gamma$ we have to \emph{reconstruct} the action
backwards: given $y$, the landmarks, a site $x$ of the support and a small amount of recorded data, we recover
the old links by summing over the reverse moves.

It is useful to see where the smallness comes from. Suppose we want to recover old arcs $u_0\to u_1\to\dots\to
u_m$, each of which was destroyed by a move through its source. Starting from $u_0$, the reverse move through
$u_0$ determines $u_1$, the reverse move through $u_1$ determines $u_2$, and so on. By \eqref{eq:movemass} the
total weight of these choices is at most $C_2^m$: harmless, but not small. If on the contrary \emph{both} $u_0$
and $u_m$ are known, the total weight is at most $C_2^m$ times an entry of a product of $m$ walk matrices, which
by Lemma~\ref{lem:prod} is at most $C_2^mn^{-p}$ for $m\ge r_0(p)$. A chain whose two ends can be read off from
$y$ costs almost nothing.

Two remarks on the use of Lemma~\ref{lem:witness}. An action need not remove the defect that triggered it: the
procedure simply continues while some defect is present. And the choice of the moves may depend on the whole
current state, for instance through the exceptional sets $E_h(S)$, which are not determined by the support; this
is harmless because the lemma only requires $p_\alpha$ to be an upper bound for the probability of each action.

\subsection{Short cycles}
A forbidden cycle of length $\lambda\le\Lambda$ advances by one level at each arc, so $\lambda\ge k$. In each
level let $S$ be the set of its exits on the cycle and $E=E(S)$ as in Theorem~\ref{thm:moves}(3). For
$u\in S\setminus E$, summing that statement over $r\notin S\cup E$ gives a weight at least $c_0=c/2$, with $c$ the constant of that theorem,
of moves through $u$ which avoid the other exits of the cycle. Since $\abs E=o(\abs S)$ in each level and $k$ is
constant, one can find $k$ \emph{consecutive} arcs of the cycle whose sources are all non-exceptional; they lie
at $k$ different levels. We draw in each of these levels such a move, proportionally to $K$, and apply them. Thus
the probability of one action is at most $p_\alpha=c_0^{-k}\prod K_h(C)$.

\emph{Reconstruction.} The $k$ changed arcs form a chain, and all other arcs of the cycle are unchanged in $y$.
Let $x$ be a site of the support.
\begin{itemize}
\item If $x$ is an exit of the cycle outside the changed chain, record $\lambda$ and the position of $x$ in the
unchanged portion ($\le\Lambda^2$ possibilities). This portion can be read in $y$ in both directions, so both
ends of the changed chain are known.
\item If $x\in U(C)$ for one of the moves, record $\lambda$ and the rank of $C$. The reverse of $C$ costs at most
$n^{C_1}C_2$ to choose, by Theorem~\ref{thm:moves}(1) and \eqref{eq:movemass}, and there are at most $2L$ choices
for the exit at which it was attached to the cycle. The reverse move then restores the arc at that exit. This
cuts the chain in two parts. Traverse first the shorter one from its known end (a cost of at most $C_2$ per arc,
since rows and columns of the walks sum to $1$). The unchanged portion of the cycle joins the point reached to the
other end of the longer part, which contains at least $(k-1)/2$ arcs and therefore has both ends known. (When $\lambda=k$ the unchanged portion is empty and the two points to be
joined coincide.)
\end{itemize}
In both cases the action is determined, and for $(k-1)/2\ge r_0(p)$,
\begin{equation}\label{eq:gamcyc}
\Gamma_{\rm cyc}\le C_k\,(\Lambda^2+\Lambda n^{C_1}L)\,n^{-p}.
\end{equation}

\subsection{Long paths: windows}
Let $u_0\to u_1\to\dots\to u_\Lambda$ be a forbidden path. A \emph{window} is the portion from $u_i$ to
$u_{i+2t}$. We wish to replace its first and last arcs by two paths of $t$ free arcs each,
\begin{equation}\label{eq:cut}
u_i\to\dots\to a\in A,\qquad Z\ni z\to\dots\to u_{i+2t},
\end{equation}
while keeping the $2t-2$ arcs from $u_{i+1}$ to $u_{i+2t-1}$. After this the path is cut by landmarks. If
$k\ge2t$, the $2t$ new arcs leave from distinct levels, so they can be imposed independently, one move for each
(Figure~\ref{fig:window}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2cm,y=1.35cm,font=\small]
\node[pt,label=above:$u_i$] (u0) at (0,1) {};
\node[pt,label=below:$u_{i+1}$] (u1) at (1,0) {};
\node[pt,label=below:$u_{i+2}$] (u2) at (2.5,0) {};
\node[pt,label=below:$u_{i+3}$] (u3) at (4,0) {};
\node[pt,label=above:$u_{i+4}$] (u4) at (5,1) {};
\node[pt,label=above:$w_1$] (w) at (1,1) {};
\node[pt,label=below:{$a\in A$}] (a) at (2,1) {};
\node[pt,label=below:{$z\in Z$}] (z) at (3,1) {};
\node[pt,label=above:$v_1$] (v) at (4,1) {};
\draw[gone] (u0)--(u1); \draw[gone] (u3)--(u4);
\draw[freearc] (u1)--(u2); \draw[freearc] (u2)--(u3);
\draw[new] (u0)--node[above]{$C_1$}(w);
\draw[new] (w)--node[above]{$C_2$}(a);
\draw[new] (z)--node[above]{$C_3$}(v);
\draw[new] (v)--node[above]{$C_4$}(u4);
\draw[lmk] (a)--(2,1.9); \draw[lmk] (3,1.9)--(z);
\node[blue!65!black] at (2.5,1.9) {landmarks};
\end{tikzpicture}
\caption{A window with $t=2$. The dashed arcs disappear; the four thick arcs are created, each by one
move. Each move other than a loop changes a whole cycle of at least $L$ arcs; only the arc that matters is drawn.}\label{fig:window}
\end{figure}

\emph{Which windows can be used.} In each level let $S$ be the set of exits among $u_0,\dots,u_{\Lambda-1}$ that
belong to it, and $E=E(S)$. Discard the $o(\Lambda)$ windows for which $u_i$ or $u_{i+2t-1}$ lies in some $E$. Let
$\mathcal F$ be the set consisting of the pieces of the path, the pieces whose exit lies in some $E$, and the pieces whose
entrance is $h(u)$ for some $u$ in some $E$; then $\abs{\mathcal F}=O(\Lambda)$. We require the new paths \eqref{eq:cut} to
avoid $\mathcal F$, except at their starting point on the path $u_0,\dots,u_\Lambda$. For a set $U$ of $O(\Lambda)$
starting points, the mass of walks of $t$ steps from $U$ to $A$ which are in $\mathcal F$ at time $j\in[1,t]$ is at most
\[
\sqrt{\abs U}\;\norm{(\Pfree^j)_{U,\mathcal F}}\;\norm{(\Pfree^{t-j}\1_A)|_{\mathcal F}}_2 .
\]
The middle factor is $O(n^{-aj})$ by Lemma~\ref{lem:prod}. The last one is $O(\chi\sqrt\Lambda)$ if $j\le t/2$,
by \eqref{eq:accsup}, and $O(\sqrt\Lambda)$ otherwise. Since $at/8>d+2$, the sum over $j$ is $o(\Lambda\chi)$. The
same holds backwards towards $Z$. By \eqref{eq:accA} and \eqref{eq:accZ}, for all windows but $o(\Lambda)$ of them
both masses of paths avoiding $\mathcal F$ are therefore at least $c\chi/2$.

\emph{The moves.} To create the arc from the exit $u$ to the entrance $h(r)$ we take a move containing $u\to r$,
where $R_{ur}=W^j_{u,h(r)}$. Avoiding $\mathcal F$ guarantees that $u,r\notin E$, and that neither $u$ nor $r$ belongs to
$S$, with two exceptions that are wanted: $u=u_i$ for the first arc of the first path, and $r=u_{i+2t-1}$ for the
last arc of the second. So Theorem~\ref{thm:moves}(3) gives moves avoiding the other exits of the path, of total
weight at least $cR_{ur}$ (the loop if $u=r$: nothing to do). A set of $2t$ moves determines the two paths (follow
them in the new permutation), so the total weight of the admissible sets of moves is at least $c_1\chi^2$, without
double counting.

\subsection{Why three windows}
An action costs about $\chi^{-2}$ per window, a large but fixed power of $n$, and the window itself is chosen
among about $\Lambda$ possibilities. In the reconstruction we shall have to record the position of one window in
the path, about $\Lambda$ possibilities, and the support has size about $\Lambda$. With one window, the product
$s\Gamma$ required by Lemma~\ref{lem:witness} would be of order $\chi^{-2}\Lambda$; with three independent
windows, \emph{of which only one position needs to be recorded}, it is of order $\chi^{-6}\Lambda^{-1}$, which is
small when $\Lambda$ is a large enough power of $n$. The other two windows are found by following $y$ from
landmark to landmark.

We therefore take three slices of the path of length at least $\Lambda/10$, at distance at least $\Lambda/10$ from
each other, and prescribe in each the residue modulo $k$ of the starting level, so that the three intervals of
$2t$ levels are disjoint modulo $k$ (possible if $k\ge6t$). There remain $\Omega_k(\Lambda)$ usable windows with
the right residue in each slice. We draw one uniformly in each, and then for each a set of moves proportionally to
$\prod K$. The three sets act in different sectors, so the six new paths exist simultaneously and the other arcs of
the path are unchanged. Thus
\begin{equation}\label{eq:probaseg}
p_\alpha=C_k\,\Lambda^{-3}\chi^{-6}\prod K_h(C).
\end{equation}

\subsection{Reconstruction of a long path}
We know $y$, the landmarks and the site $x$. We record only the following: in which of the cases below $x$ is, its
position or the role of its move, which of the three windows is met first, and the position of the left window in
the path. Everything else is read in $y$ or summed with the weights of the reverse moves. The sums rest on one
elementary observation.

\begin{lemma}\label{lem:reverse}
Let $y=h^{C}$ be obtained by a move $C$ in one sector with weight matrix $W$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $u\in C$ and let $p$ be its predecessor on $C$. Then $h(u)=y(p)$, and $u\to p$ is a step of $\bar C$. So
choosing the reverse move through $u$ chooses the old target of $u$, and the moves giving a prescribed target
$h(u)$ have total weight $(\theta+o(1))W_{u,h(u)}$.
\item Let $v=h(s)$ with $s\in C$, and $r=y^{-1}(v)$. Then $r$ lies on $C$ and $s$ is its predecessor on $\bar C$. So
choosing the reverse move through $r$ chooses the old source of $v$, and the moves giving a prescribed source $s$
have total weight $(\theta+o(1))W_{s,v}$.
\end{enumerate}
In both cases the total weight over all reverse moves through the known row is $\theta+o(1)$.
\end{lemma}

\begin{proof}
In $y$ each row of $C$ holds the column of its successor on $C$. Hence $p$ holds $h(u)$, which is (i), and the row
holding $h(s)$ is the predecessor of $s$ on $C$, which is (ii). The weights are given by \eqref{eq:movemass},
applied in $y$: $R_y(u,p)=W_{u,y(p)}$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.4cm,y=1.1cm,font=\small]
\foreach \i/\n in {0/p,1/u,2/s}{
 \node[pt,label=above:$\n$] (t\i) at (\i,1) {};
 \node[pt] (b\i) at (\i,0) {};}
\node[below] at (b0) {$h(p)$}; \node[below] at (b1) {$h(u)$}; \node[below] at (b2) {$h(s)$};
\foreach \i in {0,1,2} \draw[gone] (t\i)--(b\i);
\draw[new] (t0)--(b1); \draw[new] (t1)--(b2); \draw[new] (t2)--(b0);
\end{tikzpicture}
\caption{A move along $C=(p,u,s)$: the matching $h$ (dashed) becomes $y=h^{C}$ (solid). From $u$ one recovers
$h(u)$ by guessing $p$; from the column $h(s)$ one reads $u=y^{-1}(h(s))$ and recovers $s$ by guessing the
move.}\label{fig:reverse}
\end{figure}

In pieces: knowing a piece $u_i$ whose arc was changed, part (i) gives $u_{i+1}$ at cost at most $C_2$; knowing
$u_{i+1}$, part (ii) gives $u_i$.

Figure~\ref{fig:reading} shows the order of the reading, and Table~\ref{tab:data} what has to be recorded.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[freearc] (0,0)--(13,0);
\node[below] at (0,0) {$u_0$}; \node[below] at (13,0) {$u_\Lambda$};
\foreach \x/\n in {2/left,6/middle,10/right}{
 \draw[very thick] (\x,0)--(\x+1.4,0);
 \node[below] at (\x+0.7,0) {\n};
 \draw[new] (\x,0)--(\x+0.45,0.9); \draw[new] (\x+0.95,0.9)--(\x+1.4,0);
}
\draw[->,dashed] (3.4,0.25)--node[above]{follow $y$}(5.9,0.25);
\draw[->,dashed] (7.4,0.25)--(9.9,0.25);
\draw[->,dashed] (1.9,0.25)--node[above]{back}(0.2,0.25);
\end{tikzpicture}
\caption{Reading a long path in $y$. Each window has two new paths, one ending at a landmark and one starting at a
landmark (slanted; the landmarks themselves are not drawn). Following $y$ from the right end of a window leads to the first landmark of the next one.}
\label{fig:reading}
\end{figure}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
position of the site $x$ & recorded & choices & weight of reverse moves\\
\midrule
path, outside windows & direction of a window & $2$ & $O(1)$\\
path, inside a window & position in the window & $2t$ & $O(1)$\\
in $U(C)$ & role of $C$; attaching exit & $6t\cdot 2L$ & $n^{C_1}C_2$\\
all cases & first window met; place of the left one & $3(\Lambda+1)$ & $O(1)$\\
\bottomrule
\end{tabular}
\caption{Data recorded to reconstruct an action from $y$.}\label{tab:data}
\end{table}

\emph{Across a window.} From its left end $u_i$: the reverse move through $u_i$ gives $u_{i+1}$; follow the
$2t-2$ unchanged arcs in $y$ to $u_{i+2t-1}$; the reverse move through $u_{i+2t-1}$ gives $u_{i+2t}$. From the
right end $u_{i+2t}$ one proceeds in the same way backwards. Once both ends are known, the two new paths
\eqref{eq:cut} are simply read in $y$, starting from $u_i$ forwards and from $u_{i+2t}$ backwards, and this gives
an exit on each of the remaining moves, which are thereby chosen at cost at most $C_2$ each.

\emph{From a window to the next one.} From the right end of a window follow $y$ until the first landmark: the
arcs met are unchanged arcs of the path and then the first new path of the next window, none of which is a
landmark. So the landmark is reached at the point $a$ of that window, and going back $t$ steps gives its left end.
Reading backwards gives in the same way the previous window.

\emph{Where to start.} If $x$ is an exit of the path outside the windows, we record the direction of a window; we
follow $y$ to the first landmark and go back $t$ steps as above. If $x$ is one of the $2t-2$ unchanged exits inside
a window, we record its position, walk back to $u_{i+1}$, and then choose the reverse move at the preceding exit,
which gives $u_i$. If $x\in U(C)$, we record the role of $C$ among the $6t$ moves, choose its reverse (cost at most
$n^{C_1}C_2$) and the exit where it was attached (at most $2L$ choices); since we know the rank of that exit in its
new path, we walk in $y$ to the corresponding end of the window. After this we know which window we hold; we use the
recorded position of the left window ($\le\Lambda+1$ choices) to recover the ends of the path. Each move is counted
once. With \eqref{eq:probaseg},
\begin{equation}\label{eq:gamseg}
\Gamma_{\rm path}\le C'_k\,\Lambda^{-2}\chi^{-6}\,(1+n^{C_1}L).
\end{equation}

\begin{proof}[End of the proof of Theorem~\ref{thm:landmarks}]
The constants $C_1$ and the exponent of $L$ depend only on $a,B,D$. Choose
$b>6d+2C_1+2B+2D+M+30$, then $p>4b+4C_1+2B+2D+M+30$, and then $k_*$ such that $k\ge6t$ and $(k-1)/2\ge r_0(p)$.
The supports have size $s=O_k(\Lambda+n^{C_1})=O_k(\Lambda)$, and \eqref{eq:gamcyc}, \eqref{eq:gamseg} give
$s(\Gamma_{\rm cyc}+\Gamma_{\rm path})=o(n^{-M})$. Lemma~\ref{lem:witness} applies.
\end{proof}

\section{Choosing very many paths at once}\label{sec:routing}

The landmarks will form a network of paths. We must choose simultaneously a huge number of paths, essentially
disjoint, whose union remains very sparse. Each path is drawn at random like a walk with prescribed ends, and we
condition on the absence of conflicts.

The outcome is Lemma~\ref{lem:routing}: its points (a) and (b) keep the paths apart, and its points (c) and (d)
show that their union is too sparse for the walk to see. It is used twice in the next section.

\subsection{Conditioning by the local lemma}
\begin{lemma}\label{lem:lll}
Let $B_i$ be events defined by independent variables, let $\mathcal N(i)$ be the set of events sharing a variable
with $B_i$, and let $x_i\in[0,1)$ with $\Prob(B_i)\le x_i\prod_{j\in\mathcal N(i)}(1-x_j)$. Then
$\mathcal G=\bigcap B_i^{c}$ has positive probability, and for an event $E$ whose variables meet only those of
$B_i$, $i\in I_E$, one has $\Prob(E\mid\mathcal G)\le\Prob(E)\prod_{i\in I_E}(1-x_i)^{-1}$
\textup{\cite{EL75,HSS11}}.
\end{lemma}

\begin{proof}
By induction, $\Prob(B_i\mid\bigcap_{j\in F}B_j^{c})\le x_i$ for every family $F$: condition first on the
non-neighbours; the denominator due to the neighbours is then at least $\prod(1-x_j)$. The same quotient gives the
assertion on $E$.
\end{proof}

Consequently, if the $Y_i\ge0$ are functions of distinct independent variables, each of which meets only events
$B_j$ with $\prod(1-x_j)^{-1}\le\kappa_1$, then $\E[\prod(1+Y_i)\mid\mathcal G]\le\prod(1+\kappa_1\,\E Y_i)$: expand the
product and apply the lemma to each term.

\subsection{Statement}
The data are: a set of at most $\exp(O(n^{D}))$ points; a graph $\mathbb G$ on it of degree at most $n^{D}$; a
family $\famF$ of boundedly many matrices, stable under transposition, dispersed with exponents $(a,D)$, with row
and column sums at most $1$, whose steps have length at most $1$ in $\mathbb G$; and integers $F\ge1$, $\rho$, $J$.

A family of \emph{demands} is given, possibly exponentially many. A demand consists of a matrix $U\in\famF$, two
points $x\ne y$, and a random path $\gamma$ from $x$ to $y$, of fixed length $b\in[n,n^{F}]$, with steps in the support
of $U$. It is required to be \emph{dominated by the walk}: its first half, read from $x$, has a probability at
most $\kappa_0$ times that of the corresponding initial segment of the walk with matrix $U$, and its second half,
read from $y$, at most $\kappa_0$ times that of the walk with matrix $U^{\top}$, where $\kappa_0$ is a constant.
The demands are independent. Finally $S$ is a set containing all the ends, each point of $S$ being an end of
$O(1)$ demands.

\begin{lemma}\label{lem:routing}
There are integers $J'$ and $\Delta_{\rm sep}$, depending only on $a,D,F,\rho,J$, such that if
$\abs{B_{\mathbb G}(v,\Delta_{\rm sep})\cap S}=O(1)$ for every $v$, then there is a law of simple paths answering
all the demands with the following properties, where $S'$ is the union of $S$ and of the paths.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The interiors of the paths are disjoint from each other and from $S$.
\item $\abs{B_{\mathbb G}(v,\rho)\cap S'}=O(1)$; and a path is within distance $J$ of a point of $S$ only during
its first $J'$ steps counted from one of its ends.
\item Suppose that a constant integer $\eta$, a density $\chi=n^{-d}$ and a constant $A\ge0$ are given in advance,
such that every product $\Phi$ of $\eta$ matrices of $\famF$ has all its entries at most $n^{-5d-5F-5D-20}$ and
satisfies $\norm{\Phi\1_S}_\infty\le n^{A}\chi$. Then the law can be chosen so that moreover
$\norm{\Phi\1_{S'}}_\infty\le n^{A+2F+5}\chi$ for all such products.
\item For every point $v$,
\[
\Prob(v\in S')\le\1_S(v)+C n^{F}\sum_{t\le n^{F}}\sum_{U\in\famF}(U^t\1_S)_v .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Let $E_0>10F+4D(\rho+J+2)+30$, then $J'>\rho+J+2$ such that products of at least $J'$ factors have entries at most
$n^{-E_0}$, and then $\Delta_{\rm sep}\ge4J'+4\rho+4J+10$. Let $\Phi$ be such a product. Its last $J'$ factors can
only reach, from a given point, the points of $S$ within distance $J'$, and there are $O(1)$ of them. Hence
$\norm{\Phi\1_S}_\infty=O(n^{-E_0})$, and likewise $\norm{\Phi\1_{B(S,J)}}_\infty=O(n^{D(J+1)-E_0})$, where $B(S,J)$ is
the $J$-neighbourhood of $S$. For $1\le t<J'$, a visit of $S$ at time $t$ has probability $O(n^{-a})$.

\emph{One demand.} Call a half bad if, read from its end: at a time $t\ge1$ it is in $S$; or at a time $t\ge J'$
it is within distance $J$ of $S$; or at two times $t<t'$ with $t'-t\ge J'$ its positions are within distance
$2\rho$. By domination, these events have probabilities $O(n^{-a}+n^{F-E_0})$, $O(n^{F+D(J+1)-E_0})$ and
$O(n^{2F+D(2\rho+1)-E_0})$, hence $o(1)$. Condition each demand on having two good halves; the domination constants
at most double, and the demands remain independent. Note that the two halves of a good path avoid $S$ except at
their ends.

\emph{Two demands.} Say that demands $i\ne j$ are in conflict, event $K_{ij}$, if at times $s,t\ge1$ counted from
ends of their respective halves they occupy the same point, or, when $s,t\ge J'$, points within distance $2\rho$.
Let us show that $\sum_j\Prob(K_{ij})=o(1)$ for every $i$. If $s,t<J'$, the end of $j$ used is within distance $2J'$
of that of $i$; this leaves $O(1)$ demands $j$, each with a cost $O(n^{-a})$ by independence and domination. If
$s$ or $t$ is at least $J'$, let $V$ be the matrix of the half of $i$, with end $x_i$, and $T$ those of the other
halves (boundedly many choices). The sum over $j$ of the probabilities of being at $w$ at time $t$ is at most
$C((T^{\top})^{t}\1_S)_w$. So the meetings cost at most $C(V^{s}(T^{\top})^{t}\1_S)_{x_i}=O(n^{-E_0})$ for each
pair of times, and the near misses ($s,t\ge J'$), summing $(T^{\top})^{t}\1_S$ over a ball of radius $2\rho$, cost
$O(n^{D(2\rho+1)-E_0})$. There are
at most $n^{2F}$ pairs of times. Lemma~\ref{lem:lll} with the weights $x_{ij}=2\Prob(K_{ij})$ therefore allows us
to condition on $\mathcal G=\bigcap K_{ij}^{c}$, and the law of one demand is at most doubled.

\emph{Properties \textup{(a)} and \textup{(b)}.} (a) is $\mathcal G$ together with the goodness of the halves. In
$B_{\mathbb G}(v,\rho)$, the visits made at times $\ge J'$ come from a single demand, with at most $J'$ of them per
half; the visits made at times $<J'$ come from the $O(1)$ ends within distance $J'+\rho$ of $v$. The second part of
(b) is the second condition of goodness.

\emph{Property \textup{(c)}.} Let $f$ be a row of $\Phi$, and $X_i$ the sum of $f$ over the visits of the demand
$i$. Then $0\le X_i\le m_0=4n^{F}\max f$, and, since the ends are counted by $\1_S$ with bounded multiplicity,
$\sum_i\E X_i\le C\sum_{t\le n^{F}}\sum_{T\in\famF}(\Phi T^{t}\1_S)\le C'n^{A+2F}\chi$: the last $\eta$ factors of
$\Phi T^{t}$ form a product of $\eta$ matrices of $\famF$, and the others are substochastic. With
$Y_i=e^{X_i/m_0}-1$ we get $\E[e^{\sum X_i/m_0}\mid\mathcal G]\le\exp\bigl(2(e-1)\sum\E X_i/m_0\bigr)$, and
Markov's inequality at the level $n^{A+2F+5}\chi/2$ gives a probability at most
$\exp(-n^{A+2F+4}\chi/m_0)$, where $\chi/m_0\ge n^{4d+D}$. Take the union over the $\exp(O(n^{D}))$ rows and
condition on success, which has probability $1-o(1)$.

\emph{Property \textup{(d)}} follows by summing the domination over times and ends. Finally erase the loops of each
path. The result is a subsequence, so distances to the ends along the path do not increase, (a)--(d) persist, and
the path still follows the support of its matrix.
\end{proof}

\section{The network of landmarks and the single cycle}\label{sec:network}

This is the only step where the pieces are assembled. We stay in the setting of Section~\ref{sec:landmarks}, and
we now have to choose the landmarks.

\subsection{Statement}
A \emph{level system} with exponents $(a,B,D)$ consists of the following: a constant number $k$ of levels
$V_0,\dots,V_{k-1}$ of pieces, each of size $\ell$, with $\log(k\ell)\le n^{D}$; for each $j$ a doubly stochastic
block $P_j$ from $V_j$ to $V_{j+1}$, dispersed with exponents $(a,D)$ and with gap at least $n^{-B}$; and a graph
$\mathbb G$ on the pieces, of degree at most $n^{D}$, which contains every arc of the support of the $P_j$. We
write $P$ for the walk on pieces made of the $P_j$. Note that $\ell$ exceeds every power of $n$.

\begin{theorem}\label{thm:system}
Given $a,B,D$, a precision $M$ and a radius $\rho_0$, there are $k_0$ and $C^{\sharp}$ such that for every constant $k\ge k_0$, every
level system with $k$ levels and all large $n$ the following holds.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item There is a random set of landmarks $\mathsf R$, arcs of $P$, such that the set $D_*$ of pieces that it
touches satisfies $\abs{D_*}\le k\ell n^{-M}$, has $O(1)$ points in every ball of radius $\rho_0$ of $\mathbb G$,
and $\Prob(x\in D_*)\le n^{-M}$ for every piece $x$.
\item On the free places there are sector weights $\Pfree=(1+o(1))P$.
\item The product law $\muh$ of these sectors, followed by actions with supports of size $s\le n^{C^{\sharp}}$ and with
$s\Gamma\le n^{-M}$, produces matchings $h$.
\item Changing only arcs that leave from exits of $\mathsf R$, one turns $\mathsf R\cup h$ into a
\textbf{Hamilton cycle} of the pieces.
\end{enumerate}
\end{theorem}

In short: the section receives a level system and returns a very sparse set of landmarks (point (1)), weights on the
free places (2), and matchings which can be turned into one cycle (3, 4). The proof chooses the marks (the sets
$A$, $Z$ of Theorem~\ref{thm:landmarks}), then short alternating cycles, then the paths that connect them, checks
that $A$ and $Z$ remain easy to reach, and finally merges.

The rest of the section is the proof. The order of the constants matters, so we fix it now.

\subsection{Constants}
Let $F=B+D+2$ and $T_0=\lceil n^{B+D+1}\rceil$. Enlarge $\rho_0$, to at least $1$, so that Corollary~\ref{cor:removal} applies when
every ball of radius $\rho_0$ loses $O(1)$ points. Let $e_\star=4F+11$, and let $J$ be such that products of at least $J$
steps of the walks have entries at most $n^{-e_\star-5}$. Then choose, in this order:
\begin{itemize}
\item the constants $J'_{\rm br},\Delta_{\rm br}$ of Lemma~\ref{lem:routing} for the radii $(\rho_0,J)$, used for
the \emph{bridges};
\item the constants $J'_{\rm cy},\Delta_{\rm cy}$ of the same lemma for the radii
$\bigl(\Delta_{\rm br},\,J+J'_{\rm br}+\rho_0+2\bigr)$, used for the \emph{cycles};
\item a separation $\Delta_{\rm mk}>2\Delta_{\rm cy}+10\,(\Delta_{\rm br}+J'_{\rm cy}+J'_{\rm br}+J+\rho_0)$;
\item a mark density $\chi=n^{-d}$ with $d>e_\star+M+100(D+1)(\Delta_{\rm mk}+1)+30F+100$;
\item a time $\tau>\Delta_{\rm mk}$ with $a\tau/8>d+2$ and such that products of $\tau$ steps have entries at most
$n^{-10d-20F-10D-100}$; and $t=2\tau$;
\item finally $k_0>10t+10\Delta_{\rm mk}$, also larger than $k_*(a/2,B+1,D+1,d,t,M)$ of Theorem~\ref{thm:landmarks}.
\end{itemize}
Nothing before the last line depends on $k$. Table~\ref{tab:constants} recalls where each constant serves.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}ll@{}}
\toprule
constant & used for\\
\midrule
$F$, $T_0$ & lengths of the bridges; mixing\\
$\rho_0$ & balls for the removal of places\\
$e_\star$, $J$ & smallness of $D_*$ as seen by the walk; access\\
$J'$, $\Delta_{\rm br}$, $\Delta_{\rm cy}$ & the two routings\\
$\Delta_{\rm mk}$, $d$ & separation and density of the marks\\
$\tau$, $t$ & length of the access walks\\
$k_0$ & number of levels\\
\bottomrule
\end{tabular}
\caption{The constants of \S\ref{sec:network}, in the order of their choice.}\label{tab:constants}
\end{table}

\subsection{Mixing}
The walk on pieces advances one level at each step and contracts centred vectors on a level by $1-n^{-B}$. Since
$\ell\le\exp(n^{D})$, for $b\ge T_0$
\begin{equation}\label{eq:fullmix}
P^b(u,v)=(1+o(1))/\ell\qquad\text{whenever }\mathrm{level}(v)\equiv\mathrm{level}(u)+b\pmod k .
\end{equation}
This holds for \emph{all} pairs of pieces. Consequently, a walk of length $b\in[2T_0,2T_0+k]$ conditioned to go from $x$
to $y$, which we call a \emph{bridge}, is dominated by the walk in the sense of Section~\ref{sec:routing}: the
probability of a first half is that of the walk, multiplied by a ratio of two quantities
$(1+o(1))/\ell$; similarly for the second half. The lengths are at most $n^{F}$, and the residue of $b$ modulo $k$
is chosen according to the levels of $x$ and $y$.

Let also $\check P$ be the symmetric walk of the first passage: $\check P(x,y)=P_0(x,y)=\check P(y,x)$ for $x\in V_0$, $y\in V_1$, and
$0$ otherwise. It is bipartite, and since $T_0=\lceil n^{B+D+1}\rceil$ exceeds its mixing time,
$\check P^{b}(z,x')=(1+o(1))/\ell$ for all $b\ge T_0$ and all $z\in V_0\cup V_1$, $x'\in V_0$ whose sides are
compatible with the parity of $b$. Hence the walk of length $2T_0$ conditioned to go from $x\in V_0$ to $x'\in V_0$
is also dominated by the walk. Let $\famF=\{P,P^{\top},\check P\}$.

\subsection{Marks}
Each piece is a candidate for $A$ with probability $\chi$, for $Z$ with probability $\chi$, and each piece of $V_0$
a candidate for a third set $\mathcal C$ with probability $10k\chi$, all independently. A candidacy is retained if there is
no other candidacy within distance $\Delta_{\rm mk}$ in $\mathbb G$ (the same piece included). So marked pieces are far
from each other. Let $S_0=A\cup Z\cup\mathcal C$. With probability $1-o(1)$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\abs A,\abs Z\le2k\ell\chi$ and $\abs{\mathcal C}\ge5k\ell\chi$;
\item $\chi/2\le(P^j\1_A)_v\le2\chi$ and $\chi/2\le((P^{\top})^j\1_Z)_v\le2\chi$ for $\tau\le j\le t$ and all $v$;
\item $\norm{\Phi\1_{S_0}}_\infty\le n\chi$ for every product $\Phi$ of $\tau$ matrices of $\famF$.
\end{enumerate}
Indeed, given a candidacy, it is retained with probability $1-o(1)$ since $n^{D(\Delta_{\rm mk}+1)}k\chi=o(1)$, so the
expectations have the required margin. The retentions are not independent, but we can colour the candidacies with
at most $n^{3D(\Delta_{\rm mk}+1)}$ colours so that those of one colour depend on disjoint sets of variables, and apply
Hoeffding's inequality colour by colour: the normalised coefficients are at most $n^{-10d}$, or superpolynomially
small for the cardinalities, so each failure has probability at most $\exp(-n^{D+2})$. We \emph{condition} on
success; marking probabilities at most double.

\subsection{The cycles}
Pair up the points of $\mathcal C$ (one may be left over). For each pair $x,x'$ we ask for three demands of matrix $\check P$: the
walk of length $2T_0$ from $x$ to $x'$, conditioned on these ends. Apply Lemma~\ref{lem:routing} with $S=S_0$; the
separation of the marks gives the local bound. We get three simple paths from $x$ to $x'$,
internally disjoint. Their lengths are no longer $2T_0$, since loops have been erased, and they need not be equal;
but they are even because $\check P$ is bipartite. This is why three paths are drawn: two of the three lengths are congruent modulo $4$, and the union of these two
paths is an alternating cycle of length $2s$ with $s$ \emph{even}. We keep this cycle and forget the third path. By
(a) there are at least $2k\ell\chi$ cycles. We write such a cycle as
\[
L_0,R_1,L_1,R_2,\dots,L_{s-1},R_0\ (\text{and back to }L_0),\qquad L_i\in V_0,\ R_i\in V_1,
\]
so that $L_i\to R_i$ and $L_i\to R_{i+1}$ are arcs, indices modulo $s$. Let $S_1$ be the union of $A$, $Z$ and the cycles.

\subsection{The bridges}
We now ask for the following bridges of $P$:
\begin{itemize}
\item inside each cycle, from $R_i$ to $L_{i+1}$ for every $i\ne0,1$;
\item the cycles being numbered $1,2,\dots$, from $R_0$ of each to $L_1$ of the next;
\item from each $a\in A$ to $L_2$ of a cycle, a different cycle for each $a$;
\item from $R_1$ of a cycle to each $z\in Z$, a different cycle for each $z$.
\end{itemize}
Figure~\ref{fig:network} shows how they connect everything.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.9cm,y=1cm,font=\small]
\foreach \c/\x in {1/0,2/6.2,3/12.4}{
 \node[box,minimum width=3.4cm,minimum height=1.6cm] (e\c) at (\x,0)
  {exchanger \c\\[2pt] {\scriptsize cycle and bridges}\\ {\scriptsize $R_i\to L_{i+1}$}};
}
\draw[lmk] ([yshift=-3mm]e1.east)--node[below]{$R_0\to L_1$}([yshift=-3mm]e2.west);
\draw[lmk] ([yshift=-3mm]e2.east)--node[below]{$R_0\to L_1$}([yshift=-3mm]e3.west);
\node[pt,label=left:{$a\in A$}] (a) at (-0.9,1.9) {};
\node[pt,label=right:{$z\in Z$}] (z) at (13.3,1.9) {};
\draw[lmk] (a) to[bend left=10] node[above right]{$a\to L_2$} ([xshift=4mm]e2.north west);
\draw[lmk] ([xshift=-4mm]e2.north east) to[bend left=10] node[above]{$R_1\to z$} (z);
\end{tikzpicture}
\caption{The network of landmarks. The exchangers are chained; each mark is attached by one bridge to some
exchanger.}\label{fig:network}
\end{figure}

There are enough cycles, by (a). All the ends are distinct and belong to $S_1$. Apply Lemma~\ref{lem:routing} with
$S=S_1$, and let $S_2$ be the resulting set. The landmarks $\mathsf R$ are the arcs $L_i\to R_i$ of the cycles and
all the arcs of the bridges. There is at most one per exit and one per entrance, since the bridges have disjoint
interiors, avoid $S_1$ and have distinct ends. The exits of $A$ and the entrances of $Z$ are imposed, while the
entrances of $A$ and the exits of $Z$ are free. The touched set $D_*$ is contained in $S_2$.

\subsection{Proof of points (1) and (2)}
By Lemma~\ref{lem:routing}(b) for the bridges, $D_*$ has $O(1)$ points in every ball of radius $\rho_0$. Apply part
(c) twice, starting from (c) of the marks: $\norm{\Phi\1_{D_*}}_\infty\le n^{e_\star}\chi$ for every product $\Phi$ of
$\tau$ matrices of $\famF$. Taking $\Phi=P^{\tau}$ and summing over the rows, $\abs{D_*}\le k\ell n^{e_\star}\chi
\le k\ell n^{-M}$. For the last assertion of (1), the marks have probability $O(k\chi)$; by
Lemma~\ref{lem:routing}(d), each of the two routings multiplies the largest point probability by at most
$Cn^{2F}$, the matrices of $\famF$ being substochastic in rows and columns. Hence
$\Prob(x\in D_*)\le Ck\chi n^{4F}\le n^{-M}$.

For (2), apply Corollary~\ref{cor:removal} to each passage $P_j$: the landmarks remove from it as many rows as
columns, $O(1)$ in each ball. We get $\Pfree=(1+O(n^{-a}))P$ on the free places, with gap at least $(1-o(1))n^{-B}$. Being $(1+o(1))$ times a
restriction of $P$, it is dispersed with exponents $(a,D)$, and the sectors have exponents $(a/2,B+1,D+1)$.

\subsection{Access to the landmarks}
We check the hypotheses \eqref{eq:accA}--\eqref{eq:accsup} of Theorem~\ref{thm:landmarks}; we treat $A$, the case
of $Z$ being symmetric. The upper bound $\Pfree^j\1_A\le3\chi$ for $\tau\le j\le t$ follows from (b) and (2). For
the lower bound, let $v$ have a free exit. A walk of $t$ steps of $P$ from $v$ to $A$ which avoids $D_*$ at times
$1,\dots,t-1$ uses free places only, so $(\Pfree^t\1_A)_v$ is at least $1-o(1)$ times
\[
(P^t\1_A)_v-\sum_{j=1}^{t-1}\bigl(P^j[\1_{D_*}\,P^{t-j}\1_A]\bigr)_v .
\]
The first term is at least $\chi/2$, and we show that each of the losses is $o(\chi)$.

\emph{Case $j\le\tau$.} Then $t-j\ge\tau$, so the loss is at most $2\chi\,(P^j\1_{D_*})_v$, and
$\norm{P\1_{D_*}}_\infty=O(n^{-a})$ because $D_*$ has $O(1)$ points in balls of radius one.

\emph{Case $j>\tau$ and $t-j\ge J$.} In $J$ steps a point reaches at most one mark of $A$, so
$\norm{P^{t-j}\1_A}_\infty\le n^{-e_\star-5}$; together with $(P^j\1_{D_*})_v\le n^{e_\star}\chi$ the loss is at most
$n^{-5}\chi$.

\emph{Case $1\le t-j=m<J$.} We claim that no point $w\in D_*$ can reach a point $a\in A$ in $m$ steps. Note first
that a cycle vertex is at distance more than $J+J'_{\rm br}+\rho_0+2$ from $a$: by Lemma~\ref{lem:routing}(b) for
the cycle paths, being closer to $a\in S_0$ would force it to be within $J'_{\rm cy}$ steps of an end $x\in\mathcal C$, and
then $x$ and $a$ would be closer than $\Delta_{\rm mk}$. So $w$ is not a cycle vertex, and it lies on some bridge
$\beta$ (the points of $A$ and $Z$ are ends of bridges). Since $w$ is within distance $J$ of $a\in S_1$,
Lemma~\ref{lem:routing}(b) says that $w$ is within $J'_{\rm br}$ steps along $\beta$ of an end $y$ of $\beta$, so
$\dist(y,a)\le J'_{\rm br}+J$. The point $y$ is a cycle vertex, which is excluded, or a mark, which must then be
$a$ itself. So $\beta$ is the bridge that starts at $a$, and $w$ is its $i$-th point with $0\le i<J'_{\rm br}$
(its other end, a cycle vertex, being too far from $a$). Then $\mathrm{level}(w)=\mathrm{level}(a)+i$, and reaching
$a$ from $w$ in $m$ steps forces $i+m\equiv0\pmod k$. This is impossible since $1\le i+m<J'_{\rm br}+J<k$.

Summing the $t-1$ losses, $(\Pfree^t\1_A)_v\ge\chi/3$, which is \eqref{eq:accA}.

\subsection{Exchangers and merging: proof of points (3) and (4)}
Theorem~\ref{thm:landmarks}, with the exponents $(a/2,B+1,D+1)$, gives matchings $h$, obtained by actions with
$\Gamma\le n^{-M}$, such that every cycle of $\mathsf R\cup h$ meets a landmark. This is (3).

In $\mathsf R\cup h$, take one of the cycles of the network with its bridges $R_i\to L_{i+1}$ ($i\ne0,1$): an
\emph{exchanger}. Its arcs $L_i\to R_i$ and bridges form two paths of the permutation, its \emph{traversals},
which start at $L_1$ and $L_2$ and end at $R_1$ and $R_0$ respectively. Replace the arcs $L_i\to R_i$ by the arcs
$L_i\to R_{i+1}$. Then one goes from $L_i$ to $L_{i+2}$, and since $s$ is even the traversal starting at $L_1$
runs through the odd indices and ends at $R_0$, while that from $L_2$ ends at $R_1$. The two traversals cover the
same pieces as before, and their destinations are exchanged (Figure~\ref{fig:exchanger}).

Consequently, if the two traversals of an exchanger lie on different cycles of the permutation, switching it
merges these two cycles, and leaves the others alone. Do this as long as possible; the number of cycles decreases,
so the process ends, and then the two traversals of every exchanger lie on a common cycle. The bridge from $R_0$
of one exchanger to $L_1$ of the next belongs to a cycle that contains a traversal of each; so all exchangers lie
on one cycle. The bridges from $A$ end at some $L_2$ and those to $Z$ start at some $R_1$, so they lie on it too.
Hence all landmarks lie on one cycle. Merging cycles preserves the property that every cycle meets a landmark.
Therefore there is only one cycle, which proves (4) and Theorem~\ref{thm:system}.\qed

\section{Proof of the approximate theorem}\label{sec:approximate}

We now prove Theorem~\ref{thm:approx} when $r=1$; by Section~\ref{sec:classes} this suffices. The plan is to cut
the vertices into $k$ levels, apply Theorem~\ref{thm:system}, and read off the density, the marginals and the
energy. Almost all of the final cycle comes from the initial random matching, and this is why the three
estimates can be precise.

Throughout, $W$ is admissible at scale $n$ with $r=1$, on $N$ vertices, and all error terms depend only on $a,B,D$
and $\nloc$.

\subsection{Constants}
Let $\bar P$ be the symmetric walk of $W$ on its $2N$ places (exits and entrances of the vertices). Fix $j_E$
such that the entries of $\bar P^{j_E}$ are at most $n^{-B-3}$ (Lemma~\ref{lem:prod}), and apply
Theorem~\ref{thm:system} with the exponents $(a/2,B+1,D+1)$, the radius $\rho_0=j_E$ and the precision
$M=B+D+20$. Fix an integer $k\ge\max(3,k_0)$; it depends only on $a,B,D$.

\subsection{Pieces and packets}
\emph{Divisibility.} Let $q=N\bmod k<k$. We need to get rid of $q$ vertices. Since $N$ exceeds every power of $n$
and the degrees are at most $n^{D}$, we can choose greedily $T=\lceil n^{D+1}\rceil$ families of $k$ arcs of $W$,
all the $2kT$ endpoints being distinct. We pick one family uniformly at random and contract its first $q$ arcs:
an arc $x\to y$ so chosen becomes a single \emph{piece}, with entrance $x$ and exit $y$. The other vertices are
pieces by themselves. There are now $N'=N-q=k\ell$ pieces, and an arc $u\to v$ between pieces is the arc of $W$
from the exit of $u$ to the entrance of $v$; a loop may appear at a contracted piece, and we delete it.

In matrix terms we have removed $q$ rows, $q$ columns and at most $q$ entries from $W$. At most $4kn^{D}$ places
lose an edge, each at most $2k$ edges. So Corollary~\ref{cor:removal}, with $\alpha=0$, gives a doubly stochastic
weight $W^\flat=(1+O(n^{-a}))W$ on the remaining arcs, with gap at least $(1-o(1))n^{-B}$.

\emph{Packets.} We next partition the pieces into packets of size $k\lceil\log n\rceil$, the last one being
larger (at most twice), \emph{with no arc inside a packet}. This is possible: take such a partition with the
fewest internal arcs. If $u\to v$ lies inside a packet $X$, there is a piece $w$ in another packet $Y$ such that
$w$ has no neighbour in $X$ and $u$ has no neighbour in $Y$, because this excludes only $O(n^{2D}(\log n)^2)$
pieces; exchanging $u$ and $w$ would decrease the number of internal arcs. The partition is chosen by a fixed
rule once the contracted arcs are known.

\subsection{Levels}
In each packet we distribute the pieces uniformly among the levels $j\in\Z/k$ in equal numbers. The $j$-th copy of
$W^\flat$ has as active places the exits of the pieces of level $j$ and the entrances of those of level $j+1$:
there are $\ell$ of each, every place is active with probability $1/k$, and no arc lies inside a packet. So
Theorem~\ref{thm:slicing}, with the packets as groups, gives a choice of the levels and, for every $j$, a doubly
stochastic block
\begin{equation}\label{eq:Pj}
P_j=(1+o(1))\,kW^\flat\quad(\text{active places}),\qquad\text{with gap at least }n^{-B-1}
\end{equation}
(the theorem gives $c_{1/k}n^{-B}$). Let $\mathbb G$ join two pieces when an arc of $W$, in either direction,
joins their vertices. A piece has at most two vertices, so $\mathbb G$ has degree at most $4n^{D}\le n^{D+1}$. We
have obtained a level system with exponents $(a/2,B+1,D+1)$ in the sense of Section~\ref{sec:network}.

\subsection{The random cycle}
We draw successively the contracted arcs (which determine the packets), denoted by $\kappa$; the levels
$\lambda$; the landmarks $\mathsf R$; a matching $h_0$ from $\muh$ on the sector weights $\Pfree$; the actions,
which give $h_1$; we then merge cycles as in Theorem~\ref{thm:system}(4) and expand the contracted arcs. The
result is a Hamilton cycle $H$ of $W$. A last conditioning, in \S\ref{ssec:energy}, will give the law $\pi$. Put
$\omega=(\kappa,\lambda)$.

For the three estimates that follow it is useful to keep in mind where the arcs of $H$ come from. An arc is
either \emph{contracted} (fewer than $k$ of them), or a \emph{landmark} unchanged by the merging, or an arc
\emph{of the initial matching} $h_0$, or an arc \emph{created by an action}. The arcs created by the merging are
counted with the landmarks, since they leave from exits of $\mathsf R$.

\subsection{Density}
Fix a cycle $H$ and condition on $\kappa$. For $H$ to be obtained it must contain the contracted arcs, and its
other arcs must go up by one level; so $\lambda$ is determined by the level of one piece, hence there are at most
$k$ possibilities. For such a $\lambda$ and a set of landmarks $\mathsf R$, the merging only changes landmarks, so
$h_1$ is the restriction $y$ of $H$ to the free exits. By \eqref{eq:statedensity} and then \eqref{eq:mdens},
\[
\Prob(h_1=y)\le e^{o(N)}\,\muh(y)\le e^{N'+o(N)}\prod_{\text{free }e}\Pfree(e).
\]
Here $\Pfree(e)=(1+o(1))kW_e$, and there are at most $N'$ free arcs. The arcs of $H$ that do not occur in the
product are the $q<k$ contracted ones and at most $N'n^{-M}$ landmarks, each of weight at least $n^{-D}$: they
cost $e^{o(N)}$. Hence
\[
\Prob(H\mid\kappa,\lambda,\mathsf R)\le e^{N'+o(N)}\,k^{N'}\,w(H).
\]
It remains to bound $\Prob(\lambda\mid\kappa)$. A packet of $u$ pieces has at least $k^{u}/(u+1)^{k}$ balanced
distributions; there are $O(N/\log n)$ packets, with $u=O(\log n)$, so the factors $(u+1)^{k}$ multiply to
$\exp(O(kN\log\log n/\log n))=e^{o(N)}$, and so does the density of
Theorem~\ref{thm:slicing}. Therefore $\Prob(\lambda\mid\kappa)\le e^{o(N)}k^{-N'}$. The two factors $k^{\pm N'}$
cancel:
\begin{equation}\label{eq:density}
\Prob(H)\le e^{N+o(N)}\,w(H).
\end{equation}

\subsection{Marginals}
Fix an arc $e=(x,y)$ of $W$. The probability that it is contracted, or that one of $x,y$ is an end of a contracted
arc, is at most $3/T=o(n^{-D})=o(W_e)$. Otherwise $e$ belongs to $H$ only as an arc $u\to v$ between two distinct
pieces. These lie in different packets, so $\lambda(v)=\lambda(u)+1$ has probability $1/k+o(1)$ (the levels in two
packets are independent and uniform, up to a negligible total variation, by Theorem~\ref{thm:slicing}). Fix such an
$\omega$. By Theorem~\ref{thm:system}(1), $u,v\notin D_*$ except with probability at most $2n^{-M}$. In that case
$H$ and $h_1$ agree at the exit of $u$; moreover $h_0(u)\ne h_1(u)$ has probability $O(n^{-M})$
(Corollary~\ref{cor:touched}), and by \eqref{eq:mmarg}, when $u$ and $v$ are free,
$\Prob(h_0(u)=v\mid\mathsf R)=(1+o(1))\Pfree(u,v)=(1+o(1))kW_e$. Hence
\[
\Prob(e\in H\mid\omega)=(1+o(1))kW_e+O(n^{-M}).
\]
Integrating, $\Prob(e\in H)=(1+o(1))W_e$, since $W_e\ge n^{-D}$ and $M>D+1$.

\subsection{Energy}\label{ssec:energy}
For a function $g$ on the $2N$ places let $Q(g)=\sum_eW_e(g_{e^-}-g_{e^+})^2$, where $e^-$ is the exit and $e^+$
the entrance of the arc $e$, and let $\En_H(g)=\sum_{e\in H}(g_{e^-}-g_{e^+})^2$. Let $U^\circ$ be the centred part
of the slow space $U_{1/2}$ of $\bar P$. By \eqref{eq:smallmass}, for $g\in U^\circ$, a set $T$ of places and every
$j$,
\begin{equation}\label{eq:star}
\sum_{z\in T}g_z^2\le4^{j}\,\norm{\bar P^j\1_T}_\infty\,n^{B}\,Q(g).
\end{equation}

\emph{The free arcs of the first matching.} Let $A_e$ be the matrix of $(g_{e^-}-g_{e^+})^2$ on $(U^\circ,Q)$. Then
$\sum_eW_eA_e=I$, and by \eqref{eq:star} the norm of $A_e$ is negligible. Given $\omega$ and $\mathsf R$, we have
$\sum\Pfree(e)A_e/(2k)\preceq I$. By \eqref{eq:mconc}, except with negligible probability, the free arcs given by
$h_0$ have energy at most $20k\,Q(g)$ on $U^\circ$.

\emph{All other arcs of $H$} are contracted arcs, landmarks, and arcs changed by the actions. They form a partial
matching of the places, so their energy is at most $2\sum_{z\in T}g_z^2$, where $T$ is the set of their places.
This set is covered by the three sets below, and by \eqref{eq:star} it suffices that each of them satisfies
$\norm{\bar P^j\1_T}_\infty=O(n^{-B-3})$ for some fixed $j$.
\begin{itemize}
\item \emph{Contracted places.} There are at most $2k$ of them; take $j$ large.
\item \emph{The places of the pieces of $D_*$.} Take $j=j_E$. A walk of $\bar P$ moves between pieces that are
adjacent in $\mathbb G$, so from a place $z$ it reaches in $j_E$ steps only places of pieces within distance
$\rho_0=j_E$ of the piece of $z$. There are $O(1)$ pieces of $D_*$ among them, with two places each. Hence
$\norm{\bar P^{j_E}\1_T}_\infty=O(n^{-B-3})$.
\item \emph{Arcs changed by the actions.} Let $I_u$ indicate that the piece $u$ is touched, and let $T(u)$ consist
of its exit and of all neighbours of its exit in $\bar P$; the new arcs lie in $\bigcup_{I_u=1}T(u)$. For a row $v$
of $\bar P^j$ the numbers $c_u=\sum_{z\in T(u)}\bar P^j(v,z)$ have sum at most $1+n^{D}$ and maximum at most
$(1+n^{D})\max\bar P^j$. The supports of the actions have size $s\le n^{C}$ with a fixed $C$; choose $j$
\emph{after} $C$ and apply Corollary~\ref{cor:touched} to $c_u/(1+n^{D})$ with
$\delta=n^{-B-3}/(1+n^{D})$, which exceeds a constant times $\Gamma$ since $M>B+D+4$. Except with probability at
most $\exp(-n^{D+2})$, $\norm{\bar P^j\1_T}_\infty\le n^{-B-3}$.
\end{itemize}
The integer $j$ of the last item is only used in the analysis; no parameter of the construction depends on it.

\emph{Conclusion.} Except with negligible probability, $\En_H\le(20k+o(1))Q$ on $U^\circ$. Let now $g=c+g_1+g_2$
with $c$ constant, $g_1\in U^\circ$ and $g_2\perp U_{1/2}$. Constants change nothing, $Q(g)=Q(g_1)+Q(g_2)$,
$Q(g_2)\ge\norm{g_2}^2/2$ and $\En_H(g_2)\le2\norm{g_2}^2$. So
\[
\En_H(g)\le2\En_H(g_1)+2\En_H(g_2)\le41k\,Q(g).
\]
We condition on this event: this is the law $\pi$. The bound \eqref{eq:density} is multiplied by $1+o(1)$ and the
marginals change by a negligible amount, hence by $o(W_e)$. This proves Theorem~\ref{thm:approx} for $r=1$, with
$C_0=41k$, and therefore, by Section~\ref{sec:classes}, for every $r$. Together with Section~\ref{sec:exact},
this proves Theorem~\ref{thm:main}.\qed

\section{Consequences}\label{sec:consequences}

\subsection{Regular digraphs}
Let $G$ be a digraph on $N$ vertices in which every in-degree and out-degree equals $d$, let $A_G$ be its
adjacency matrix, and suppose that $W=A_G/d$ is admissible at scale $n$, with $n$ large.

\begin{corollary}\label{cor:fractional}
There is a probability distribution on the Hamilton cycles of $G$ in which every arc appears with probability
exactly $1/d$. Each of these cycles is thin in the sense of Theorem~\ref{thm:main}\textup{(iii)}.
\end{corollary}

This is Theorem~\ref{thm:main}(i) and (iii). In other words $G$ has an exact fractional Hamilton decomposition:
nonnegative weights on its Hamilton cycles, such that the total weight of the cycles through any arc is $1$.

\begin{corollary}\label{cor:count}
The number of Hamilton cycles of $G$, and the number of those satisfying \textup{(iii)}, are both
$\bigl((1+o(1))\,d/e\bigr)^{N}$.
\end{corollary}

\begin{proof}
The entropy of a law is at most the logarithm of the size of its support, and $\Ent(W)=N\log d$. So
Theorem~\ref{thm:main}(ii) shows that there are at least $\exp(N\log d-N-o(N))$ thin Hamilton cycles. In the
other direction, every Hamilton cycle is a permutation supported on $A_G$, and by Br\`egman's
inequality \cite{Bre73} (the permanent of a $0$--$1$ matrix with row sums $d_i$ is at most $\prod_i(d_i!)^{1/d_i}$) the
permanent of $A_G$ is at most $(d!)^{N/d}$. Since $d\ge n^{a}\to\infty$, this is
$(d/e)^{N}e^{o(N)}$.
\end{proof}

For many of these graphs the existence of one Hamilton cycle was known (Table~\ref{tab:existence}), and for
pseudorandom graphs under stronger spectral assumptions the count is due to Krivelevich~\cite{Kri12}.

By Schrijver's theorem~\cite{Sch98}, a $d$-regular digraph has at least $\bigl((d-1)^{d-1}/d^{d-2}\bigr)^{N}
=(d/e)^{N}e^{o(N)}$ spanning permutations as $d\to\infty$, so under our hypotheses asking for a single cycle
loses only a factor $e^{o(N)}$.

\begin{corollary}\label{cor:spectral}
Suppose that $G$ is obtained from a $d$-regular graph by orienting each edge in both directions. Then the graph has
a Hamilton cycle $H$ whose Laplacian satisfies $\mathcal L_H\preceq(2C_0/d)\,\mathcal L_G$, where $\mathcal L_G$ is
the Laplacian of the graph.
\end{corollary}

\begin{proof}
Take $H$ in the support of $\nu$ and apply (iii) with $f=g$, summed over the classes. The left side is
$\sum_{(x,y)\in H}(f_x-f_y)^2$ and the right side is $(C_0/d)\sum_{(x,y)}A_{xy}(f_x-f_y)^2
=(2C_0/d)\ip f{\mathcal L_Gf}$.
\end{proof}

In particular $H$ uses at most a fraction $2C_0/d$, in number of edges, of each cut of the graph: it is a thin
Hamilton cycle, with a thinness of the best possible order.

\subsection{The hypercube}
We check that the hypotheses are satisfied by the hypercube $Q_n$, with a robustness to the weights.

\begin{lemma}\label{lem:cube}
Let $n$ be large and let $W$ be a doubly stochastic matrix supported on the arcs of $Q_n$, with all entries on
these arcs between $1/(2n)$ and $2/n$. Then $W$ is admissible at scale $n$ with $r=2$, $a=1/4$, $B=1$, $D=2$ and a
function $\nloc$ that does not depend on $W$. For $W_{xy}=1/n$ one can take $D=1$, for every $n\ge2$.
\end{lemma}

\begin{proof}
\ref{H1}, \ref{H2} and \ref{H4} are clear, the classes being the two parity classes and $N=2^{n}$. For \ref{H3}:
the energy of $W$ on the block $V_0\times V_1$ is at least half that of the uniform weight. The singular values of
the uniform block are the numbers $\abs{1-2i/n}$, so its gap is $2/n$; hence the gap of $W_i$ is at least $1/n$
(and $2/n$ in the uniform case).

For \ref{H5} let $\abs S,\abs T\le n^{C}$. Then $\norm{W_{S,T}}\le(2/n)\,\mu$, where $\mu$ is the largest
eigenvalue of the adjacency matrix of the subgraph $F$ of $Q_n$ induced by $S\cup T$. By the edge isoperimetric
inequality, a set of $m$ vertices of the cube spans at most $\frac12m\log_2m$ edges. So every subgraph of $F$ has a
vertex of degree at most $\delta=\log_2(2n^{C})$, and the edges of $F$ can be oriented with out-degrees at most
$\delta$. The maximum degree of $F$ is at most $n$. For $x\ge0$ and $\beta>0$,
\[
\sum_{uv\in E(F)}2x_ux_v\le\sum_{u\to v}\bigl(\beta x_u^2+x_v^2/\beta\bigr)\le(\beta\delta+n/\beta)\norm x^2,
\]
so $\mu\le2\sqrt{\delta n}$ with $\beta=\sqrt{n/\delta}$. Therefore
$\norm{W_{S,T}}\le4\sqrt{\delta/n}\le n^{-1/4}$ once $n$ is large in terms of $C$.
\end{proof}

\subsection{An illustration: counting on the hypercube}
To see how sharp the entropy bound is, apply Corollary~\ref{cor:count} to the hypercube. Here $N=2^n$ and
$d=n$, and $W=A/n$ is admissible by Lemma~\ref{lem:cube}. The number $h(n)$ of oriented Hamilton cycles of $Q_n$
therefore satisfies
\[
h(n)=\Bigl((1+o(1))\,\frac ne\Bigr)^{2^n}:
\]
the lower bound is Theorem~\ref{thm:main}(ii), since $\Ent(W)=N\ln n$, and the upper bound is Br\`egman's
inequality~\cite{Bre73}. A more precise estimate,
$h(n)^{1/2^n}=n/e+O(\log n)$, is obtained by a direct construction in~\cite{Vin26gray}.

\subsection{Weights on the hypercube}
\begin{corollary}\label{cor:cubeweights}
For all large $n$, every doubly stochastic matrix supported on the arcs of $Q_n$ with entries between $1/(2n)$ and
$2/n$ on these arcs is the matrix of arc marginals of a random Hamilton cycle of the digraph $Q_n$, of entropy at
least $\Ent(W)-2^{n}(1+o(1))$, all of whose cycles satisfy $\En_{H_i}\le C_0\En_{W_i}$.
\end{corollary}

For the uniform weight the existence of \emph{some} law with marginals $1/n$ follows
from the symmetry of the cube, by applying a random automorphism to a Gray code. The entropy and the thinness do
not follow from this argument, and for general weights there is no symmetry at all.

\section{Products of many small graphs}\label{sec:products}

Theorem~\ref{thm:main} reduces Hamiltonicity questions to the construction of a single doubly stochastic weight.
For Cartesian products of many small digraphs this weight can be written down explicitly. For undirected graphs we make no claim of
novelty for the existence criterion. What the present method adds concerns digraphs, where the
periods of the factors enter, and the random cycle with prescribed arc probabilities.

Let $F$ be a strongly connected loopless digraph. Its \emph{period} $p$ is the greatest common divisor of the
lengths of its closed walks, and there is a \emph{class map} $h_F\colon V(F)\to\Z/p$ such that every arc increases
$h_F$ by one. In the Cartesian product $F_1\times\dots\times F_n$ a step follows one arc in exactly one coordinate.
Put $g=\gcd(p_1,\dots,p_n)$ and $h(x)=\sum_ih_{F_i}(x_i)\bmod g$.

\begin{theorem}\label{thm:product}
For every $b\ge2$ there is $n_0(b)$ such that the following holds for $n\ge n_0(b)$ and all strongly connected
loopless digraphs $F_1,\dots,F_n$ with between $2$ and $b$ vertices. Their Cartesian product has a Hamilton cycle
if and only if the $g$ fibres of $h$ have the same size. In that case there are an explicit doubly stochastic
matrix $W$ on the arcs of the product, with all its entries on these arcs between $1/(2b^3n)$ and $2b^3/n$, and a
random Hamilton cycle in which every arc $xy$ has probability exactly $W_{xy}$, of entropy at least
$\Ent(W)-(1+o(1))\abs X$, where $X$ is the set of vertices of the product.
\end{theorem}

For symmetric digraphs, that is for connected graphs, the period is $2$ or $1$ according to whether the factor is
bipartite or not, and the criterion says that the product is Hamiltonian unless all the factors are bipartite with
colour classes of different sizes. For instance, $P_3^{n}$, where $P_3$ is the path with three vertices, has no Hamilton cycle, while the product of one
triangle and $n-1$ copies of $P_3$ has one for large $n$. We have not surveyed the literature on the directed
criterion and make no claim of priority for it.

The condition is necessary since each step increases $h$ by one, so a cycle visits the fibres in turn. The rest of
the section proves sufficiency. Let $X=\prod V(F_i)$, $\mathsf N=\abs X$ and $X_k=h^{-1}(k)$; we assume that
$\abs{X_k}=\mathsf N/g$ for all $k$. Note that $g\le b$. Constants $C_b$ depend on $b$ only.

\subsection{An explicit weight}
\emph{On one factor.} Every arc of $F_i$ lies on a simple cycle. Choose one for each arc and let $Q_i$ be
$b^{-3}$ times the sum of the indicators of these cycles. It is Eulerian (at each vertex, in-degree equals
out-degree), at least $\beta=b^{-3}$ on every arc, and its degrees $q_i(u)=\sum_vQ_i(u,v)$ lie in $[\beta,1]$.

\emph{On the product.} Let $x^{i\to v}$ be $x$ with $x_i$ replaced by $v$, and set
\[
Y(x,x^{i\to v})=Q_i(x_i,v)\,c_i(x),\qquad c_i(x)=\int_0^1\prod_{j\ne i}\bigl(1-t\,q_j(x_j)\bigr)\,dt .
\]
Since $c_i(x)$ does not depend on $x_i$, the in-degree of $Y$ at $y$ is $\sum_iq_i(y_i)c_i(y)$, the same as the
out-degree. This common degree, $\deg_Y(x)$, is obtained by integrating a derivative:
\[
\deg_Y(x)=\sum_iq_i(x_i)c_i(x)=1-\varepsilon(x),\qquad\varepsilon(x)=\prod_j\bigl(1-q_j(x_j)\bigr)\le(1-\beta)^n .
\]
So $Y$ is Eulerian and almost stochastic, with an exponentially small defect. Moreover
$1/n\le c_i(x)\le1/(n\beta)$, because $\beta\le q_j\le1$; hence $Y$ is between $\beta/n$ and $1/(\beta n)$ on
every arc.

\subsection{Canonical paths}
Say that two vertices are \emph{adjacent for departures} if they have a common out-neighbour; they then lie in the
same fibre. We join the vertices of a fibre by short paths of this graph, no vertex being used too often.

\begin{lemma}\label{lem:departures}
Let $K$ be a set of at least two coordinates, and let $x,z$ agree outside $K$ and satisfy
$\sum_{i\in K}\bigl(h_{F_i}(z_i)-h_{F_i}(x_i)\bigr)\equiv0$ modulo $\gcd_{i\in K}p_i$. Then $x$ and $z$ are joined
in the departure graph by a path which only changes coordinates of $K$.
\end{lemma}

\begin{proof}
In a strongly connected digraph of period $p$, there are walks from $a$ to $b$ of every large enough length
$\equiv h_F(b)-h_F(a)\pmod p$: the lengths of closed walks at a point form a semigroup with greatest common divisor
$p$, so it contains all large multiples of $p$. By B\'ezout's theorem, and after adding suitable multiples of
$\prod_{i\in K}p_i$, there are integers $m_i$, $i\in K$, with $\sum m_i=0$, with
$m_i\equiv h_{F_i}(z_i)-h_{F_i}(x_i)\pmod{p_i}$, and with all $\abs{m_i}$ large. So there is a walk of length $m_i$
from $x_i$ to $z_i$ if $m_i>0$, and of length $-m_i$ from $z_i$ to $x_i$ if $m_i<0$.

We prove by induction on $\sum\abs{m_i}$ the following statement: if $\sum_{i\in K}m_i=0$, the vertices agree
outside $K$, and for each $i$ there is a walk of length $\abs{m_i}$, from $x_i$ to $z_i$ if $m_i\ge0$ and from
$z_i$ to $x_i$ if $m_i<0$, then $x$ and $z$ are joined as stated. If $\sum\abs{m_i}=0$ then $x=z$. Otherwise pick
$m_i>0>m_j$, let $x_i\to v$ be the first step of the walk of the coordinate $i$, and $w\to x_j$ the last step of
that of $j$. Let $x'$ be $x$ with $x_i,x_j$ replaced by $v,w$. Then $x$ with $x_i$ replaced by $v$ is an
out-neighbour of both $x$ and $x'$. For $x'$, the integers $m_i-1$, $m_j+1$ and the shortened walks satisfy the
hypotheses.
\end{proof}

Take a \emph{reserve} $K_0$ of at most $b+2$ coordinates containing the first two and one coordinate of each value of
the period; every set $K\supset K_0$ has $\gcd_{i\in K}p_i=g$. Let $x,y\in X_k$. For $0\le t\le n$ let $z^{t}$
coincide with $y$ on the coordinates $j\le t$ outside $K_0$ and with $x$ on the coordinates $j>t$ outside $K_0$, its
coordinates in $K_0$ being chosen by a fixed rule so that $z^t\in X_k$. Consecutive points of the sequence
$x,z^0,z^1,\dots,z^n,y$ differ only on $K_0$ and at most one further coordinate, that is, on a set of at most $b+3$
coordinates containing $K_0$. Lemma~\ref{lem:departures} joins them by a path changing only these coordinates, which
we may take simple, hence of length at most $b^{b+3}$. The concatenation is the canonical path from $x$ to $y$; it
has length $O_b(n)$.

Number the portions of the path by $t=0,\dots,n+1$, the two extreme ones being $x\to z^0$ and $z^n\to y$. A
given vertex $v$ lies on the $t$-th portion of the path from $x$ to $y$ for at most $C_b\mathsf N$ pairs
$(x,y)$. Indeed, outside the active coordinates $K$, the vertex $v$ displays $y_j$ for $j<t$ and $x_j$ for $j>t$;
what remains to be chosen are the other letters $x_j$ ($j<t$) and $y_j$ ($j>t$), at most $\mathsf N$
possibilities, and the coordinates of $x$ and $y$ in $K$, at most $b^{2(b+3)}$. Summing over $t$, \emph{each vertex
lies on at most $C_bn\mathsf N$ canonical paths}.

\subsection{Restoring the degrees}
We now add to $Y$ a small signed weight $\Delta Y$, supported on the arcs, so that the block from $X_k$ to $X_{k+1}$
has all its row and column sums equal to $1$. The row $x\in X_k$ misses $\varepsilon(x)$, and so does the column
$y\in X_{k+1}$. The two totals are equal: summing $\deg_Y=1-\varepsilon$ over $X_k$ and over $X_{k+1}$ gives in both cases the
total weight of the block, and $\abs{X_k}=\abs{X_{k+1}}$. Call this total defect $S_k$ and let
\[
\gamma(x,y)=\frac{\varepsilon(x)+\varepsilon(y)-S_k/\abs{X_k}}{\abs{X_k}}\qquad(x\in X_k,\ y\in X_{k+1}).
\]
Its row sums are $\varepsilon(x)$ and its column sums are $\varepsilon(y)$. It remains to transport the amount $\gamma(x,y)$ from
the row $x$ to the column $y$ along arcs. Let $\pi y\in X_k$ be obtained from $y$ by moving its first coordinate to
a fixed in-neighbour, and let $x=v_0,v_1,\dots,v_m=\pi y$ be the canonical path, $c_l$ being a common out-neighbour
of $v_l$ and $v_{l+1}$. Add $\gamma(x,y)$ on the arcs $(v_l,c_l)$, subtract it on the arcs $(v_{l+1},c_l)$, and add
it on the arc $(\pi y,y)$. All intermediate row and column sums cancel, so this changes the row $x$ and the column
$y$ by $\gamma(x,y)$ and nothing else. Let $\Delta Y$ be the total of these changes over all pairs.

Since $\abs{\gamma}\le2(1-\beta)^n/\abs{X_k}$, the map $\pi$ is at most $b$-to-one, and each vertex lies on at most
$C_bn\mathsf N$ paths, we get $\abs{\Delta Y(v,c)}\le C_bn(1-\beta)^n$ on every arc. This is negligible compared with
$Y\ge\beta/n$. Hence $W=Y+\Delta Y$ is doubly stochastic, zero off the arcs, and between $\beta/(2n)$ and
$2/(\beta n)$ on the arcs, for $n$ large.

\subsection{Admissibility}
We check that $W$, with the classes $X_0,\dots,X_{g-1}$, is admissible at scale $n$ with $a=1/4$, $B=4$, $D=2$ and
a function $\nloc$ depending only on $b$. For $n$ large, \ref{H1} holds since $\log\mathsf N\le n\log b\le n^2$, \ref{H2} since $g\le b$, and \ref{H4}
since $W\ge\beta/(2n)\ge n^{-2}$ on the arcs.

\emph{Gap.} Let $f$ be a function on $X_k$ and $f'$ on $X_{k+1}$, let
$E(z)=\sum_cW_{zc}(f_z-f'_c)^2$, and $E=\sum_{z\in X_k}E(z)$. If $z,z'$ have a common out-neighbour $c$, then
$\abs{f_z-f_{z'}}\le\abs{f_z-f'_c}+\abs{f_{z'}-f'_c}\le\sqrt{2n/\beta}\,(\sqrt{E(z)}+\sqrt{E(z')})$. Summing along a
canonical path and using the Cauchy--Schwarz inequality,
$(f_u-f_{u'})^2\le C_bn^2\sum_{z}E(z)$, the sum over the points of the path. Now
$\sum_{u\in X_k}(f_u-\bar f)^2=\frac1{2\abs{X_k}}\sum_{u,u'}(f_u-f_{u'})^2$, each point lies on at most
$C_bn\mathsf N$ paths, and $\mathsf N/\abs{X_k}=g\le b$. Hence $\sum_{X_k}(f-\bar f)^2\le C_bn^3E$. On the other side,
$\sum_{c\in X_{k+1}}(f'_c-\bar f)^2=\sum_{z,c}W_{zc}(f'_c-\bar f)^2\le2E+2\sum_{X_k}(f-\bar f)^2$. So the block has
gap at least $n^{-4}$ for $n$ large.

\emph{Local norm.} Join two vertices of $X$ when they differ in exactly one coordinate. Every set $T$ of $m\ge1$
vertices contains one with at most $(b-1)\log_2m$ neighbours in $T$. This is proved by induction on $m$: if $m>1$,
some coordinate takes two values on $T$, and one of the corresponding layers has at most $m/2$ points; a point of
that layer given by induction has at most $b-1$ further neighbours in $T$. The maximal degree of this graph is at
most $(b-1)n$, and it contains the support of $W$. The argument of Lemma~\ref{lem:cube} then gives, for
$\abs S,\abs T\le n^{C}$,
\[
\norm{W_{S,T}}\le C_b\,\frac1n\sqrt{n\log(2n^{C})}\le n^{-1/4}
\]
when $n$ is large in terms of $C$ and $b$.

\begin{proof}[End of the proof of Theorem~\ref{thm:product}]
By Theorem~\ref{thm:main}, for $n$ large in terms of $b$ there is a law on the Hamilton cycles of $W$ with arc
marginals $W$ and entropy at least $\Ent(W)-(1+o(1))\abs X$. The bounds on the entries of $W$ were proved above.
\end{proof}

\section{Matrices with several blocks}\label{sec:blocks}

In Definition~\ref{def:admissible} the support of $W$ goes through the classes $V_0,\dots,V_{r-1}$ cyclically. We
now let the rows and the columns of $W$ be grouped into blocks in an arbitrary way.

\subsection{Setting and statement}\label{sec:blocks-statement}
Let $W$ be a doubly stochastic matrix on $V$ with zero diagonal, let $S$ be a finite set, and let
$t,h\colon V\to S$ be maps such that $W_{xy}>0$ implies $t(x)=h(y)$. Thus the arcs that leave $x$ belong to the
block $t(x)$, and the arcs that enter $y$ belong to the block $h(y)$. For $s\in S$ put $X_s=t^{-1}(s)$,
$Y_s=h^{-1}(s)$ and let $W_s$ be the submatrix $X_s\times Y_s$. It is doubly stochastic, so
$\abs{X_s}=\abs{Y_s}=:m_s$. The \emph{block graph} $\mathcal D$ has vertex set $S$, and each $v\in V$ gives an edge
between $h(v)$ and $t(v)$. We say that $v$ is a \emph{passage vertex} if $h(v)\ne t(v)$, and that an arc $xy$ is
\emph{direct} if both $x$ and $y$ are passage vertices: a cycle that uses it enters the block $t(x)$ through $x$ and
leaves it at once through $y$.

Fix $a$, $B$, $D$ and $\nloc$ as before. We say that $(W,t,h)$ is \emph{block admissible at scale $n$} if the
following hold.
\begin{enumerate}[label=\textup{(B\arabic*)}]
\item\label{B1} $W$ is as above and $\log m_s\le n^{D}$ for every $s$.
\item\label{B2} $1-\sigma_2(W_s)\ge n^{-B}$ for every $s$.
\item\label{B3} Every nonzero entry of $W$ is at least $n^{-D}$.
\item\label{B4} If $s\in S$, $C\in\mathbb N$, $n\ge\nloc(C)$, $P\subset X_s$, $Q\subset Y_s$ and
$\abs P,\abs Q\le n^{C}$, then $\norm{W_{P,Q}}\le n^{-a}$.
\item\label{B5} The block graph $\mathcal D$ is connected.
\end{enumerate}

\begin{theorem}[Several blocks, no direct arcs]\label{thm:blocks}
For all $a,B,D$ there is a constant $C_0=C_0(a,B,D)$, and for every $\nloc$ there are a scale $n_0$ and a sequence
$\varepsilon_n\to0$, such that the following holds. If $n\ge n_0$, $(W,t,h)$ is block admissible at scale $n$ and
$W$ has no direct arc, then there is a probability distribution $\nu$ on the Hamilton cycles of $W$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\nu(xy\in H)=W_{xy}$ for all $x,y\in V$;
\item $\Ent(\nu)\ge\Ent(W)-N-\varepsilon_nN$, where $N=\abs V$;
\item every $H$ with $\nu(H)>0$ satisfies $\En_{H_s}(f,g)\le C_0\,\En_{W_s}(f,g)$ for all $s\in S$,
$f\colon X_s\to\R$ and $g\colon Y_s\to\R$, where $H_s$ is the set of arcs of $H$ leaving $X_s$.
\end{enumerate}
\end{theorem}

There is no bound on the number of blocks or of passage vertices. As in Remark~\ref{rem:pairs},
$\nu(e,e'\in H)\le n^{D}W_eW_{e'}$ for two distinct arcs $e,e'$.

\begin{example}\label{ex:glued}
Let $W^0$ be admissible at scale $n$ on $V_0$ with $r=1$, and let $v_0\in V_0$. On $V_0\times\{0,1\}$ let
$h(v,i)=i$, let $t(v,i)=i$ for $v\ne v_0$ and $t(v_0,i)=1-i$, and put $W_{(v,i)(w,j)}=W^0_{vw}$ if $t(v,i)=j$, and
$0$ otherwise. This gives two blocks, both equal to $W^0$ up to the names of the rows, and two passage vertices. The
arcs between these two vertices have weight $W^0_{v_0v_0}=0$, so there is no direct arc.
\end{example}

Theorem~\ref{thm:blocks} does not contain Theorem~\ref{thm:main} with $r\ge2$ classes. There $X_s=V_s$ and
$Y_s=V_{s+1}$, every vertex is a passage vertex, and every arc is direct.

\subsection{Proof}
The blocks are removed one at a time. In the course of the induction the vertices are replaced by paths that have
already been built, so we work with the following objects. A \emph{path system} consists of finite sets $R$ (rows)
and $C$ (columns), a bijection $\tau\colon C\to R$, maps $t\colon R\to S$ and $h\colon C\to S$, and a matrix $W$ on
$R\times C$ as above, satisfying \ref{B1}--\ref{B4}; only the condition on the diagonal is dropped. One should think
of a path that is entered through the column $y$ and left from the row $\tau y$. Its block graph
$\mathcal D_\tau$ has an edge between $h(y)$ and $t(\tau y)$ for each $y\in C$. A column $y$ is \emph{passing} if
$h(y)\ne t(\tau y)$, and a row $x$ is passing if the column $\tau^{-1}x$ is. We require
\begin{enumerate}[label=\textup{(\alph*)}]
\item $W_{\tau y,y}=0$ for all $y\in C$;
\item $W_{xy}=0$ if the row $x$ and the column $y$ are both passing;
\item $\mathcal D_\tau$ is connected.
\end{enumerate}
With $R=C=V$ and $\tau$ the identity, these conditions are the hypotheses of Theorem~\ref{thm:blocks}. So that
theorem is contained in the following statement.

\begin{proposition}\label{prop:paths}
Let $(R,C,\tau,t,h,W)$ be a path system satisfying \textup{(a)--(c)}, with $n\ge n_0$. There is a random bijection
$\sigma\colon R\to C$ with $\Prob(\sigma x=y)=W_{xy}$ such that $\tau\sigma$ is a single cycle of $R$, its entropy is
at least $-\sum W_{xy}\log W_{xy}-\abs R-\varepsilon_n\abs R$, and every value satisfies \textup{(iii)}. The constants
$C_0$, $n_0$ and $\varepsilon_n$ are those of Theorem~\ref{thm:main} with $r=1$.
\end{proposition}

\begin{proof}
We argue by induction on $\abs S$. Let $s\in S$ be such that the graph $\mathcal D_\tau-s$ is connected, for instance a leaf of a spanning tree (if
$\abs S=1$, take the only element). Let $P=\{y\in Y_s: t(\tau y)=s\}$ be the set of columns of $s$ that are not
passing. Then $\tau P$ is the set of rows $x\in X_s$ that are not passing. Since $\abs{X_s}=\abs{Y_s}$, we can fix a
bijection $\varphi\colon Y_s\to X_s$ which agrees with $\tau$ on $P$ and maps $Y_s\setminus P$ to
$X_s\setminus\tau P$. Define $\widetilde W(x,\varphi y)=W_{xy}$ for $x\in X_s$, $y\in Y_s$. This matrix on $X_s$ is
doubly stochastic, and its diagonal vanishes: for $y\in P$ by (a), and for $y\notin P$ by (b), since then the row
$\varphi y$ and the column $y$ are both passing. By \ref{B1}--\ref{B4}, $\widetilde W$ is admissible at scale $n$
with $r=1$. Theorem~\ref{thm:main} gives a random cyclic permutation $\rho$ of $X_s$ with marginals $\widetilde W$.
Put $\beta=\varphi^{-1}\rho\colon X_s\to Y_s$. Then $\Prob(\beta x=y)=W_{xy}$, and
\[
\En_{\{(x,\beta x)\}}(f,g)=\En_{\{(x,\rho x)\}}(f,g\circ\varphi^{-1})\le C_0\,\En_{\widetilde W}(f,g\circ\varphi^{-1})
=C_0\,\En_{W_s}(f,g).
\]
If $\abs S=1$, then $\tau$ maps $C=Y_s$ to $R=X_s$, no column is passing, $\varphi=\tau$, and $\sigma=\beta$ is as
required, since $\tau\sigma=\rho$.

Let $\abs S\ge2$. By (c) the block $s$ has a passing row or a passing column, hence both, their numbers being equal:
$P\ne Y_s$. We define a path system on $R'=R\setminus X_s$, $C'=C\setminus Y_s$, $S'=S\setminus\{s\}$, with the
restriction of $W$. For $y\in C'$ start from the row $\tau y$ and, as long as the current row $x$ lies in $X_s$,
replace it by $\tau(\beta x)$; let $\tau'y$ be the first row outside $X_s$. This process stops: if $\beta x\in P$
then $\tau(\beta x)=\rho x$, so we follow the single cycle $\rho$ until we meet some $x$ with $\beta x\notin P$, and
then $\tau(\beta x)\notin X_s$. As the map $x\mapsto\tau(\beta x)$ is injective, $\tau'\colon C'\to R'$ is injective,
hence bijective.

We check the conditions for $(R',C',\tau')$. The blocks $W_u$, $u\ne s$, are unchanged, so \ref{B1}--\ref{B4}
hold. If $\tau'y\ne\tau y$, then the path from $y$ goes through $s$: the column $y$ satisfies $t(\tau y)=s\ne h(y)$,
so it was passing. Similarly, the row $x=\tau'y$ is then equal to $\tau(\beta z)$ for some $z\in X_s$ with
$t(x)\ne s$, so it was passing. It follows that a row or a column which is passing in the new system was already
passing in the old one, which gives (b). For (a), let $x=\tau'y$ with $W_{xy}\ne0$, so that $t(x)=h(y)$. If
$\tau'y=\tau y$, this contradicts (a) for the old system; otherwise $x$ and $y$ were both passing, which contradicts
(b). Finally $\mathcal D_{\tau'}$ contains all edges of $\mathcal D_\tau$ that do not meet $s$, so it is connected.

By induction there is, for each value of $\beta$, a random bijection $\sigma'\colon R'\to C'$ for the new system.
Let $\sigma$ be equal to $\beta$ on $X_s$ and to $\sigma'$ on $R'$. The first return of $\tau\sigma$ to $R'$ is
$\tau'\sigma'$, a single cycle, and every point of $X_s$ reaches $R'$; hence $\tau\sigma$ is a single cycle. The
marginals are $W_{xy}$ on $X_s$ by the choice of $\beta$, and on $R'$ by induction, for every value of $\beta$.
Since $\sigma$ determines $\beta$ and $\sigma'$, the chain rule gives
$\Ent(\sigma)=\Ent(\beta)+\E\,\Ent(\sigma'\mid\beta)$, and $\Ent(\beta)=\Ent(\rho)$ is at least
$\Ent(W_s)-m_s-\varepsilon_nm_s$ by Theorem~\ref{thm:main}(ii). Adding the bound for $\sigma'$ gives the claim.
Property (iii) holds in $s$ by the display above and in the other blocks by induction.
\end{proof}

\subsection{Direct arcs: a criterion}\label{sec:criterion}
We now allow direct arcs, assuming that each block has few passage vertices. Let $\mathsf D$ be the set of pairs
$(x,y)$ of passage vertices with $t(x)=h(y)$; the direct arcs of $W$ are the pairs of $\mathsf D$ with $W_{xy}>0$.
A set $F\subset\mathsf D$ is \emph{imposable} if
\begin{enumerate}[label=\textup{(F\arabic*)}]
\item each vertex is the tail of at most one pair of $F$ and the head of at most one;
\item $F$ has no directed cycle, so that it splits $V$ into paths, its \emph{chains}, a vertex which lies on no
pair of $F$ being a chain by itself;
\item the graph on $S$ with an edge between $h(u)$ and $t(z)$, for every chain from $u$ to $z$, is connected.
\end{enumerate}
In words, the chains can still be traversed in a circular order. We say that $W$ satisfies the
\emph{condition on direct arcs} if there is a random imposable set $F$ with
\begin{equation}\label{eq:direct}
\Prob\bigl((x,y)\in F\bigr)=W_{xy}\qquad\text{for all }(x,y)\in\mathsf D.
\end{equation}

\begin{theorem}[Criterion]\label{thm:direct}
Fix $a,B,D$, $\nloc$ as before and $0\le a'<a$. There are $n_0$ and a sequence $\varepsilon_n\to0$ such that the
following holds for $n\ge n_0$. Let $(W,t,h)$ satisfy \ref{B1}--\ref{B4}, with every block nonempty and, for every
$s\in S$, at most $n^{a'}$ passage vertices $x$ with $t(x)=s$. Then $W$ is the matrix of arc marginals of a random
Hamilton cycle of $W$ if and only if it satisfies the condition on direct arcs. In that case the random cycle $H$
can be chosen with $\Ent(H)\ge\Ent(W)-N-\varepsilon_nN$.
\end{theorem}

There is no bound on the number of blocks, and \ref{B5} is not assumed: it follows from either of the two
equivalent properties. No bound on the energy of the cycles is claimed.

\begin{proof}
By \ref{B4} applied to single entries, $W_{xy}\le n^{-a}$ once $n\ge\nloc(0)$, so that $m_s\ge n^{a}$. In
particular every block contains a vertex which is not a passage vertex. In the block $s$ there are as many passage
vertices $x$ with $t(x)=s$ as passage vertices $y$ with $h(y)=s$, since $m_s=\abs{X_s}=\abs{Y_s}$.

\emph{Necessity.} Let $H$ be a random Hamilton cycle with arc marginals $W$, and let $F=H\cap\mathsf D$. Then
\eqref{eq:direct} holds, and (F1) is clear. A cycle of $F$ would be all of $H$, which is impossible since $H$ visits
vertices which are not passage vertices. Contracting the chains of $F$ turns $H$ into a closed walk which uses every
edge of the graph of (F3); every block lies on such an edge, because it has a vertex which is not a passage vertex.
So $F$ is imposable.

\emph{Sufficiency.} Let $\mu$ be the law of an imposable set satisfying~\eqref{eq:direct}; if $\mu(F)>0$ then $F$
consists of direct arcs. Put $\rho=n^{a'-a}$. For every vertex $x$,
\begin{equation}\label{eq:rarely}
\Prob(x\text{ is the tail of a pair of }F)\le\sum_{y:(x,y)\in\mathsf D}W_{xy}\le n^{a'}\cdot n^{-a}=\rho,
\end{equation}
and similarly for heads. Let $0<\delta\le1/2$, $\delta\to0$, and let $U$ be a doubly stochastic matrix with the
support of $W$, with $\abs{U-W}\le\delta W$, and with $U=W$ on $\mathsf D$. We approach the marginals $U$.

\smallskip\noindent\emph{1. Removal.} Fix $F$ with $\mu(F)>0$. In each block $U_s$ delete the rows which are tails of
pairs of $F$, the columns which are heads, equally many, and all remaining places $(x,y)\in\mathsf D$. Every remaining
row or column loses at most $2n^{a'}$ edges. As a row or column has at most $n^{D}$ edges, at most $4n^{a'+D}$ places
lose an edge. The matrix $U_s$ is dispersed, with gap at least $n^{-B}/2\ge n^{-(B+1)}$, so
Corollary~\ref{cor:removal}, applied with $B+1$ in place of $B$, with $\alpha=a'$ and $C=D+1$, gives a doubly stochastic matrix $Z_s$ on the remaining arcs with
$Z_s=(1+O(\rho))U_s$ and gap at least $(1-o(1))n^{-B}/2$. Let $Z$ be the union of the $Z_s$, say
$\abs{Z-U}\le\eta U$ on the remaining arcs, where $\eta=O(\rho)$ uniformly in $F$.

\smallskip\noindent\emph{2. Contraction.} Let $R$ be the set of vertices which are not tails of pairs of $F$, let $C$
be the set of those which are not heads, and let $\tau\colon C\to R$ send the first vertex of a chain to its last.
For $n$ large, $(R,C,\tau,t,h,Z)$ is a path system with the parameters $(a/2,B+1,D+1)$ and the same $\nloc$. It
satisfies (a): for a chain with one vertex $u$, $Z_{uu}=0$ because $W_{uu}=0$; for a longer chain from $u$ to $z$,
the pair $(z,u)$ consists of passage vertices, so it is in $\mathsf D$ if $t(z)=h(u)$, and it has been deleted. It
satisfies (b): a passing row or column of the path system is a passage vertex (an end of a longer chain is one by
definition), and $Z$ vanishes on $\mathsf D$. And (c) is (F3). Proposition~\ref{prop:paths} gives a random bijection
$\sigma\colon R\to C$ with marginals $Z$, and $H=F\cup\{(x,\sigma x):x\in R\}$ is a Hamilton cycle of $W$. Let $\pi_U$
be the law of $H$ when $F$ is drawn from $\mu$.

\smallskip\noindent\emph{3. Marginals.} For $e\in\mathsf D$, $\pi_U(e\in H)=\mu(e\in F)=W_e=U_e$. For another arc
$e=(z,w)$ we have $\pi_U(e\in H)=\E\bigl[\1\{z\in R,\ w\in C\}\,Z_{zw}\bigr]$, so by~\eqref{eq:rarely} it lies between
$(1-\eta)(1-2\rho)U_e$ and $(1+\eta)U_e$. Hence $\abs{\pi_U(e\in H)-U_e}\le\varepsilon'_nU_e$ with
$\varepsilon'_n=\eta+2\rho$.

\smallskip\noindent\emph{4. Entropy.} For a law $\pi$ on the Hamilton cycles of $W$ put
\[
G(\pi)=\Ent(\pi)+\sum_e\pi(e\in H)\log W_e ;
\]
it is a concave function of $\pi$, and $G(\pi)=\Ent(\pi)-\Ent(W)$ if the marginals of $\pi$ are $W$. Let $\pi_F$ be
the law of $H$ given $F$. Then $H$ determines $\sigma$, so Proposition~\ref{prop:paths} gives
\[
G(\pi_F)\ge\sum_{e}Z_e\log\frac{W_e}{Z_e}-(1+o(1))N+\sum_{e\in F}\log W_e .
\]
Here $Z_e\le(1+\eta)(1+\delta)W_e$ and $\sum_eZ_e=\abs R\le N$, so the first sum is at least $-(\eta+\delta)N$. Every
block has at least $n^{a}$ vertices, so $\abs S\le Nn^{-a}$, and $\abs F\le\abs Sn^{a'}\le\rho N$. As
$W_e\ge n^{-D}$, the last sum is at least $-D\rho N\log n=-o(N)$. So $G(\pi_F)\ge-(1+o(1))N$, and by concavity
$G(\pi_U)\ge-(1+\varepsilon_n)N$ for a sequence $\varepsilon_n\to0$ which does not depend on $U$ or $\mu$.

\smallskip\noindent\emph{5. Exactness.} Let $\mathcal P$ be the set of laws $\pi$ on the Hamilton cycles of $W$ with
$G(\pi)\ge-(1+\varepsilon_n)N$. It is convex and compact, and it contains all the $\pi_U$. Take
$\delta=3\varepsilon'_n+1/n$. The proof of Lemma~\ref{lem:convex}, carried out in the space of the matrices with zero
row and column sums which are supported on the support of $W$ and vanish on $\mathsf D$, applies: for $F$ in that
space, $U=W+\delta F$ equals $W$ on $\mathsf D$, and $\pi_U$ has exactly these values there. So some limit $\nu$ of
mixtures of the laws $\pi_U$ has arc marginals $W$. Then $\nu\in\mathcal P$, that is,
$\Ent(\nu)\ge\Ent(W)-(1+\varepsilon_n)N$.
\end{proof}

\subsection{Consequences of the criterion}\label{sec:consequences-criterion}
By the separation theorem for convex sets, \eqref{eq:direct} can be stated as a family of inequalities. We have not
found a description of the convex hull of these sets in the literature. As in the introduction, we say that $W$ is
\emph{realizable} if it is the matrix of arc marginals of a random Hamilton cycle of $W$.

\begin{corollary}[Dual form]\label{cor:dual}
Under the hypotheses of Theorem~\ref{thm:direct}, $W$ is realizable if and only if there is an imposable set and,
for every $c\colon\mathsf D\to\R$,
\[
\sum_{e\in\mathsf D}c_eW_e\le\max_{F\text{ imposable}}\ \sum_{e\in F}c_e .
\]
\end{corollary}

With few passage vertices in total, the cut conditions are sufficient.

\begin{corollary}[Few passage vertices]\label{cor:few}
Under the hypotheses of Theorem~\ref{thm:direct} with $a'=a/3$, suppose that there are at most $n^{a/3}$ passage
vertices altogether. Then, for $n$ large, $W$ is realizable if and only if it satisfies the cut
conditions~\eqref{eq:subtour}.
\end{corollary}

\begin{proof}
Necessity is clear. Assume~\eqref{eq:subtour}; then the block graph is connected. The pairs of $\mathsf D$ carry a
total weight $\Delta\le n^{2a/3}n^{-a}<1$. It suffices to show that $\{(x,y)\}$ is imposable for every direct arc $xy$:
one then takes $F=\{(x,y)\}$ with probability $W_{xy}$, and $F=\emptyset$ with probability $1-\Delta$. Suppose that it
is not, and put $s=t(x)=h(y)$, $u=h(x)$, $v=t(y)$, where $u,v\ne s$. In the digraph on $S$ with an arc from $h(z)$ to
$t(z)$ for every $z\in V$, replace the arcs $u\to s$ and $s\to v$ coming from $x$ and $y$ by one arc $u\to v$. The new
digraph has equal in- and out-degrees, and by assumption it is not connected. Let $K$ be the component of $s$. If
$K$ contained the new arc, the other components would also be components of the old digraph, which is connected. So
$u,v\notin K$, and in the old digraph $x$ is the only arc entering $K$ and $y$ the only arc leaving it. Let $T$ be the
set of vertices $z$ with $h(z),t(z)\in K$. It is not empty, because the block $s$ has a vertex which is not a passage
vertex, and $x\notin T$. An arc of $W$ from $T$ to $V\setminus T$ ends at $y$, and every $z\in X_s\setminus\{x\}$ lies
in $T$. Hence $W(T,T^c)=\sum_{z\in T}W_{zy}=1-W_{xy}<1$, which contradicts~\eqref{eq:subtour}.
\end{proof}

\begin{corollary}[Three arcs through every cut]\label{cor:three}
Under the hypotheses of Theorem~\ref{thm:direct}, suppose that for every nonempty proper $T\subset S$ there are at
least three vertices $v$ with $h(v)\in T$ and $t(v)\notin T$. Then, for $n$ large, $W$ is realizable.
\end{corollary}

The assumption implies the same bound in the other direction. The proof uses a consequence of the tree-packing theorem of Nash-Williams
\cite{NW61} and Tutte \cite{Tut61}: a finite multigraph in which every cut has at least $2k$ edges contains $k$
edge-disjoint spanning trees. This corollary has not been formalized.

\begin{proof}
We check the condition of Corollary~\ref{cor:dual}. The empty set is imposable. A subset of an imposable set is
imposable, since removing a pair from $F$ only subdivides an edge of the graph of (F3); so we may assume $c\ge0$. By the estimate in~\eqref{eq:rarely}, the sums of $W$ over the pairs of $\mathsf D$ with a given tail, or head, are at most
$\rho=n^{a'-a}\le1/6$. A nonnegative matrix whose row and column sums are at most $\rho$ is $\rho$ times a
convex combination of partial permutation matrices. So there is $F_0\subset\mathsf D$, satisfying (F1) and made of
direct arcs, with $c(F_0)\ge c\cdot W/\rho\ge6\,c\cdot W$, where $c(F)=\sum_{e\in F}c_e$ and
$c\cdot W=\sum_{e\in\mathsf D}c_eW_e$. Deleting from each directed cycle of $F_0$, of length at least two, an arc of
smallest weight leaves $F_1$ with (F2) and $c(F_1)\ge c(F_0)/2\ge3\,c\cdot W$. The block graph, with one edge for each
vertex of $V$, loops being irrelevant, has at least six edges in every cut. So it has three edge-disjoint spanning
trees. A pair of $F_1$ consists of two vertices, that is, of two edges, so it meets at most two of the trees. Hence
there is a tree $\mathsf T$ such that the pairs of $F_1$ which avoid it, forming a set $F$, have $c(F)\ge c(F_1)/3\ge
c\cdot W$. The vertices which are edges of $\mathsf T$ lie on no pair of $F$, so their edges are present in the graph
of (F3). Thus $F$ is imposable.
\end{proof}

\subsection{Direct arcs cannot be ignored}\label{sec:necklace}
The cut conditions~\eqref{eq:subtour} are the subtour elimination constraints of the Held--Karp relaxation. It is
classical that they do not describe the asymmetric travelling salesman polytope: other facets of this polytope are
known~\cite{Bal89} (its polyhedral theory is the subject of the chapter~\cite{BF02}), and the relaxation can be far
from the optimum~\cite{CGK06}. So the insufficiency of the cut conditions is not a new phenomenon. We have not found
the example below under any name; it is given to show that the condition on direct arcs cannot simply be removed from
Theorem~\ref{thm:blocks}. It shows that \ref{B1}--\ref{B5}, even together with~\eqref{eq:subtour}, do not imply that
$W$ lies in the convex hull of the Hamilton cycles.

Let $G$ be a $d$-regular graph on $m\ge3$ vertices, let $pq$ be an edge of $G$, and let $b\ge2$. Take $b$ copies of
$G$, indexed by $i\in\Z/b$, and replace the copies of $p$ and $q$ as follows. For each $i$ there are two passage
vertices $x_i,y_i$ with
\[
h(x_i)=i,\quad t(x_i)=i+1,\qquad h(y_i)=i+1,\quad t(y_i)=i ;
\]
as a head in the block $h(\cdot)$ and as a tail in the block $t(\cdot)$, the vertex $x_i$ plays the role of $p$ and
$y_i$ that of $q$. The other vertices $(i,v)$, $v\ne p,q$, have $t=h=i$ and play the role of $v$. Let $W_{uu'}=1/d$
if $t(u)=h(u')$ and the roles of $u$ as a tail and of $u'$ as a head are adjacent in $G$, and $0$ otherwise. This is
a doubly stochastic matrix with zero diagonal on $bm$ vertices, each block is a copy of $A_G/d$, and $\mathcal D$ is
a cycle with loops. The direct arcs are $x_{i-1}y_{i-1}$ and $y_ix_i$, $i\in\Z/b$.

\begin{lemma}\label{lem:necklace}
A Hamilton cycle of this $W$ uses at most one direct arc. Consequently, if $2b>d$, there is no law on the Hamilton
cycles of $W$ with arc marginals $W$.
\end{lemma}

\begin{proof}
Cut a Hamilton cycle $H$ at the passage vertices. In the block $i$ two of the resulting paths start, at $x_{i-1}$ and
at $y_i$, and they end at $x_i$ and $y_{i-1}$; their inner vertices are the vertices $(i,v)$. Say that $H$
\emph{turns} at $i$ if the path from $x_{i-1}$ ends at $y_{i-1}$ and the path from $y_i$ ends at $x_i$, and that it
crosses $i$ otherwise. Let $\pi$ send each passage vertex to the end of the path that starts there; it is a single
cycle on the $2b$ passage vertices. If $H$ crosses every block, then $\pi x_{i-1}=x_i$ for all $i$, a cycle that
avoids the $y_i$. So $H$ turns somewhere. Suppose it turns at two indices $i\ne j$, and let $I$ be the cyclic interval
$\{i,i+1,\dots,j-1\}$. One checks that $K=\{x_k,y_k:k\in I\}$ is invariant under $\pi$: from $x_k$ one enters the
block $k+1$ and comes out at $x_{k+1}$ or $y_k$, the latter being forced if $k+1=j$; from $y_k$ one enters the block
$k$ and comes out at $y_{k-1}$ or $x_k$, the latter being forced if $k=i$. As $K$ is neither empty nor everything,
this is impossible. So $H$ turns at exactly one index.

A direct arc is a path of a turning block without inner vertex. The two direct arcs $x_{i-1}y_{i-1}$ and $y_ix_i$
cannot both be used, since the vertices $(i,v)$ would be missed. This gives the first assertion. For the second, under
a law with arc marginals $W$ the expected number of direct arcs in $H$ is the sum of their weights, $2b/d$; by the
first assertion it is at most $1$.
\end{proof}

For $d=3$, $b=2$ and $G=K_4$ this is a $3$-regular digraph on $8$ vertices with uniform weights which satisfies
\eqref{eq:subtour} (checked by exhaustive computation) but is not in the convex hull of its Hamilton cycles. For
Theorem~\ref{thm:blocks} we need large sparse blocks.

\begin{proposition}\label{prop:necklace}
Let $n$ be even, let $G$ be the folded cube, that is, the cube $Q_n$ together with the edges joining antipodal
vertices, so that $d=n+1$, and let $b\ge2$. For $n$ large, independently of $b$, the matrix $W$ above satisfies
\ref{B1}--\ref{B5} with $a=1/5$, $B=1$, $D=2$ and a function $\nloc$ independent of $b$, and it satisfies
\eqref{eq:subtour}. It is realizable if and only if $2b\le n+1$; so for $b=n$ there is no law on the Hamilton cycles of
$W$ with arc marginals $W$.
\end{proposition}

\begin{proof}
If $2b>n+1$, $W$ is not realizable by Lemma~\ref{lem:necklace}; the case $2b\le n+1$ is treated at the end. Here
\ref{B1}, \ref{B3}, \ref{B5} are clear. Let $W^0=A_G/(n+1)$. Its
eigenvalues are $(n-2k+(-1)^k)/(n+1)$, $0\le k\le n$, so $\sigma_2(W^0)=(n-1)/(n+1)$ since $n$ is even, and the gap
is $\gamma=2/(n+1)\ge1/n$. This is \ref{B2}. The matrix $W^0$ is $\frac n{n+1}(A_{Q_n}/n)$ plus $\frac1{n+1}$ times a
permutation matrix. By the proof of Lemma~\ref{lem:cube}, for $\abs P,\abs Q\le n^{C}$ and $n$ large in terms of
$C$,
\[
\norm{W^0_{P,Q}}\le n^{-1/4}+\frac1{n+1}\le2n^{-1/4},
\]
which is at most $n^{-1/5}$ when $n\ge2^{20}$. This is \ref{B4}.

It remains to prove~\eqref{eq:subtour}. Let $U$ be a proper nonempty set of vertices, and for each block $i$ let
$A_i,A'_i\subset V(G)$ be the sets of roles of the vertices of $U$ which are tails, respectively heads, in the block
$i$. Put $\partial_i=W^0(A_i,V(G)\setminus A'_i)+W^0(V(G)\setminus A_i,A'_i)$. Since $W$ is doubly stochastic,
$W(U,U^c)=W(U^c,U)$, and therefore $2\,W(U,U^c)=\sum_i\partial_i$. So suppose that $\sum_i\partial_i<2$. Replacing
$A_i,A'_i$ by their complements does not change $\partial_i$, so we may compute $\partial_i$ with the pair, among
$(A_i,A'_i)$ and its complement, of smaller size $\delta_i=\abs{A_i}+\abs{A'_i}$, say $\delta_i\le m=2^n$; let $c_i$
be $0$ if no complement was taken and $1$ otherwise. If $\delta_i>n^{2}$, the spectral gap gives
$\partial_i\ge\gamma\delta_i/2\ge2$; indeed, for a pair $(A,A')$ with $\abs A+\abs{A'}=k\le m$, decomposing the
indicators along constants and their orthogonal complement gives
$\partial\ge\gamma(k-2\abs A\abs{A'}/m)\ge\gamma k/2$. So $\delta_i\le n^{2}$, and then
\[
\partial_i=\delta_i-2W^0(A,A')\ge(1-\eta)\,\delta_i,\qquad\eta=2n^{-1/4},
\]
where $(A,A')$ is the chosen pair, since $W^0(A,A')\le\eta\sqrt{\abs A\abs{A'}}\le\eta\delta_i/2$. As $\eta<1/3$,
we get $\sum_i\delta_i<3$, that is, $\sum_i\delta_i\le2$. Here $\delta_i$ counts the roles of the block $i$, tails
and heads, which are not in the position prescribed by $c_i$ (outside $U$ if $c_i=0$, inside if $c_i=1$).

If the $c_i$ are not all equal, there are two indices $k$ with $c_k\ne c_{k+1}$. Each of $x_k,y_k$ has one role in the
block $k$ and one in the block $k+1$, so exactly one of its two roles is counted. This gives $\sum_i\delta_i\ge4$, a
contradiction. If all $c_i$ are equal, we may assume, replacing $U$ by its complement, that they are $0$. Then both
roles of every vertex of $U$ are counted, so $\sum_i\delta_i=2\abs U$, whence $\abs U=1$. But then $W(U,U^c)=1$
because the diagonal vanishes, contrary to $\sum_i\partial_i<2$.

Finally let $2b\le n+1$. Every block has two passage vertices $x$ with $t(x)=s$, and Theorem~\ref{thm:direct} applies
with $a'=1/10$. For $e\in\mathsf D$ with $W_e>0$, that is, for a direct arc, $\{e\}$ is imposable: the chain replaces
the two edges of the block graph between two consecutive blocks by a loop, and what remains is connected. So we take
$F=\{e\}$ with probability $1/(n+1)$ for each of the $2b$ direct arcs, and $F=\emptyset$ otherwise.
\end{proof}

In terms of Corollary~\ref{cor:dual}, the inequality which fails here is the one with $c$ the indicator of the direct
arcs: an imposable set contains at most one of them. Indeed two direct arcs either cut two different links of the
cycle of blocks, which disconnects the graph of (F3), or are the two direct arcs of the same link, and then they form
a directed cycle. Lemma~\ref{lem:necklace} and
Proposition~\ref{prop:necklace} are not formalized.

\subsection{What remains open}\label{sec:open}
The condition on direct arcs is necessary whenever every block has a vertex which is not a passage vertex. Without the
hypotheses \ref{B1}--\ref{B4} at a large scale and the bound on the passage vertices of Theorem~\ref{thm:direct} it is not sufficient: there is a matrix on $12$ vertices, with two blocks and three passage
vertices in each direction, which satisfies it but does not lie in the convex hull of the Hamilton cycles (found and
certified by computer, not part of the formalization). We do not know what characterizes realizability when the blocks
have many passage vertices, as in the case of periodic classes (Theorem~\ref{thm:main} with $r\ge2$, where the classes
have equal sizes, every vertex is a passage vertex and every arc is direct).

\section{Formalization}\label{sec:formal}

The proofs written above do not depend on any computer verification. Theorems~\ref{thm:main}, \ref{thm:blocks} and~\ref{thm:direct}, and part of the
consequences of the first one, have also been formalized in Lean~4~\cite{Lean4} with the library Mathlib~\cite{mathlib20}, using
version 4.36.0 of both. The project is in the folder \lean{arc-marginals/lean} of the repository
\url{https://github.com/emmavine/asymptotic-combinatorics}.

\subsection{The formal statement}
The statement of Theorem~\ref{thm:main}, together with the bound of Remark~\ref{rem:pairs}, is the proposition
\lean{Realization.RealizationTheorem} of the file \lean{ArcMarginals/Realization/Statement.lean} of the
accompanying project. It is proved, without any hypothesis, as \lean{Realization.realization} in
\lean{ArcMarginals/Realization/Theorem.lean}. The file of the statement imports only Mathlib. It says the
following. For all real $a\in(0,1)$ and $B,D\ge1$ there is $C_0$ such that for every function $\nloc$ there are
$n_0$ and a sequence $\varepsilon_n\to0$ such that, for every $n\ge n_0$, every finite set $V$ and every matrix
$W$ admissible at scale $n$ (\lean{Realization.Admissible}), there is a law $\nu$ on the permutations of $V$ with
a single orbit and with $W_{x,\sigma x}\ne0$, which satisfies (i), (ii), (iii) and the bound on pairs of arcs.
Two hypotheses are written as inequalities between finite sums. Condition \ref{H3} is the Poincar\'e inequality: for
all $f,g$ there is a number $m$ with
\[
n^{-B}\Bigl(\sum_{x\in V_i}(f_x-m)^2+\sum_{y\in V_{i+1}}(g_y-m)^2\Bigr)\le\En_{W_i}(f,g),
\]
which for a doubly stochastic block is equivalent to $1-\sigma_2(W_i)\ge n^{-B}$. Condition \ref{H5} is the
corresponding bound on the bilinear form of $W_{S,T}$.

\subsection{Statements using Mathlib only}
The file \lean{Audit/Statement.lean} also imports only Mathlib, and states some consequences in a form that can
be read without the rest of the project. They are proved in \lean{Audit/Equivalence.lean}.
\begin{itemize}
\item \lean{Statement.Theorem}: the existence of a law with exact marginals, that is, part~(i) of
Theorem~\ref{thm:main} alone.
\item \lean{Statement.CountingTheorem}: the number of Hamilton cycles of $W$ is at least
$\exp(\Ent(W)-N-o(N))$.
\item \lean{Statement.HypercubeCorollary}: the uniform case of the marginal statement of
Corollary~\ref{cor:cubeweights}.
\item \lean{Statement.CubeLowerBound}: for every $0<\varepsilon<1$ and all large $n$, the hypercube $Q_n$ has
at least $((1-\varepsilon)n/e)^{2^n}$ Hamilton cycles, counted as sets of edges.
\item \lean{Statement.DirectedProductCriterion} and \lean{Statement.ProductCriterion}: the criterion of
Theorem~\ref{thm:product}, and its form for connected graphs.
\end{itemize}
The same file of proofs shows that the hypotheses are not vacuous: the uniform weight of $Q_n$ is admissible for
every $n\ge2$ (\lean{Statement.admissible_cube}). The definition of the number of cycles of $Q_n$ is tested on $Q_2$ and $Q_3$ in
\lean{Audit/SmallCases.lean}, and the product criterion is applied to examples in \lean{Audit/ProductExamples.lean}. Further statements are in the folder
\lean{ArcMarginals/Applications}: the lower bound of Corollary~\ref{cor:count} for regular digraphs
(\lean{Applications.Counting.card_hamCircuits_regular}), and Hamiltonicity, a count and a uniform law for regular
graphs (\lean{Applications.Counting.hamiltonian_of_admissible}).

\subsection{Several blocks}
Theorem~\ref{thm:blocks}, with the bound on pairs of arcs, is the proposition \lean{Blocks.BlockTheorem} of the file
\lean{ArcMarginals/Blocks/Statement.lean}, and it is proved as \lean{Blocks.block_theorem} in
\lean{ArcMarginals/Blocks/Theorem.lean}. There the maps $t$ and $h$ are called \lean{row} and \lean{col}, the size
condition is asked block by block, as in \ref{B1}, and so is the local norm, as in \ref{B4}. Part (i) alone is also
stated using Mathlib only, as \lean{Statement.BlockTheorem} in \lean{Audit/Statement.lean}, and proved as
\lean{Statement.blockTheorem_holds}. The file \lean{ArcMarginals/Blocks/Examples.lean} tests the statement: with one
block it gives back Theorem~\ref{thm:main} for $r=1$ (\lean{Blocks.one_block}), Example~\ref{ex:glued} satisfies the
hypotheses (\lean{Blocks.glued}), and such matrices exist at all large scales (\lean{Blocks.nonvacuous}).

Theorem~\ref{thm:direct} is the proposition \lean{Blocks.Direct.DirectTheorem} of
\lean{ArcMarginals/Blocks/Direct/Statement.lean}, proved as \lean{Blocks.Direct.direct_theorem} in
\lean{ArcMarginals/Blocks/Direct/Main.lean}; the imposable sets are \lean{Blocks.Direct.Imposable} and the condition on
direct arcs is \lean{Blocks.Direct.DirectCondition}. The equivalence is also stated using Mathlib only, as
\lean{Statement.DirectTheorem}, and proved as \lean{Statement.directTheorem_holds}; the entropy bound is not part of
that statement. The formal proof does not quote Corollary~\ref{cor:removal} but repeats its proof with deleted
entries, and it repeats that of Lemma~\ref{lem:convex} with prescribed entries. The theorem
\lean{Blocks.Direct.nonvacuous_direct} shows that the hypotheses and the condition hold, at all large scales, for a
matrix which has direct arcs.

\subsection{What is not formalized}
\begin{itemize}
\item Corollaries~\ref{cor:dual}, \ref{cor:few} and~\ref{cor:three}, Lemma~\ref{lem:necklace},
Proposition~\ref{prop:necklace} and the finite example of \S\ref{sec:open} are not formalized.
\item Theorem~\ref{thm:approx} is obtained in the course of the formal proof but is not recorded as a
separate theorem; its statement is the proposition \lean{Realization.ApproximateTheorem}.
\item In Corollary~\ref{cor:count} only the lower bound for the number of all Hamilton cycles is formalized: not
the lower bound for those satisfying \textup{(iii)}, and not the upper bound from Br\`egman's inequality. The
same upper bound in the illustration on the hypercube is not formalized.
\item Corollary~\ref{cor:spectral} is not formalized.
\item Lemma~\ref{lem:cube} is formalized for the uniform weight only. Of Corollary~\ref{cor:cubeweights} only the
marginal statement for the uniform weight is recorded: weights between $1/(2n)$ and $2/n$ are not treated, and the
entropy and thinness assertions are not stated separately for the hypercube.
\item Of Theorem~\ref{thm:product} only the existence criterion is formalized. The bounds on $W$, the random
Hamilton cycle with marginals $W$ and its entropy are \emph{not}.
\end{itemize}

\subsection{Axioms and third-party code}
The file \lean{Challenge.lean} states the results to be proved, with Mathlib only; there the proofs are deliberately
left as \texttt{sorry}, and they are given in \lean{Solution.lean}. Apart from this file, the project uses neither
\texttt{sorry}, \texttt{admit} nor \texttt{native\_decide}, and it declares no axiom. The
theorems named above use no axiom other than the three standard ones of Lean, \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The compiled modules of the folders
\lean{ArcMarginals} and \lean{Audit} have also been submitted to the kernel a second time, with the program
\texttt{leanchecker}, Mathlib being taken as compiled, and two modules which only import others being left out. For the
second version, \texttt{leanchecker} was run again on the new or modified modules only, the others having been
accepted for the first version.

The formal proof follows the structure of this paper but not every argument; for instance, it replaces the witness
trees of Lemma~\ref{lem:witness} by a computation on heaps of actions. The lower bound for the permanent of a
doubly stochastic matrix is derived from Gurvits's lower bound; the 22 files for this part, in
\lean{ArcMarginals/VdW/}, are adapted, with modifications, from the project
\lean{formalization-beyond-bethe} of Nima Anari~\cite{Ana26}, distributed under the Apache License~2.0. The
accompanying project is released under the same license. A reader who wants to rely on the formalization has to
check that the formal statements express those of this paper, and has to trust the kernel of Lean. The
formalization does not certify this text.

\addtocontents{toc}{\protect\setcounter{tocdepth}{0}}
\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems: Claude (Anthropic; mainly the models Opus~5.6 and
Sonnet~5.6, used through Claude Code) and Astra (versions~6.2 and~6.3). They contributed to the search for the proof, including its main
ideas, to the writing of the text and the figures, to the bibliography, to repeated critical readings of the
argument, and to the Lean formalization. Section~\ref{sec:blocks}, added in the second version, was written and
formalized with Claude Sonnet~5.6 and Opus~5.6. The author directed the work. The written proof has not been reviewed by
an independent expert. The main theorem and Theorems~\ref{thm:blocks} and~\ref{thm:direct} have been checked by the Lean kernel; the consequences of the main theorem have been checked
only in part, as described in Section~\ref{sec:formal}.

\bibliographystyle{alphaurl}
\bibliography{references}

\newcommand{\etalchar}[1]{$^{#1}$}
\begin{thebibliography}{DMMC{\etalchar{+}}26}

\bibitem[AGM{\etalchar{+}}17]{AGMOS17}
Arash Asadpour, Michel~X. Goemans, Aleksander Mądry, Shayan Oveis~Gharan, and
  Amin Saberi.
\newblock An ${O}(\log n/\log\log n)$-approximation algorithm for the
  asymmetric traveling salesman problem.
\newblock {\em Oper. Res.}, 65(4):1043--1061, 2017.
\newblock \href {https://doi.org/10.1287/opre.2017.1603}
  {\path{doi:10.1287/opre.2017.1603}}.

\bibitem[AHHP26]{AHP26}
Elad Aigner-Horev, Dan Hefetz, and Yury Person.
\newblock Resilience of rainbow {H}amilton cycles in pseudorandom graphs, 2026.
\newblock \href {https://arxiv.org/abs/2609.26655} {\path{arXiv:2609.26655}}.

\bibitem[Ana26]{Ana26}
Nima Anari.
\newblock formalization-beyond-bethe.
\newblock Software, commit 325cda6, 2026.
\newblock URL: \url{https://github.com/nimaanari/formalization-beyond-bethe}.

\bibitem[AOG15]{AOG15}
Nima Anari and Shayan Oveis~Gharan.
\newblock Effective-resistance-reducing flows, spectrally thin trees, and
  asymmetric {TSP}.
\newblock In {\em FOCS 2015}, pages 20--39, 2015.
\newblock \href {https://arxiv.org/abs/1411.4613} {\path{arXiv:1411.4613}},
  \href {https://doi.org/10.1109/FOCS.2015.11}
  {\path{doi:10.1109/FOCS.2015.11}}.

\bibitem[Bal89]{Bal89}
Egon Balas.
\newblock The asymmetric assignment problem and some new facets of the
  traveling salesman polytope on a directed graph.
\newblock {\em SIAM J. Discrete Math.}, 2:425--451, 1989.
\newblock \href {https://doi.org/10.1137/0402038} {\path{doi:10.1137/0402038}}.

\bibitem[BF07]{BF02}
Egon Balas and Matteo Fischetti.
\newblock Polyhedral theory for the asymmetric traveling salesman problem.
\newblock In Gregory Gutin and Abraham~P. Punnen, editors, {\em The Traveling
  Salesman Problem and Its Variations}, Combinatorial Optimization, pages
  117--168. Springer, 2007.
\newblock \href {https://doi.org/10.1007/0-306-48213-4_3}
  {\path{doi:10.1007/0-306-48213-4_3}}.

\bibitem[BJ26]{BJ26}
Domagoj Bradač and Oliver Janzer.
\newblock Hamiltonicity of regular sublinear expanders, 2026.
\newblock \href {https://arxiv.org/abs/2605.15043} {\path{arXiv:2605.15043}}.

\bibitem[Br{\`e}73]{Bre73}
L.~M. Br{\`e}gman.
\newblock Some properties of nonnegative matrices and their permanents.
\newblock {\em Dokl. Akad. Nauk SSSR}, 211(1):27--30, 1973.
\newblock English transl.: Soviet Math. Dokl. 14 (1973), 945--949.

\bibitem[CGK06]{CGK06}
Moses Charikar, Michel~X. Goemans, and Howard Karloff.
\newblock On the integrality ratio for the asymmetric traveling salesman
  problem.
\newblock {\em Math. Oper. Res.}, 31:245--252, 2006.
\newblock \href {https://doi.org/10.1287/moor.1060.0191}
  {\path{doi:10.1287/moor.1060.0191}}.

\bibitem[CK09]{CK09a}
Bill Cuckler and Jeff Kahn.
\newblock Hamiltonian cycles in {D}irac graphs.
\newblock {\em Combinatorica}, 29(3):299--326, 2009.
\newblock \href {https://doi.org/10.1007/s00493-009-2360-2}
  {\path{doi:10.1007/s00493-009-2360-2}}.

\bibitem[DKL{\etalchar{+}}25]{DKLMPS}
Nemanja Draganić, Jaehoon Kim, Hyunwoo Lee, David Munhá~Correia, Matías
  Pavez-Signé, and Benny Sudakov.
\newblock Hamilton cycles in pseudorandom graphs: resilience and approximate
  decompositions, 2025.
\newblock \href {https://arxiv.org/abs/2507.22807} {\path{arXiv:2507.22807}}.

\bibitem[DMMC{\etalchar{+}}26]{DMMPS26}
Nemanja Draganić, Richard Montgomery, David Munhá~Correia, Alexey Pokrovskiy,
  and Benny Sudakov.
\newblock Hamiltonicity of expanders: optimal bounds and applications.
\newblock {\em Forum Math. Pi}, 14:e23, 2026.
\newblock \href {https://arxiv.org/abs/2402.06603} {\path{arXiv:2402.06603}},
  \href {https://doi.org/10.1017/fmp.2026.10039}
  {\path{doi:10.1017/fmp.2026.10039}}.

\bibitem[dMU21]{Lean4}
Leonardo de~Moura and Sebastian Ullrich.
\newblock The {L}ean 4 theorem prover and programming language.
\newblock In {\em Automated Deduction -- CADE 28}, LNCS, pages 625--635, 2021.
\newblock \href {https://doi.org/10.1007/978-3-030-79876-5_37}
  {\path{doi:10.1007/978-3-030-79876-5_37}}.

\bibitem[Ego81]{Ego81}
G.~P. Egorychev.
\newblock The solution of van der {W}aerden's problem for permanents.
\newblock {\em Adv. Math.}, 42(3):299--305, 1981.
\newblock \href {https://doi.org/10.1016/0001-8708(81)90044-X}
  {\path{doi:10.1016/0001-8708(81)90044-X}}.

\bibitem[EL75]{EL75}
Paul Erdős and László Lovász.
\newblock Problems and results on 3-chromatic hypergraphs and some related
  questions.
\newblock In {\em Infinite and Finite Sets, Colloq. Math. Soc. János Bolyai},
  volume~10, pages 609--627. 1975.

\bibitem[Fal81]{Fal81}
D.~I. Falikman.
\newblock Proof of the van der {W}aerden conjecture regarding the permanent of
  a doubly stochastic matrix.
\newblock {\em Math. Notes}, 29:475--479, 1981.
\newblock \href {https://doi.org/10.1007/BF01163285}
  {\path{doi:10.1007/BF01163285}}.

\bibitem[FF56]{FF56}
L.~R. Ford and D.~R. Fulkerson.
\newblock Maximal flow through a network.
\newblock {\em Canad. J. Math.}, 8:399--404, 1956.
\newblock \href {https://doi.org/10.4153/CJM-1956-045-5}
  {\path{doi:10.4153/CJM-1956-045-5}}.

\bibitem[HIK25]{HIK25}
David~G. Harris, Fotis Iliopoulos, and Vladimir Kolmogorov.
\newblock A new notion of commutativity for the algorithmic {L}ov{\'a}sz local
  lemma.
\newblock {\em Theory Comput.}, 21(5):1--34, 2025.
\newblock \href {https://arxiv.org/abs/2008.05569} {\path{arXiv:2008.05569}}.

\bibitem[Hoe63]{Hoe63}
Wassily Hoeffding.
\newblock Probability inequalities for sums of bounded random variables.
\newblock {\em J. Amer. Statist. Assoc.}, 58(301):13--30, 1963.
\newblock \href {https://doi.org/10.1080/01621459.1963.10500830}
  {\path{doi:10.1080/01621459.1963.10500830}}.

\bibitem[HSS11]{HSS11}
Bernhard Haeupler, Barna Saha, and Aravind Srinivasan.
\newblock New constructive aspects of the {L}ovász local lemma.
\newblock {\em J. ACM}, 58(6):1--28, 2011.
\newblock \href {https://arxiv.org/abs/1001.1231} {\path{arXiv:1001.1231}},
  \href {https://doi.org/10.1145/2049697.2049702}
  {\path{doi:10.1145/2049697.2049702}}.

\bibitem[Ili18]{Ili18}
Fotis Iliopoulos.
\newblock Commutative algorithms approximate the {LLL}-distribution, 2018.
\newblock APPROX/RANDOM 2018.
\newblock \href {https://arxiv.org/abs/1704.02796} {\path{arXiv:1704.02796}},
  \href {https://doi.org/10.4230/LIPIcs.APPROX-RANDOM.2018.44}
  {\path{doi:10.4230/LIPIcs.APPROX-RANDOM.2018.44}}.

\bibitem[Kah00]{Kah00}
Jeff Kahn.
\newblock Asymptotics of the list-chromatic index for multigraphs.
\newblock {\em Random Structures Algorithms}, 17(2):117--156, 2000.
\newblock \href
  {https://doi.org/10.1002/1098-2418(200009)17:2<117::AID-RSA3>3.0.CO;2-9}
  {\path{doi:10.1002/1098-2418(200009)17:2<117::AID-RSA3>3.0.CO;2-9}}.

\bibitem[KK97]{KK97}
Jeff Kahn and P.~Mark Kayll.
\newblock On the stochastic independence properties of hard-core distributions.
\newblock {\em Combinatorica}, 17(3):369--391, 1997.
\newblock \href {https://doi.org/10.1007/BF01215919}
  {\path{doi:10.1007/BF01215919}}.

\bibitem[KO13]{KO13}
Daniela Kühn and Deryk Osthus.
\newblock Hamilton decompositions of regular expanders: a proof of {K}elly's
  conjecture for large tournaments.
\newblock {\em Adv. Math.}, 237:62--146, 2013.
\newblock \href {https://arxiv.org/abs/1202.6219} {\path{arXiv:1202.6219}},
  \href {https://doi.org/10.1016/j.aim.2013.01.005}
  {\path{doi:10.1016/j.aim.2013.01.005}}.

\bibitem[KO14]{KO14}
Daniela Kühn and Deryk Osthus.
\newblock Hamilton decompositions of regular expanders: applications.
\newblock {\em J. Combin. Theory Ser. B}, 104:1--27, 2014.
\newblock \href {https://arxiv.org/abs/1203.0659} {\path{arXiv:1203.0659}},
  \href {https://doi.org/10.1016/j.jctb.2013.10.006}
  {\path{doi:10.1016/j.jctb.2013.10.006}}.

\bibitem[Kri12]{Kri12}
Michael Krivelevich.
\newblock On the number of {H}amilton cycles in pseudo-random graphs.
\newblock {\em Electron. J. Combin.}, 19(1):P25, 2012.
\newblock \href {https://arxiv.org/abs/1111.6261} {\path{arXiv:1111.6261}},
  \href {https://doi.org/10.37236/1177} {\path{doi:10.37236/1177}}.

\bibitem[Law80]{Law80}
Gregory~F. Lawler.
\newblock A self-avoiding random walk.
\newblock {\em Duke Math. J.}, 47(3):655--693, 1980.
\newblock \href {https://doi.org/10.1215/S0012-7094-80-04741-9}
  {\path{doi:10.1215/S0012-7094-80-04741-9}}.

\bibitem[LP18]{LP18}
Allan Lo and Viresh Patel.
\newblock Hamilton cycles in sparse robustly expanding digraphs.
\newblock {\em Electron. J. Combin.}, 25(3):P3.44, 2018.
\newblock \href {https://arxiv.org/abs/1507.04472} {\path{arXiv:1507.04472}},
  \href {https://doi.org/10.37236/7418} {\path{doi:10.37236/7418}}.

\bibitem[McD89]{McD89}
Colin McDiarmid.
\newblock On the method of bounded differences.
\newblock In {\em Surveys in Combinatorics 1989, LMS Lecture Note Ser.}, volume
  141, pages 148--188. 1989.
\newblock \href {https://doi.org/10.1017/CBO9781107359949.008}
  {\path{doi:10.1017/CBO9781107359949.008}}.

\bibitem[MJC{\etalchar{+}}14]{MJCFT14}
Lester Mackey, Michael~I. Jordan, Richard~Y. Chen, Brendan Farrell, and Joel~A.
  Tropp.
\newblock Matrix concentration inequalities via the method of exchangeable
  pairs.
\newblock {\em Ann. Probab.}, 42(3):906--945, 2014.
\newblock \href {https://arxiv.org/abs/1201.6002} {\path{arXiv:1201.6002}},
  \href {https://doi.org/10.1214/13-AOP892} {\path{doi:10.1214/13-AOP892}}.

\bibitem[MT10]{MT10}
Robin~A. Moser and Gábor Tardos.
\newblock A constructive proof of the general {L}ovász local lemma.
\newblock {\em J. ACM}, 57(2):1--15, 2010.
\newblock \href {https://arxiv.org/abs/0903.0544} {\path{arXiv:0903.0544}},
  \href {https://doi.org/10.1145/1667053.1667060}
  {\path{doi:10.1145/1667053.1667060}}.

\bibitem[Mü26]{Muy26}
Alp Müyesser.
\newblock Hamiltonicity of mildly pseudorandom regular graphs, 2026.
\newblock \href {https://arxiv.org/abs/2609.35766} {\path{arXiv:2609.35766}}.

\bibitem[NW61]{NW61}
C.~St. J.~A. Nash-Williams.
\newblock Edge-disjoint spanning trees of finite graphs.
\newblock {\em J. London Math. Soc.}, 36:445--450, 1961.
\newblock \href {https://doi.org/10.1112/jlms/s1-36.1.445}
  {\path{doi:10.1112/jlms/s1-36.1.445}}.

\bibitem[Sch98]{Sch98}
Alexander Schrijver.
\newblock Counting 1-factors in regular bipartite graphs.
\newblock {\em J. Combin. Theory Ser. B}, 72(1):122--135, 1998.
\newblock \href {https://doi.org/10.1006/jctb.1997.1798}
  {\path{doi:10.1006/jctb.1997.1798}}.

\bibitem[{The}20]{mathlib20}
{The mathlib Community}.
\newblock The {L}ean mathematical library.
\newblock In {\em Proceedings of CPP 2020}, pages 367--381, 2020.
\newblock \href {https://doi.org/10.1145/3372885.3373824}
  {\path{doi:10.1145/3372885.3373824}}.

\bibitem[Tut61]{Tut61}
W.~T. Tutte.
\newblock On the problem of decomposing a graph into {$n$} connected factors.
\newblock {\em J. London Math. Soc.}, 36:221--230, 1961.
\newblock \href {https://doi.org/10.1112/jlms/s1-36.1.221}
  {\path{doi:10.1112/jlms/s1-36.1.221}}.

\bibitem[Vin26]{Vin26gray}
Emma Vine.
\newblock Counting cyclic {G}ray codes with and without a prescribed spectrum.
\newblock Zenodo, 2026.
\newblock \href {https://doi.org/10.5281/zenodo.25601876}
  {\path{doi:10.5281/zenodo.25601876}}.

\end{thebibliography}

\end{document}